\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amssymb,mathtools,mathrsfs,booktabs,xcolor}
\definecolor{linkblue}{RGB}{33,63,99}
\definecolor{citepurple}{RGB}{81,53,98}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citepurple,urlcolor=citepurple]{hyperref}
\hypersetup{pdftitle={Directional decay for three-dimensional viscous nonresistive MHD},pdfauthor={Quansen Jiu, Haokun Tai, Huan Yu, Xiaoxin Zheng},pdfsubject={Global estimates for the MHD Cauchy problem},pdfkeywords={nonresistive MHD, vertical moments, Eulerian estimates, anisotropic dissipation}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dif}{\mathrm d}
\newcommand{\divg}{\operatorname{div}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Yn}[2]{\mathcal Y^{#1,#2}}

\title[Directional decay for nonresistive MHD]{Directional decay for three-dimensional viscous nonresistive MHD with one vertical moment}
\author[Q. Jiu]{Quansen Jiu}
\address{School of Mathematical Sciences, Capital Normal University, Beijing, 100048, P. R. China}
\email{jiuqs@cnu.edu.cn}

\author[H.K. Tai]{Haokun Tai}
\address{School of Mathematical Sciences, Beihang University, Beijing 100191, P.R. China}
\email{haokuntai@buaa.edu.cn}

\author[H. Yu]{Huan Yu}
\address{School of Applied Science, Beijing Information Science and Technology University, Beijing, 100192, PR China}
\email{huanyu@bistu.edu.cn}

\author[X.X. Zheng]{Xiaoxin Zheng}
\address{School of Mathematical Sciences, Beihang University, Beijing 100191, P.R. China}
\email{xiaoxinzheng@buaa.edu.cn}

\date{}
\begin{document}

\begin{abstract}
We study three-dimensional viscous incompressible MHD without magnetic
diffusion near $B=e_3$ for data small in $H^M$, in the $R^{-3/2}$-normalized
Fourier $L^2$ norm on balls about the origin, and in one vertical
$L^2$ moment with $m$ horizontal magnetic derivatives ($0\le m\le3$).
Writing $\sigma=\max\{m,(M+m)/2\}$, we prove global well-posedness and
$(1+t)^{-1/4-n/2}$ decay of the $n$th vertical derivative in $H^{k-n}$
for $n=0,1,2$, with an additional half power in $L^2$ for the velocity
and its first vertical derivative, both for $M>3/2$, $\sigma>2$,
$3/2<k\le\min\{M,\sigma-1/2\}$ and for $M=k=3/2$, $m>2$.
In Eulerian variables the material and magnetic derivatives commute,
which allows us to integrate the low-frequency induction source in
time using a scalar resolvent of the magnetic derivative. We use the
same commutation law to transport matrix identities that yield a
positive magnetic term in the time-integrated energy on each positive
annulus and control the high-frequency tail.
Let $\eps$ denote the data norm. At $M=3/2$ we control $\partial_3 b$
in $\mathrm{BMO}_x(L_h^2)$, although no
bound $\|\partial_3 b(t)\|_{L_x^\infty L_h^2}\le C_t\eps$ holds
uniformly over the data at any fixed $t>0$.
On $M+m=6$, linear wave packets show that a uniform bound for
$(1+t)^{1/2}\|\nabla_h b(t)\|_\infty$ linear in $\eps$ must lose
at least a factor of $\sqrt{\log(2+t)}$.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:result}
We write $X=(x_h,x)$ with $x=x_3$ and denote by $B=e_3+b$ the total
magnetic field. With unit viscosity, the perturbation $f=(u,b)$ solves
\begin{equation}\label{main:pde}
\left\{\begin{aligned}
 u_t+u\cdot\nabla u-\Delta u+\nabla\pi&=\partial_3 b+b\cdot\nabla b,\\
 b_t+u\cdot\nabla b&=\partial_3 u+b\cdot\nabla u,\\
 \divg u=\divg b&=0,\qquad f|_{t=0}=f_0 .
\end{aligned}\right.
\end{equation}
The basic energy law
\begin{equation}\label{main:energy}
 \tfrac12\frac{\dif}{\dif t}\|f(t)\|_2^2+\|\nabla u(t)\|_2^2=0
\end{equation}
provides no direct control of magnetic derivatives. The degeneracy
is already visible in the linearized system. At high frequencies
the slower damping rate is comparable to $\xi_3^2/|\xi|^2$ and
vanishes on the plane $\xi_3=0$. A vertical moment limits how much
of the initial Fourier mass can concentrate near this plane. The
nonlinear problem is to retain enough of that control as the field
evolves.

\subsection{Context and previous results}
A constant magnetic field couples velocity and magnetic perturbations
through waves travelling along the field \cite{Alfven,Davidson}.
The resulting anisotropy also appears in studies of turbulence under
an imposed field \cite{Alemany}. The classical theory of dissipative
MHD \cite{DuvautLions,SermangeTemam} exploits diffusion in both
equations. At the other extreme, Bardos, Sulem and Sulem
\cite{Bardos} studied the long-time dynamics of an ideal conducting
fluid in a strong magnetic field.

With viscosity alone, magnetic regularity must propagate through a
transport equation with stretching. Local theories quantify the
regularity needed for this step in Sobolev spaces \cite{FMRR,FMRR17}
and in Besov spaces \cite{CMRR,LiTanYin}. In two dimensions, mixed
partial dissipation raises related questions about how estimates on
different components and directions combine \cite{CaoWu}. Couplings between a parabolic
velocity and a transported field also occur in viscoelastic and
complex fluids \cite{LeiLiuZhou,LinLiuZhang,LinZhangFluid}.
In two-dimensional incompressible elastodynamics, Lei \cite{Lei}
uses the strong null condition to exploit the decay of elastic waves.

For two-dimensional viscous nonresistive MHD, global results near
a background field exploit directional control of the magnetic
perturbation \cite{LinXuZhang,RenWuXiangZhang,Zhang2D}.
Other two-dimensional models feature velocity damping \cite{WuWuXu}
or, on the torus, magnetic diffusion without viscosity
\cite{WeiZhang2D}.

In three dimensions, work on MHD-type systems
\cite{LinZhang,RenXiangZhang} accompanied the development of
Lagrangian methods for the full Cauchy problem.
Xu and Zhang \cite[Definition~1.1 and Theorem~1.1]{XuZhang} imposed
a field-line admissibility condition in their global existence theorem.
Abidi and Zhang
\cite[Theorem~1.3, (1.6)--(1.8)]{AbidiZhangCPAM}
state a global existence theorem without this condition for small
multiples of a fixed solenoidal magnetic perturbation in $C_c^3(\R^3)$.
They assume $u_0\in H^s$,
$3/2<s\le3$, with small homogeneous Besov norm
$\|u_0\|_{\dot B^{1/2}_{2,1}}$. For decay they also assume $B_0=e_3$
and smallness of $u_0$ in four anisotropic Besov norms.
Cai, Han and Zhao \cite{CaiHanZhao} used time-weighted energy estimates
to prove global existence near equilibrium. Deng and Zhang
\cite{DengZhangDecay} used a Nash--Moser iteration to study the
large-time decay of $u$ and $B-e_3$ in $L^2$ and $L^\infty$.

On a periodic domain, the wave vectors lie on a lattice. The
analysis can exploit a Diophantine condition on the background
field \cite{ChenZhangZhou} or symmetries of the data
\cite{PanZhouZhu}. In $\R^3$, the plane $\xi_3=0$ has measure
zero, yet even on a fixed horizontal annulus the Fourier mass can
concentrate arbitrarily close to this plane. The damping rate of
the slow mode tends to zero as $\xi_3\to0$ and vanishes on the plane.
Boundary conditions in a flat layer \cite{TanWang} and mixed partial
dissipation \cite{WuZhu} change the available directional estimates.
Other stability mechanisms involve wave propagation near constant
magnetic fields \cite{CaiLei,WeiZhang}, the interaction of
Alfv\'en waves \cite{HeXuYu} and mixing by a Couette flow \cite{Liss}.

Here we ask how much directional decay one vertical moment gives
in the whole space, down to the order $M=3/2$ where
$H^{3/2}(\R^3)$ fails to embed into $L^\infty$.
We work in the original spatial variables throughout, without
constructing a flow map or changing coordinates.

\subsection{Initial data and main results}
Our Fourier convention is
\[
 \widehat g(\xi)=(2\pi)^{-3/2}\int_{\R^3}e^{-iX\cdot\xi}g(X)\dd X,
 \qquad \xi=(\xi_h,z),\quad z=\xi_3,\quad \rho=|\xi|.
\]
Write $\langle y\rangle=(1+|y|^2)^{1/2}$ and use the inhomogeneous
spaces $H^a=H^a(\R^3)$ and $H_h^a=H^a(\R^2)$ for all $a\in\R$,
including $a=k-2<0$ when $k<2$. We set $L_h^p=L^p(\R^2)$ and
$L_x^qL_h^p=L^q(\R_x;L_h^p)$, with the same convention for
$L_x^qH_h^a$. For $0<\gamma<1$ we use
$\|g\|_{C^\gamma}=\|g\|_\infty+[g]_{C^\gamma}$ with the usual
H\"older seminorm. The multipliers $a(D)$ and $a(D_h)$ have
symbols $a(\xi)$ and $a(\xi_h)$, respectively.

We measure isotropic regularity in $H^M$. Near the origin we control
the Fourier mass on balls by a quantity bounded by $C\|f_0\|_1$
whenever $f_0\in L^1$. The weak derivative identity
$\partial_z\widehat f_0=-i\widehat{xf_0}$ in $L^2_\xi$ relates
concentration near the plane $z=0$ to the vertical moment. We measure
the magnetic moment with $m$ horizontal derivatives.
For a real solenoidal pair $f_0=(u_0,b_0)$ set
\begin{equation}\label{main:data}
\begin{aligned}
 \mathcal B_0^{\rm iso}(f_0)
   &=\sup_{0<R\le1}R^{-3/2}\|\widehat f_0\|_{L^2(|\xi|\le R)},\\
 \eps&=\|f_0\|_{H^M}+\|x u_0\|_2+
       \|\langle x\rangle b_0\|_{L_x^2H_h^m}+\mathcal B_0^{\rm iso}(f_0).
\end{aligned}
\end{equation}
We suppress the argument of $\mathcal B_0^{\rm iso}$ when it is
$f_0$. The magnetic norm includes $\|b_0\|_{L_x^2H_h^m}$, which
$\|b_0\|_{H^M}$ alone does not control when $m>M$.
No field-line condition is imposed.

Consider a horizontal Fourier block $g$ of $b_0$ at frequency
$\lambda_{\rm h}\gg1$. Cauchy--Schwarz in $x$ at length
$\lambda_{\rm h}^{(M-m)_+}$ gives horizontal order
$\sigma=\max\{m,(M+m)/2\}$ for the $L_x^1L_h^2$ norm, with the
square sum taken after integration in $x$ on each block.
For $t\ge1$, the slow band has width of order $\lambda_{\rm h}/\sqrt t$.
On this band,
\[
 \|\widehat g\|_{L^2(|z|\le\lambda_{\rm h}/\sqrt t)}
 \le C\Big(\frac{\lambda_{\rm h}}{\sqrt t}\Big)^{1/2}
        \|\widehat g\|_{L_z^\infty L_{\xi_h}^2}
 \le C\lambda_{\rm h}^{1/2}t^{-1/4}\|g\|_{L_x^1L_h^2}.
\]
Thus the gain $t^{-1/4}$ costs half a horizontal derivative.
Since $\langle\xi\rangle$ is comparable to $\lambda_{\rm h}$ on this
part of the block, the band estimate suggests $k+1/2\le\sigma$.
Combining this with $k\le M$ from the initial regularity gives the
candidate decay order $k_*=\min\{M,\sigma-1/2\}$.
We put
\[
 \tau=1+t,\qquad I_T=[T,2T],\qquad T\in 2^{\mathbb Z_{\ge0}}.
\]

\begin{theorem}\label{main:thm}
Suppose $0\le m\le3$ and $(M,m,k)$ satisfy either row of the
following table. In the first row $M>3/2$ and $\sigma>2$ imply
$k_*>3/2$.
\[
\begin{array}{ccl}
\toprule
\text{three-dimensional order}&\text{moment range}&\text{decay order}\\
\midrule
 M>3/2 & \sigma>2 & 3/2<k\le k_*\\
 M=3/2 & m>2 & k=3/2\\
\bottomrule
\end{array}
\]
There are constants $c,C>0$ depending only on $(M,m,k)$ with the
following properties. If $\eps\le c$, system \eqref{main:pde}
admits a unique global solution in the class
\[
 f\in C([0,\infty);H^M),\qquad
 u\in L^2_{\rm loc}([0,\infty);H^{M+1}).
\]
On every finite time interval the solution depends continuously in
these two norms on the initial data in \eqref{main:data}. The
solution satisfies the following estimates.
\begin{align}
 \sup_{t\ge0}\|f(t)\|_{H^M}
       +\|\nabla u\|_{L^2(0,\infty;H^M)}&\le C\eps,\label{main:top}\\
 \|\partial_3^n f(t)\|_{H^{k-n}}
       &\le C\eps\tau^{-1/4-n/2},\qquad n=0,1,2,\label{main:field}\\
 \|\partial_3^n f(t)\|_{H^{M-n}}
       &\le C\eps\tau^{-n/2},\qquad n=1,2,\label{main:vert}\\
 \|xb(t)\|_2+\tau^{-1/2}\|xu(t)\|_2&\le C\eps\tau^{1/4},\label{main:mom}
\end{align}
\begin{equation}\label{main:sup}
 \|b(t)\|_\infty\le C\eps\tau^{-1/2}\quad(t\ge0),\qquad
 \|u(t)\|_\infty\le C\eps\tau^{-1/2}\quad(t\ge1).
\end{equation}
On each dyadic window $I_T$,
\begin{equation}\label{main:win}
\begin{aligned}
 \|(u,\nabla u)\|_{L^2(I_T;H^k)}&\le C\eps T^{-1/4},\\
 \|\partial_3u\|_{L^2(I_T;L^2)}
   +\|\partial_3\nabla u\|_{L^2(I_T;H^{k-1})}&\le C\eps T^{-3/4},\\
 \|(u,\nabla u)\|_{L^2(I_T;L^\infty)}&\le C\eps T^{-1/2}.
\end{aligned}
\end{equation}
In addition, the velocity obeys the sharpened $L^2$ bounds
\begin{equation}\label{main:speed}
\begin{aligned}
 \|u(t)\|_2+\sqrt\tau\,\|\partial_3u(t)\|_2
      &\le C\eps\tau^{-3/4},\\
 \|\partial_3^2u\|_{L^2(I_T;L^2)}&\le C\eps T^{-5/4}.
\end{aligned}
\end{equation}
The window estimates in \eqref{main:win} and \eqref{main:speed} remain
valid on $[0,1]$ with $T$ replaced by $1$. In particular,
$\int_0^t\|\nabla u\|_\infty\dd s\le C\eps\log(2+t)$ for all
$t\ge0$.
\end{theorem}

At $M=3/2$, the $H^{3/2}$ norm alone need not control
$\|u_0\|_\infty$. For $b_0$, the same norm together with the
magnetic moment in \eqref{main:data} for $m>2$ gives
$b_0\in C^\gamma\subset L^\infty$ for some $\gamma>0$
(see Section~\ref{lab:integrability}). This explains the different
starting times in \eqref{main:sup}.
On $[0,1]$, \eqref{main:top} already implies \eqref{main:speed}
since $M\ge3/2$ and $\tau\le2$.

\begin{corollary}[Magnetic derivatives]\label{main:grad}
Under the assumptions of Theorem~\ref{main:thm}, the following
estimates hold with $C$ depending only on $(M,m,k)$.
If $3/2<k<5/2$, then with $\gamma_0=k-3/2$ and $p_0=2/(1-\gamma_0)$,
\begin{equation}\label{main:mixed}
 \|b\|_{C^{\gamma_0}}+\|\nabla_h b\|_{L_x^\infty L_h^{p_0}}
      +\sqrt\tau\,\|\partial_3 b\|_{L_x^\infty L_h^{p_0}}
 \le C\eps\tau^{-1/2}.
\end{equation}
At the endpoint $M=k=3/2$,
\begin{equation}\label{main:bmo}
 \|\nabla_h b\|_{L_x^\infty L_h^2}
 +\sqrt\tau\,\|\partial_3 b\|_{\mathrm{BMO}_x(L_h^2)}
 \le C\eps\tau^{-1/2},
\end{equation}
where the seminorm is given by the supremum of
$|I|^{-1}\int_I\|g-g_I\|_{L_h^2}\dd x$ over all bounded intervals
$I\subset\R$, with $g_I=|I|^{-1}\int_I g\dd x$. Finally, if $M>5/2$,
then
\begin{equation}\label{main:lip}
\begin{aligned}
 \|\nabla_h b\|_\infty+\sqrt\tau\,\|\partial_3 b\|_\infty
 &\le C\eps\tau^{-1/2}\mathfrak l_k(\tau),\\
 \mathfrak l_k(\tau)&=
 \begin{cases}
 1,& k>5/2,\\
 \sqrt{\log(2+\tau)},& k=5/2,\\
 \tau^{(5/2-k)/(4(M-k))},& 3/2<k<5/2 .
 \end{cases}
\end{aligned}
\end{equation}
\end{corollary}

The proof of Theorem~\ref{main:thm} also applies to any finite
$m\ge0$ satisfying the corresponding row of the table. We state it
for $0\le m\le3$ because in this range $\sigma>3$ is equivalent
to $M+m>6$. The critical set $\sigma=3$ consists of the line
$M+m=6$ with $m\le M$ and the additional branch $m=3$, $M<3$.
We have $k_*=(M+m-1)/2$ for $m\le M$, whereas
$k_*=\min\{M,m-1/2\}$ for $m>M$. For instance, $(M,m)=(7,3)$
allows $k=9/2$, and $m=0$ with $M>4$ already gives the field bound
in \eqref{main:sup}. Proposition~\ref{sharp:prop} tests these
thresholds and the slice norm in \eqref{main:bmo}.

\subsection{Linearized mechanisms, Eulerian obstructions, and architecture of the proof}
The linearized evolution has characteristic exponents $-\mu,-\nu$,
where
\[
 \mu,\nu=\tfrac12\big(\rho^2\pm\sqrt{\rho^4-4z^2}\big).
\]
When $|z|\le\rho^2/4$ and $\rho>0$, the fast rate $\mu$ is comparable
to $\rho^2$ and the slow rate $\nu=z^2/\mu$ to $z^2/\rho^2$.
Within this real-root region, the slow mode persists for
$|z|\le C\rho/\sqrt{\tau}$, even at large $\rho$.
The width of this band suggests a factor $\tau^{-1/4}$ in $L^2$
and another $\tau^{-1/2}$ for each vertical derivative if one
spends a spatial derivative. The two main difficulties are to
control the nonlinear source on this band and to estimate the
time integral of the magnetic energy on positive annuli.

\emph{Time integration near the horizontal plane.}
Consider the induction tensor $\mathcal F=u\otimes b-b\otimes u$.
At the target rates in \eqref{main:field} and \eqref{main:win},
estimating each window separately would give
\[
 \int_{I_T}|\widehat{\divg\mathcal F}(s,\xi)|\dd s
 \le C\rho\sqrt T\,\|u\|_{L^2(I_T;L^2)}
                    \|b\|_{L^\infty(I_T;L^2)}
 \le C\rho\,\eps^2.
\]
Summing this bound costs a logarithm when slow damping does not
truncate the sum. We therefore integrate in time before taking
absolute values.
The derivatives $D_t=\partial_t+u\cdot\nabla$ and $D_B=B\cdot\nabla$
commute, so the scalar resolvent $(D_B+\lambda_{\rm r})^{-1}$ with
$\lambda_{\rm r}>0$, applied componentwise,
commutes with $D_t$. We use the Laplace representation of the
resolvent \cite{Arendt} for an auxiliary transport semigroup.
In Section~\ref{low:section} this representation splits the time
integral into endpoint terms and a remainder bounded with a factor
$|z|^{1/2}$.
The endpoints involve $\|b\|_{L_x^1L_h^2}^2\le C\|b\|_2\|xb\|_2$.
The powers of time in \eqref{main:field} and \eqref{main:mom} cancel
in this product, which is why we estimate decay and moments together.

\emph{Magnetic energy and the endpoint.}
Section~\ref{lab:section} supplies horizontally damped
profiles along the initial magnetic field. We transport the matrix
coefficients formed from these profiles. For a positive annulus
the matrix difference $\mathsf R$ combines with the velocity in
\[
 \Gamma_j=\Delta_j\mathsf R+\mathcal K_j u,\qquad
 \mathcal K_j=\nabla\Delta_j(-\Delta)^{-1}.
\]
The term $\Delta_j\nabla u$ cancels $\mathcal K_j\Delta u$.
Commutation supplies a second identity along $B$, so integration
by parts gives the positive term
$\langle\mathcal K_j b,\nabla\Delta_j b\rangle=\|\Delta_j b\|_2^2$.
After closing the bootstrap we obtain the annular estimate
$\|\Delta_j b\|_{L^2([1,2T];L^2)}\le C\eps\,2^{-jk}T^{1/4}$
for $j\ge0$.
At $k=3/2$ the Sobolev square sum alone cannot bound the spatial
supremum. We sum in $\ell^1$ up to the moving index $J(t)=A_0(1+t)$
and use a limiting matrix $A$ with $AB=e_3$ to separate the angular
regions of the tail. When $M>k$, the metric $\mathsf M=A^{\mathsf T}A$
cancels the leading stretching term in the top magnetic energy.
This avoids exponentiating the logarithmic upper bound on the
integrated velocity gradient. In estimating the errors, we take
time norms before summing the blocks \cite{CheminLerner}, adapt
the product estimates of \cite{BCD,DanchinFourier} to moving
weights, and estimate pressure through increments
\cite{ConstantinPressure}.

\emph{Directional derivatives and velocity decay.}
Let $L=\mathbb P D_B$, where the Leray projection $\mathbb P$ ensures
that $Lf$ and $L^2f$ are solenoidal. Using $[D_t,D_B]=0$ before
projecting, we reduce the commutator of $L$ with the projected
material derivative to projected products involving first derivatives
of $u$ and $b$. The commutator of $L$ with the Laplacian has
divergence form. These identities allow us to estimate $Lf$ and
$L^2f$ at Sobolev orders $k-1$ and $k-2$, respectively, and to
recover the physical vertical derivatives. At $k=3/2$ the second
estimate reaches $H^{-1/2}$.
Combining directional dissipation at high frequencies with integration
by parts in time for the low-frequency magnetic stress gives an extra
half power of decay in $L^2$ for $u$ and $\partial_3u$ and a
time-window bound for $\partial_3^2u$.

Section~\ref{sec:setup} specifies the bootstrap norms and the order
of choices. Sections~\ref{lab:section} and~\ref{tail:section}
construct the matrix coefficients and estimate the tail.
Sections~\ref{low:section} and~\ref{sec:field} treat the low
frequencies and the positive annuli, respectively.
Section~\ref{sec:dir} derives both directional equations and
estimates $Lf$. Section~\ref{sec:close} closes the bootstrap,
propagates the top order $M$, estimates $L^2f$ and
proves \eqref{main:speed}. Section~\ref{sec:limit} passes from smooth
approximations to the data in \eqref{main:data} and proves
Corollary~\ref{main:grad}, including a Hilbert-valued mean
oscillation estimate in the setting of \cite{Stein}.
Section~\ref{sec:sharp} tests the rates by linearization.

\section{Functional framework and bootstrap architecture}\label{sec:setup}
We use the row gradient $(\nabla v)_{ij}=\partial_jv_i$ and take
matrix divergence in the second index. More generally, divergence
contracts the last index of a tensor. With
\[
 D_t=\partial_t+u\cdot\nabla,\qquad D_B=\partial_3+b\cdot\nabla,
 \qquad\mathbb Q=\nabla\Delta^{-1}\divg,\qquad \mathbb P=I-\mathbb Q,
\]
the quadratic tensors in \eqref{main:pde} are
$Q=b\otimes b-u\otimes u$ and $\mathcal F=u\otimes b-b\otimes u$.
We fix the pressure by $\pi=\Delta^{-1}\divg\divg Q$, so that
$\nabla\pi=\mathbb Q\divg Q$. We apply $L=\mathbb P D_B$ to each
field of a pair and write
\[
 F=Lf=(Lu,Lb),\qquad W=L^2f=(L^2u,L^2b).
\]
Here $L^2$ acting on a field means the composition of $L$ with
itself. Since $D_tb=\partial_3u+b\cdot\nabla u$ and $e_3$ is
constant, the product rule gives
\begin{equation}\label{setup:frozen}
 D_tB=(\nabla u)B,\qquad
 [D_t,D_B]g=\big(D_t B-(\nabla u)B\big)\cdot\nabla g=0,
\end{equation}
whereas the projected operators have the commutator computed in
Section~\ref{sec:dir}. For real fields our $L^2$ pairings are
\[
 \langle u,v\rangle=\int_{\R^3}u\cdot v\dd X,\qquad
 \langle M_1,M_2\rangle
 =\int_{\R^3}\operatorname{tr}(M_1^{\mathsf T}M_2)\dd X .
\]
We specify when a complex test is bilinear. The symbols $\lesssim$
and $\simeq$ denote an upper bound and two-sided bounds, respectively,
up to positive constants depending on the indices, dimension and
fixed cutoffs. We indicate other dependencies separately.
From Section~\ref{sec:start} through
Section~\ref{sec:close} we estimate smooth solenoidal solutions
on $[0,S]$ as constructed in Section~\ref{sec:limit}. The a priori
bounds used for passage to the limit are independent of $S$ and
of the approximation parameter.

\subsection{Frequency blocks, weighted spaces, and bootstrap architecture}\label{setup:lowquant}
We employ a smooth inhomogeneous radial Littlewood--Paley
decomposition $\Delta_{-1}+\sum_{j\ge0}\Delta_j=I$ as in
\cite[Chapter~2]{BCD}, writing $g_j=\Delta_j g$, $\lambda_j=2^j$ for
$j\ge0$, and $\lambda_{-1}=1$. We take the annular supports inside
$\lambda_j/2\le\rho\le4\lambda_j$. We reserve $f_0,u_0,b_0$ for the
initial data and $g_0$ in Section~\ref{lab:section} for the normalized
initial magnetic perturbation. In formulas indexed by $j$, the
block convention $f_j=\Delta_j f$ also applies at $j=0$, and
likewise for $u_j,b_j$. We write $\Delta_j$ explicitly on initial
data and use $\Delta_0 f,\Delta_0 u,\Delta_0 b$ when singling out
the index-zero blocks of the evolving fields. We use $(g)_i$
for a vector component when confusion with the block $g_i$ is possible.
The notation $g_{\sim j}$ refers to the enlarged annular input in
Section~\ref{tail:kernel-section}.
We index the inhomogeneous horizontal blocks
$\Delta_{\lambda_{\rm h}}^h$ by dyadic scale $\lambda_{\rm h}=1,2,4,\ldots$,
where $1$ denotes the bottom ball. Unless stated otherwise, all $L^q$ norms in time are
evaluated before summing the blocks, following
\cite{BCD,CheminLerner}.

At $k>3/2$ the factor $\lambda_j^{3/2-k}$ in the supremum estimate
is square summable. At $M=k=3/2$ this gain disappears. We keep
the square sum and add a weighted absolute sum that controls the
blocks up to $J(t)$, leaving the higher blocks to the tail estimate.
Thus we use the first pair below in both regimes and the second
only at the endpoint,
\begin{equation}\label{setup:choices}
\begin{aligned}
 &(\vartheta_j,\mathfrak s)=(1,2)\quad\text{or}\quad
                   (\omega_j,1),\\
 &\omega_j(t)=2^{-\delta(j-J(t))_+},\qquad J(t)=A_0(1+t),
                     \qquad 0<\delta<1/4 ,
\end{aligned}
\end{equation}
where $A_0>0$ will be chosen after estimating the high-frequency tail
in Section~\ref{tail:section}. For $1\le q\le\infty$ and any time
interval $I$, we define
\begin{equation}\label{setup:Y}
 \|g\|_{\Yn{\alpha}{q}(I)}
 =\sum_{(\vartheta,\mathfrak s)}
 \left\|\left(\lambda_j^\alpha\|\vartheta_j g_j\|_{L^q(I;L^2)}\right)_j
 \right\|_{\ell^{\mathfrak s}} ,
\end{equation}
and we write $\mathcal Y_2^{\alpha,q}(I)$ when only the first pair
$(1,2)$ is retained. The same notation applies to any sequence indexed
by $j$ with its $j$th entry in place of $g_j$. Since
$\omega_j(t)\le2^{-\delta(j-2A_0)_+}$ for $0\le t\le1$,
Cauchy--Schwarz gives
\[
 \|g\|_{\Yn{\alpha}{q}([0,1])}
 \le C(A_0,\delta)\|g\|_{\mathcal Y_2^{\alpha,q}([0,1])}.
\]
Only unweighted estimates determine $A_0$, so this comparison
is used after fixing $A_0$ and before choosing the size of the data.

We truncate physical time intervals at the current terminal time $S$.
The large-time argument starts at $S=1$. Unless otherwise specified,
window suprema include $I_{\rm init}=[0,1]$ and $I_1=[1,2]$ as
distinct windows of scale one. A sum covering the evolution from
time zero counts $I_{\rm init}$ separately at scale one. Sums from
time one omit it. We put $h=1$ on $I_{\rm init}$ and $h=T^{-1/2}$
on $I_T$, and define
\begin{equation}\label{setup:boot}
\begin{aligned}
 \mathcal B&=\sup_T\|\tau^{1/4}f\|_{\Yn{k}{\infty}(I_T)},\qquad
 \mathcal A=\sup_T\|\tau^{1/4}\nabla u\|_{\Yn{k}{2}(I_T)},\\
 \mathcal D&=\sup_T\left(
 \|\tau^{3/4}(F,\partial_3 f)\|_{\Yn{k-1}{\infty}(I_T)}
 +\|\tau^{3/4}(\nabla(Lu),\partial_3\nabla u)\|_{\Yn{k-1}{2}(I_T)}\right).
\end{aligned}
\end{equation}
We also track the field size, the moments and three velocity norms,
\[
\begin{aligned}
 B_*&=\sup_{t\le S}\tau^{1/4}\|f(t)\|_2,&
 U_\infty&=\sup_T T^{1/2}\|u\|_{L^2(I_T;L^\infty)},\\
 Z_b&=\sup_{t\le S}\tau^{-1/4}\|xb(t)\|_2,&
 Z_u&=\sup_{t\le S}\tau^{-3/4}\|xu(t)\|_2,\\
 U_{\rm all}&=\sup_T T^{1/4}\|u\|_{L^2(I_T;L^2)},&
 U_{\rm vert}&=\sup_T T^{3/4}\|\partial_3u\|_{L^2(I_T;L^2)} .
\end{aligned}
\]
The matrix $\mathsf P(t)=\mathsf P^{[t]}(t)$ is obtained by
solving $D_t\mathsf P^{[v]}=-\mathsf P^{[v]}\nabla u$ at fixed
parameter $v$ with the initial profiles of Section~\ref{lab:section}.
We use its difference from the identity in two norms,
\[
 \mathsf R=I-\mathsf P,\qquad
 X_R=\sup_T T^{-1/4}\|\mathsf R\|_{\Yn{k}{\infty}(I_T)} .
\]
Proposition~\ref{frame:angleprop} also constructs a limiting matrix
$A$ satisfying $AB=e_3$. Of the two norms of $\mathsf R$, only the
spatial supremum enters the bootstrap size
\begin{equation}\label{setup:size}
\begin{aligned}
 \mathcal M={}&\eps+\mathcal B+\mathcal A+\mathcal D+
 B_*+Z_b+Z_u+U_{\rm all}+U_{\rm vert}+U_\infty\\
 &+\sup_{t\le S}\left(\tau^{1/2}\|b(t)\|_\infty+\|\mathsf R(t)\|_\infty\right)
      +\sup_{1\le t\le S}\tau^{1/2}\|u(t)\|_\infty\\
 &+\sup_T\|\tau^{1/2}\nabla u\|_{L^2(I_T;L^\infty)} .
\end{aligned}
\end{equation}
The weights inside the time suprema ensure continuity when a new
dyadic interval opens. On a singleton the block supremum is the
value of the continuous representative and the integral vanishes.
On each window, fixed powers of $\tau$ are comparable to the corresponding
powers of $T$. We retain the actual time in $J(t)$ and $\omega_j(t)$.
The norm $\|u\|_{\Yn{k}{2}(I_T)}$ is controlled by $U_{\rm all}$ on
the bottom block and by $\mathcal A$ on positive annuli.

\begin{proposition}[Bootstrap closure and parameter hierarchy]\label{setup:prop}
Fix the indices of Theorem~\ref{main:thm}. We suppress dependence
on the fixed regularity and weight exponents in constants such as
$C(A_0)$. On the initial window
the quantities in \eqref{setup:size} and $X_R$ are bounded by
$C(A_0)\eps$ for sufficiently small data. This assertion holds on
shorter initial intervals with terms starting at $t=1$ omitted.
For $S\ge1$, assume $\mathcal M\le c_0$ on $[0,S]$. Then
\[
 \mathcal M+X_R\le C(A_0,N)K_*,\qquad K_*=\eps+\mathcal M^2 .
\]
Only finiteness of $X_R$ is used to obtain this improvement.
The choices are made in the following order.
\begin{enumerate}
\item Fix the regularity and weight exponents of Sections~\ref{sec:setup}
and~\ref{lab:section}, including $0<\theta_0<\eta$ in the endpoint
tail estimate. The large constant $\Lambda$ in the directional
splitting of Section~\ref{sec:damping} is fixed from numerical
energy constants.
\item At the endpoint fix the aperture $\alpha_{\rm cone}$, then a
sufficiently small upper bound for
$\|\mathsf R\|_\infty+\|A-I\|_\infty$. The unweighted estimates
determine the growth constants and hence an admissible $A_0$.
For $k>3/2$ the moving weight is absent.
\item Fix the large frequency cutoff $N$, then the small bootstrap
threshold $c_0$, and finally the upper bound on $\eps$. The geometric
smallness used above follows from $\mathcal M\le c_0$ and
Proposition~\ref{frame:angleprop} with these choices.
\end{enumerate}
Consequently $\mathcal M+X_R\lesssim\eps$ on every interval of
smooth existence.
\end{proposition}

We prove the proposition for the data of Section~\ref{sec:result},
starting in Section~\ref{sec:start} and closing the argument in
the first subsection of Section~\ref{sec:close}. We then propagate
order $M$ when $M>k$, estimate $F$ at the top order, recover the
second direction from $W$, and prove \eqref{main:speed}.

\subsection{Weighted paraproduct and commutator estimates}\label{sec:rules}
We adapt the unweighted product estimates in
\cite[Proposition~2.3 and Corollary~2.1]{DanchinFourier}.

\begin{lemma}\label{setup:blocklemma}
Let $\alpha>\delta$ and $1\le q,q_1,q_2,q_3,q_4\le\infty$ with
$q_1^{-1}+q_2^{-1}=q_3^{-1}+q_4^{-1}=q^{-1}$.
On any common time interval,
\begin{align}
 \|vg\|_{\Yn{\alpha}{q}}&\lesssim
 \|v\|_{L^{q_1}L^\infty}\|g\|_{\Yn{\alpha}{q_2}}
 +\|g\|_{L^{q_3}L^\infty}\|v\|_{\Yn{\alpha}{q_4}}, \label{setup:tame}\\
 \|v\nabla g\|_{\Yn{k-1}{q}}&\lesssim
 \|v\|_{L^{q_1}L^\infty}\|g\|_{\Yn{k}{q_2}}
 +\|g\|_{L^{q_3}L^\infty}\|v\|_{\Yn{k}{q_4}}, \label{setup:gradprod}\\
 \|([\Delta_j,u\cdot\nabla]g)_j\|_{\Yn{\alpha}{q}}
 &\lesssim \|\nabla u\|_{L^{q_1}L^\infty}\|g\|_{\Yn{\alpha}{q_2}}
       +\|g\|_{L^{q_3}L^\infty}\|\nabla u\|_{\Yn{\alpha}{q_4}}. \label{setup:comm}
\end{align}
When only the first pair $(1,2)$ is used, one may take $\delta=0$.
Also, \eqref{setup:gradprod} remains valid with $k$ replaced by
any $a>1+\delta$. These bounds also hold pointwise in time with
the weights evaluated at that time. No divergence condition on $u$
is needed for \eqref{setup:comm}.
\end{lemma}

\begin{proof}
Split each product into high--low, low--high and comparable
frequency interactions. Assign the weight $\vartheta_i$ to one high
input. At the actual time of the product,
\[
 (i-J(t))_+-(j-J(t))_+\le(i-j)_+,\qquad
 \frac{\vartheta_j(t)}{\vartheta_i(t)}
 \lesssim 2^{\delta(i-j)}\quad(j\le i+C).
\]
Applying H\"older's inequality in time and then summing gives the
kernel $2^{-(\alpha-\delta)(i-j)}$ in \eqref{setup:tame}. The
companion factor is a smooth low pass or a bounded number of
blocks controlled in the spatial supremum norm. In
\eqref{setup:gradprod} the derivative falls only on $g$. On either
a low pass of $g$ or a block of $g$ at frequency comparable to
$\lambda_i$, it costs at most $C\lambda_i$, leaving the summable
exponent $k-1-\delta$.

In \eqref{setup:comm} keep the low velocity inside the commutator.
For a low pass of $u$ below $j-C$, the input $g$ has frequency
comparable to $\lambda_j$. The first absolute moment
$C\lambda_j^{-1}$ of the block kernel cancels the derivative on
this input, leaving $\|\nabla u\|_\infty$. Keep $u_{-1}$ inside
the commutator also for bounded $j$, where only bounded input
frequencies occur. For the remaining $i\ge0$, $j\le i+C$, use
\[
 \|u_i\|_2\lesssim\lambda_i^{-1}\|\nabla u_i\|_2,\qquad
 \|\nabla g_{\le i+C'}\|_\infty+\|\nabla g_j\|_\infty
 \lesssim\lambda_i\|g\|_\infty .
\]
Indeed $\Delta_j(u_i\cdot\nabla g)$ sees only $g$ through $i+C'$
and the subtracted term is $u_i\cdot\nabla g_j$. The same summable
kernel applies, including $j=-1$ since $\lambda_{-1}=1$.
\end{proof}

\subsection{Initialization on the unit interval}\label{sec:start}
On $[0,t]\subset[0,1]$, set
\[
 E(t)=\|f\|_{\mathcal Y_2^{k,\infty}([0,t])}
           +\|\nabla u\|_{\mathcal Y_2^{k,2}([0,t])}.
\]
For $k>3/2$ the ordinary block estimate \eqref{tail:cl} with
$m_j=\lambda_j^k$ uses only the preceding product and commutator
bounds. On $[0,t]$ Sobolev embedding and Cauchy--Schwarz give
\[
 \int_0^t\big(\|\nabla u\|_\infty+\|u\|_\infty^2+
                       \|b\|_\infty^2\big)\dd s
 \lesssim E(t)+E(t)^2.
\]
Thus $E(t)^2\lesssim\eps^2\exp(C(E(t)+E(t)^2))$, and continuity
from $t=0$ gives $E(t)\lesssim\eps$.
When $k=3/2$, \eqref{tail:initial} supplies the
same bound together with
$\|\nabla u\|_{L^2(0,1;L^\infty)}+\|b\|_{L^\infty(0,1;L^\infty)}
+\|u(1)\|_\infty\lesssim\eps$, without requiring any $L^\infty$ bound
on $u_0$.
Here \eqref{tail:cl} is the unweighted block energy estimate with
the indicated power weights. The proof of \eqref{tail:initial}
uses only this estimate, the initial profiles, the heat equation
and the transport bounds on the initial window. In particular
\eqref{frame:initial} is applied there only after estimating
$\nabla u$. Neither argument uses the large-time improvement.

In both regimes, the same Bony splitting gives
\[
 \|v g\|_{H^q}\lesssim(\|v\|_\infty+\|v\|_{H^k})\|g\|_{H^q},
 \qquad q=k-1,\ k-2,
\]
as follows. For high $v_i$ ($i\ge0$), bound the low pass of $g$ in $L^\infty$
by $(\sum_{l<i}\lambda_l^{3-2q})^{1/2}\|g\|_{H^q}$. We have
\[
 \lambda_i^q\Big(\sum_{l<i}\lambda_l^{3-2q}\Big)^{1/2}
 \lesssim
 \begin{cases}
 \lambda_i^{3/2},& q<3/2,\\
 (1+i)^{1/2}\lambda_i^{3/2},& q=3/2,\\
 \lambda_i^q,&q>3/2
 \end{cases}
 \quad\lesssim\lambda_i^k ,
\]
since $k\ge3/2$ and $k-q\ge1$. For comparable inputs use
$L^1$ to $L^2$ Bernstein at the output. After weighting the inputs
by $\lambda_i^k$ and $\lambda_i^q$, the factor is bounded by
$C2^{-(q+3/2)(i-j)}\lambda_i^{3/2-k}$ for $j\le i+C$, with
$q+3/2\ge1$ and $\lambda_i^{3/2-k}\le1$. A low pass of $v$ is
controlled directly by $\|v\|_\infty$.
The same estimate holds for the $\ell^2$ sum of
block suprema with matching time norms. Consequently, writing
$F=\partial_3 f+\mathbb P(b\cdot\nabla f)$ and
$W=\partial_3 F+\mathbb P(b\cdot\nabla F)$ with $b$ as multiplier
controls $F,\partial_3 f$ at order $k-1$ and $W$ at order $k-2$ by
$C\eps$. The identity
$\nabla(Lu)=\partial_3\nabla u+\nabla\mathbb P(b\cdot\nabla u)$
and \eqref{setup:tame} give the remaining derivative bound since
\[
 \|b\cdot\nabla u\|_{\mathcal Y_2^{k,2}([0,1])}
 \lesssim \|b\|_{L^\infty_{t,X}}\|\nabla u\|_{\mathcal Y_2^{k,2}}
   +\|\nabla u\|_{L^2_tL^\infty}\|b\|_{\mathcal Y_2^{k,\infty}}
 \lesssim\eps^2 .
\]
The initial velocity bounds also give \eqref{frame:initial}.

To initialize both moments, set
$\mathfrak Z_{\rm init}=\sup_{s\in I_{\rm init}}\|xf(s)\|_2$.
Since $k+1\ge5/2>3/2$, we have
$\|u\|_{L^2_tL^\infty}\lesssim\|u\|_{L^2_tH^{k+1}}\lesssim\eps$
on $I_{\rm init}$. Together with the preceding bounds this gives
\[
 \|f\|_{L^\infty_t L^2}+\|b\|_{L^\infty_{t,X}}
       +\|u\|_{L^2_t L^\infty}\lesssim\eps .
\]
The pressure is a multiplier of order zero applied to $Q$. Hence
\[
 \|(u\otimes u,b\otimes b,u\otimes b,\pi)\|_{L^2_tL^2}
 \lesssim\|f\|_{L^\infty_tL^2}
   \big(\|u\|_{L^2_tL^\infty}+\|b\|_{L^\infty_{t,X}}\big)
 \lesssim\eps^2 .
\]
In the joint energy test of Section~\ref{low:moments}, justified
there by bounded weights, the linear coupling contributes at most
$C\eps \mathfrak Z_{\rm init}$ and the diffusion correction at most $C\eps^2$.
The quadratic terms and the pressure contribute at most
$C\eps^2 \mathfrak Z_{\rm init}$. Thus
\[
 \mathfrak Z_{\rm init}^2\lesssim\eps^2+(\eps+\eps^2)\mathfrak Z_{\rm init},
 \qquad \mathfrak Z_{\rm init}\lesssim\eps ,
\]
independently of the large-time bootstrap.

\section{Horizontally damped initial profiles and matrix transport}\label{lab:section}

Solving $D_{B_0}U=b_0$ without damping would require control of a
primitive along the initial magnetic field $B_0=e_3+b_0$. Even for
the linearized equation $\partial_x U=b_0$, a nonzero vertical
integral of $b_0$ prevents the primitive from decaying at both ends
of the $x$-axis. The moment in \eqref{main:data} does not impose
this cancellation. We add $\Lambda_{h,\ell}=\ell^{-1}\Lambda_h$ to
$D_{B_0}$. The resulting horizontal block estimates give a profile
$U_\ell$ of size $O(\eps\sqrt\ell)$ in $H^{k+1}$ and a residual
$V_\ell=\Lambda_{h,\ell}U_\ell$ of size $O(\eps/\sqrt\ell)$ in
$H^{k+\eta}$.

On a window of length $T$, the choice $\ell=\sqrt T$ balances the
profile bound with $\sqrt T$ times the residual bound, as required
by the time $L^2$ estimate for the dissipative term in
Section~\ref{sec:field}. Cubic Hermite interpolation between
successive dyadic nodes gives a differentiable family of initial
coefficients. Transporting these coefficients yields $\mathsf P$,
with the block estimate of Lemma~\ref{frame:blocklemma}. Along a
subsequence as $\ell\to\infty$, the residual vanishes uniformly and
the transported matrices converge to a matrix $A$ satisfying $AB=e_3$.
It determines the angular cutoffs in Section~\ref{tail:section}.

\subsection{Horizontal integrability of the initial field}\label{lab:integrability}

When $k>3/2$, we set $s_h=k+1/2$ and $\rho_h=\eta=0$. At the endpoint
$M=k=3/2$, where $m>2$, we choose $\rho_h>0$ so that
\[
  s_h=2+\rho_h<\min\{m,1+2m/3,5/2\}.
\]
In both cases we fix $0<\gamma<\min\{1/2,(s_h-2)/4\}$. Only at the
endpoint do we impose the further restriction
$\gamma<1-3(s_h-1)/(2m)$ and choose a positive $\eta$ satisfying
\[
  0<\eta<\min\{\gamma,\rho_h/(k+1+\rho_h),m-k\}.
\]
The strict inequality $s_h<1+2m/3$ ensures that such a
$\gamma$ exists at the endpoint.
For horizontal blocks we define
\[
 \mathcal N_{s_h}(g)=
 \left(\sum_{\lambda_{\rm h}} \lambda_{\rm h}^{2s_h}
   \|\Delta_{\lambda_{\rm h}}^h g\|_{L_x^1L_h^2}^2\right)^{1/2},
 \qquad L_h^2=L^2(\R^2).
\]
Then \eqref{main:data} gives
\begin{equation}\label{lab:data}
 \begin{aligned}
 \|b_0\|_{H^k}+\|xb_0\|_2+\|b_0\|_{L_x^2 H_h^{k+\eta}}
      &\lesssim\eps,\\
 \mathcal N_{s_h}(b_0)+\|b_0\|_{L_x^\infty H_h^{s_h-1}}
          +\|b_0\|_{C^\gamma}&\lesssim\eps .
 \end{aligned}
\end{equation}
The first line follows from $k\le M$, using the horizontal $H_h^m$
term at $M=k=3/2$, where $k+\eta<m$.
For $m\le M$, we use
\[
 \left(\int_\R\frac{\dd x}{1+(x/\lambda_{\rm h}^{M-m})^2}\right)^{1/2}
 =\sqrt{\pi}\,\lambda_{\rm h}^{(M-m)/2}.
\]
Cauchy--Schwarz in $x$ with weight $1+(x/\lambda_{\rm h}^{M-m})^2$ gives
\[
  \lambda_{\rm h}^{(M+m)/2}\|\Delta_{\lambda_{\rm h}}^h b_0\|_{L_x^1 L_h^2}
  \lesssim \lambda_{\rm h}^M\|\Delta_{\lambda_{\rm h}}^h b_0\|_2+\lambda_{\rm h}^m\|x\Delta_{\lambda_{\rm h}}^h b_0\|_2 .
\]
For $m>M$ we use $1+x^2$ at each scale and the
$L_x^2 H_h^m$ bound on $\langle x\rangle b_0$. In either case
$s_h\le\sigma$, so summing the squared estimates over $\lambda_{\rm h}$ gives
the bound for $\mathcal N_{s_h}(b_0)$.

When $k>3/2$, Cauchy--Schwarz in $z$ gives the slice bound because
$\int_\R\langle\xi\rangle^{-2k}\dd z=C_k\langle\xi_h\rangle^{1-2k}$.
Sobolev embedding gives the H\"older bound since $\gamma<k-3/2$.
At $M=k=3/2$ we have
\[
 \frac{2a}{3}+\frac{s_h-1}{m}<1
 \quad\Longleftrightarrow\quad
 a<\frac32\left(1-\frac{s_h-1}{m}\right).
\]
The upper endpoint exceeds $1/2+\gamma$ by the choice of $\gamma$.
Taking $a$ strictly between these numbers yields
\[
 \langle z\rangle^a\langle\xi_h\rangle^{s_h-1}
 \lesssim \langle\xi\rangle^{3/2}+\langle\xi_h\rangle^m,
\]
so $\|b_0\|_{H_x^a H_h^{s_h-1}}\lesssim\eps$. Sobolev embedding
first in $x$ and then in $x_h$ gives both remaining bounds in
\eqref{lab:data}, as $s_h-1>1+\gamma$.

Since $\|b_0\|_\infty\lesssim\eps$, we may define
\[
 \varpi=(1+b_{0,3})^{-1},\qquad g_0=\varpi b_0,\qquad
 g_{0,h}=(g_{0,1},g_{0,2}).
\]
The horizontal product estimate
\[
 \mathcal N_{s_h}(q_1q_2)\lesssim
 \|q_1\|_\infty\mathcal N_{s_h}(q_2)
       +\|q_2\|_\infty\mathcal N_{s_h}(q_1)
\]
follows as in \eqref{setup:tame}, with integration in $x$ before
summation over blocks. In the Sobolev norms we use the corresponding
product estimates with one factor in $L^\infty$, and in the moment
norm we put the weight on one factor. For any of the norms in
\eqref{lab:data}, denoted here by $\|\cdot\|_{\mathcal X}$, induction
in the product estimate gives, for some $C\ge1$,
\[
 \|(b_{0,3})^n\|_{\mathcal X}
 \le n(C\|b_{0,3}\|_\infty)^{n-1}\|b_{0,3}\|_{\mathcal X}
 \qquad(n\ge1).
\]
Thus for small $\eps$ the geometric series for $\varpi-1$ converges
in each norm, and both $\varpi-1$ and $g_0$ satisfy the bounds in
\eqref{lab:data}.
Using $\varpi-1=-g_{0,3}$ and $s_h>2+\gamma$, horizontal Bernstein
and Cauchy--Schwarz give
\begin{equation}\label{lab:integral}
 \int_\R\|g_0(\cdot,x)\|_{C_h^{1,\gamma}}\dd x
 \lesssim\sum_{\lambda_{\rm h}}\lambda_{\rm h}^{2+\gamma}\|\Delta_{\lambda_{\rm h}}^h g_0\|_{L_x^1L_h^2}
 \lesssim\eps .
\end{equation}

\subsection{The damped initial equation}

Recall that $D_{B_0}=B_0\cdot\nabla$ and
$\Lambda_{h,\ell}=\ell^{-1}\Lambda_h$, where $\Lambda_h=\langle D_h\rangle$
has symbol $\langle\xi_h\rangle$. At any damping length $\ell\ge1$
we consider
\begin{equation}\label{lab:equations}
 (D_{B_0}+\Lambda_{h,\ell})U_\ell=b_0,\qquad V_\ell=\Lambda_{h,\ell} U_\ell .
\end{equation}

\begin{proposition}\label{lab:initial}
For sufficiently small $\eps$, equation \eqref{lab:equations} has a
unique solution $U_\ell\in H^{k+1}$ for each $\ell\ge1$. The estimates
below are uniform in $\ell$.
\begin{align}
 \|U_\ell\|_{C^{1,\gamma}}+\ell\|V_\ell\|_{C^\gamma}
       &\lesssim\eps,\label{lab:regularity}\\
 \|U_\ell\|_{H^{k+1}}+\|U_\ell\|_{L_x^2 H_h^{k+1+\rho_h}}
          +\ell\|V_\ell\|_{H^{k+\eta}}
       &\lesssim\eps\sqrt\ell .\label{lab:damped}
\end{align}
\end{proposition}

\begin{proof}
Dividing \eqref{lab:equations} by $1+b_{0,3}$ yields
\begin{equation}\label{lab:divided}
 (\partial_x+g_{0,h}\cdot\nabla_h+\Lambda_{h,\ell})U_\ell
       =g_0-(\varpi-1)\Lambda_{h,\ell} U_\ell .
\end{equation}
Writing $U_{\ell,\lambda_{\rm h}}=\Delta_{\lambda_{\rm h}}^h U_\ell$, we first establish
\begin{equation}\label{lab:horizontal}
 \mathcal H_\ell(U_\ell):=
 \left\|\left(\lambda_{\rm h}^{s_h}
 \left[\sup_x\|U_{\ell,\lambda_{\rm h}}(x)\|_{2,h}
       +\ell^{-1}\lambda_{\rm h}\int_\R\|U_{\ell,\lambda_{\rm h}}(x)\|_{2,h}\dd x\right]\right)_{\lambda_{\rm h}}
 \right\|_{\ell^2}\lesssim\eps .
\end{equation}
We work on $[-R_0,R_0]$ with zero data at $x=-R_0$ and apply
the orthogonal projection $\Pi_n^h$ onto the horizontal Fourier ball
of radius $n$ to \eqref{lab:divided}. The resulting linear integral
equation in the projected subspace of $L_h^2$ has integrable operator
norm. The projection $\Pi_n^h$ commutes with each $\Delta_{\lambda_{\rm h}}^h$.
Its bounded Fourier support leaves only finitely many nonzero blocks
of the projected solution $U^{(n,R_0)}$. Thus $\mathcal H_\ell(U^{(n,R_0)})$ is finite with the
supremum and integral restricted to this interval. We suppress
$n,R_0$ below. The projection drops out of each block pairing, and
$\Lambda_{h,\ell}\ge c\ell^{-1}\lambda_{\rm h}$ on the $\lambda_{\rm h}$-block
including the bottom ball. Testing by $U_{\ell,\lambda_{\rm h}}$ and dividing by
a regularization of its horizontal $L^2$ norm gives, in the limit,
\[
 \begin{aligned}
 (\partial_x+c\ell^{-1}\lambda_{\rm h})\|U_{\ell,\lambda_{\rm h}}\|_{2,h}
 &\lesssim \|\nabla_h g_{0,h}\|_{\infty,h}\|U_{\ell,\lambda_{\rm h}}\|_{2,h}\\
 &\quad+\|[g_{0,h}\cdot\nabla_h,\Delta_{\lambda_{\rm h}}^h]U_\ell\|_{2,h}\\
 &\quad+\|\Delta_{\lambda_{\rm h}}^h(g_0-(\varpi-1)\Lambda_{h,\ell} U_\ell)\|_{2,h}.
 \end{aligned}
\]
Here $\|\cdot\|_{q,h}=\|\cdot\|_{L_h^q}$ for $q=2,\infty$.
Denote the sum on the right by $\mathfrak g^{\rm prof}_{\ell,\lambda_{\rm h}}(x)$.
Integrating from $-R_0$ to $x_*\in[-R_0,R_0]$ gives
\[
 \|U_{\ell,\lambda_{\rm h}}(x_*)\|_{2,h}
 +c\ell^{-1}\lambda_{\rm h}\int_{-R_0}^{x_*}
      \|U_{\ell,\lambda_{\rm h}}(x)\|_{2,h}\dd x
 \lesssim \int_{-R_0}^{R_0}\mathfrak g^{\rm prof}_{\ell,\lambda_{\rm h}}(x)\dd x .
\]
Taking the supremum in $x_*$ for the first term and setting $x_*=R_0$
for the second controls both parts of \eqref{lab:horizontal}.

When the coefficient frequency is well below $\lambda_{\rm h}$, the first
kernel moment of the commutator cancels the horizontal derivative at
scale $\lambda_{\rm h}$. At coefficient scales $\lambda_{\rm in}\gtrsim\lambda_{\rm h}$, we estimate the
smooth low pass $(\nabla_h U_\ell)_{\le C\lambda_{\rm in}}$ and
the subtracted factor $\nabla_h U_{\ell,\lambda_{\rm h}}$ in $L^\infty$.
The sum with weights
$(\lambda_{\rm h}/\lambda_{\rm in})^{s_h}$ bounds the commutator contribution by
\[
 C\|\nabla_h g_{0,h}\|_{L_x^1L_h^\infty}\mathcal H_\ell(U_\ell)
  +C\mathcal N_{s_h}(g_{0,h})\|\nabla_h U_\ell\|_\infty .
\]
Similarly, the last product in \eqref{lab:divided} contributes at most
\[
 C\|\varpi-1\|_\infty \mathcal N_{s_h}(\Lambda_{h,\ell} U_\ell)
    +C\mathcal N_{s_h}(\varpi-1)\|\Lambda_{h,\ell} U_\ell\|_\infty .
\]
Since $\mathcal N_{s_h}(\Lambda_{h,\ell} U_\ell)\lesssim\mathcal H_\ell(U_\ell)$
and
\[
 \|\nabla_h U_\ell\|_\infty+\|\Lambda_h U_\ell\|_\infty
 \lesssim\sum_{\lambda_{\rm h}}\lambda_{\rm h}^2\sup_x\|U_{\ell,\lambda_{\rm h}}(x)\|_{2,h}
 \lesssim\mathcal H_\ell(U_\ell),
\]
combining these bounds with \eqref{lab:integral} and absorbing
$C\eps\mathcal H_\ell(U_\ell)$ yields \eqref{lab:horizontal} uniformly
in $n$ and $R_0$.

On compact vertical intervals the projected solutions are bounded in
$L_x^\infty H_h^{s_h}$ and their vertical derivatives in $L_x^2 L_h^2$.
Weak compactness on nested intervals as $n\to\infty$ and then
$R_0\to\infty$ gives a solution on $\R^3$. The coefficients are fixed
and bounded, and the projected test functions converge strongly.
For each compactly supported test function the vertical support lies
in $(-R_0,R_0)$ for all sufficiently large $R_0$, so no boundary
term at $x=R_0$ enters the limit.
We pass \eqref{lab:horizontal} to the limit by lower semicontinuity,
first on compact intervals for finitely many blocks and then on the
whole line. In particular, the $L_x^1 L_h^2$ norm on a bounded
interval is convex and continuous on $L_x^2 L_h^2$. Bounding each
squared $L^2$ block norm by the product of its slice supremum and
its $x$-integral yields
\begin{equation}\label{lab:half}
 \|U_\ell\|_{L_x^2H_h^{k+1+\rho_h}}\lesssim
       \sqrt\ell\,\mathcal H_\ell(U_\ell),\qquad k+1+\rho_h=s_h+1/2 .
\end{equation}
From \eqref{lab:divided} we then obtain $\partial_x U_\ell\in L^2$.
For the difference of two $H^1$ solutions, we test the homogeneous
equation in the original form \eqref{lab:equations} against the
difference itself and take real parts. The transport term vanishes
since $\divg B_0=0$, and $\Lambda_{h,\ell}\ge\ell^{-1}I$ gives
uniqueness.

By the algebra property of $H_h^{s_h-1}$, \eqref{lab:horizontal} and
\eqref{lab:divided} imply
\[
 \|U_\ell\|_{L_x^\infty H_h^{s_h}}
       +\|\partial_x U_\ell\|_{L_x^\infty H_h^{s_h-1}}\lesssim\eps .
\]
For the difference $U_\ell(\cdot,x)-U_\ell(\cdot,x')$, the
$H_h^{s_h}$ norm is $O(\eps)$ and the $H_h^{s_h-1}$ norm is
$O(\eps|x-x'|)$. Interpolation gives
\[
 \|U_\ell(\cdot,x)-U_\ell(\cdot,x')\|_{H_h^{s_h-\gamma}}
 \lesssim \eps^{1-\gamma}(\eps|x-x'|)^\gamma
 =\eps |x-x'|^\gamma .
\]
Since $s_h-\gamma>2$, both
$\nabla_h U_\ell$ and $\Lambda_h U_\ell$ are vertically $C^\gamma$
in $L_h^\infty$. The horizontal $C^\gamma$ bound follows from
$s_h>2+\gamma$. Equation \eqref{lab:divided} then controls
$\partial_x U_\ell$ in $C^\gamma$, giving \eqref{lab:regularity}.

For the isotropic regularity we use the truncated weight
$\mathfrak w_{N_{\rm tr}}(\xi)=\min(\langle\xi\rangle,2^{N_{\rm tr}})^k$
with $N_{\rm tr}\ge1$. We already have $U_\ell\in H^1$, so
$\|\mathfrak w_{N_{\rm tr}}(D)U_\ell\|_{H^1}$ is finite for each
truncation. On $|z|\ge\langle\xi_h\rangle$ we have
\[
 |iz+\ell^{-1}\langle\xi_h\rangle|\ge |z|
 \ge 2^{-1/2}\langle\xi\rangle .
\]
On the complementary region we use \eqref{lab:half}. Applying
$\mathfrak w_{N_{\rm tr}}(D)$ to \eqref{lab:equations} gives
\[
 \begin{aligned}
 \|\mathfrak w_{N_{\rm tr}}(D)U_\ell\|_{H^1}
 &\lesssim\|U_\ell\|_{L_x^2 H_h^{k+1}}+\|b_0\|_{H^k}\\
 &\quad+\|b_0\|_\infty\|\mathfrak w_{N_{\rm tr}}(D)U_\ell\|_{H^1}
       +\|b_0\|_{H^k}\|\nabla U_\ell\|_\infty .
 \end{aligned}
\]
Here a low $b_0$ multiplying a high $\nabla U_\ell$ produces adjacent
outputs with comparable truncated weights, whereas for $b_0$ at scale
$\lambda_i$ and $\nabla U_\ell$ below $C\lambda_i$ we place the low
pass of $\nabla U_\ell$ in $L^\infty$ and use the untruncated output
weight $\lambda_j^k$ with summable ratio $2^{k(j-i)}$ ($j\le i+C$).
Since $\|b_0\|_\infty\lesssim\eps$, we can absorb the term involving
$\|\mathfrak w_{N_{\rm tr}}(D)U_\ell\|_{H^1}$. Monotone convergence as $N_{\rm tr}\to\infty$ gives
$\|U_\ell\|_{H^{k+1}}\lesssim\eps\sqrt\ell$. To estimate $V_\ell$,
split at $\langle\xi_h\rangle=\langle\xi\rangle^{(k+1)/(k+1+\rho_h)}$.
Below this threshold the power of $\langle\xi\rangle$ in
$\langle\xi_h\rangle\langle\xi\rangle^{k+\eta}$ is at most
$k+\eta+(k+1)/(k+1+\rho_h)$. Above it the power of
$\langle\xi_h\rangle$ is at most $1+(k+\eta)(k+1+\rho_h)/(k+1)$.
These exponents are bounded by $k+1$ and $k+1+\rho_h$, respectively,
under the same condition $\eta\le\rho_h/(k+1+\rho_h)$. Thus
\[
 \langle\xi_h\rangle\langle\xi\rangle^{k+\eta}
 \lesssim\langle\xi\rangle^{k+1}+\langle\xi_h\rangle^{k+1+\rho_h},
\]
and the definition of $V_\ell$ gives \eqref{lab:damped}.
\end{proof}

\subsection{Interpolation on time intervals}

The parameter $v$ indexing the initial profiles ranges over
$[0,\infty)$ even when the evolution stops at $S$. We use the
comparison scale $\ell(v)=\sqrt{1+v}$ and write
$\dot q=(1+v)\partial_v q$ for a family of initial data. The interpolation
uses only the profiles of Proposition~\ref{lab:initial} at lengths
$\sqrt T$ for dyadic nodes $T$. On $[0,1]$ we take
$(U(v),V(v))=(U_1,V_1)$. With $\phi(s)=3s^2-2s^3$, we set for
$T\le v\le2T$
\begin{equation}\label{frame:interpolation}
 \begin{aligned}
 (U(v),V(v))={}&\big(1-\phi((v-T)/T)\big)(U_{\sqrt T},V_{\sqrt T})\\
      &+\phi((v-T)/T)(U_{\sqrt{2T}},V_{\sqrt{2T}}).
 \end{aligned}
\end{equation}
Since $\phi'(0)=\phi'(1)=0$, adjoining intervals have matching
derivatives, including at $v=1$ where $\dot U=\dot V=0$ on the
initial interval. These families are therefore $C^1$ in
$H^{k+1}\times H^{k+\eta}$, and linearity gives
\[
 D_{B_0}U(v)=b_0-V(v),\qquad D_{B_0}\dot U(v)=-\dot V(v).
\]
Suppressing the parameter $v$, we define
\[
 D_{\rm in}=I-\nabla U,\qquad
 N_{\rm in}=D_{\rm in}^{-1}-I,\qquad
 C_{\rm in}=\dot D_{\rm in}D_{\rm in}^{-1},
\]
where invertibility of $D_{\rm in}(v)$ is ensured by \eqref{lab:regularity}.
In particular,
\[
 D_{\rm in}(v) B_0=e_3+V(v),\qquad
 D_{B_0}D_{\rm in}(v)+D_{\rm in}(v)\nabla b_0=\nabla V(v),
\]
where the second identity follows by differentiating
$D_{B_0}U(v)=b_0-V(v)$ in space.

To exploit the horizontal gain in \eqref{lab:damped}, we multiply both
$\dot D_{\rm in}$ and $D_{\rm in}$ on the right by $[e_1,e_2,B_0]$, whose determinant is
$1+b_{0,3}\ge1/2$. We obtain
\begin{equation}\label{frame:columns}
 C_{\rm in}=[-\partial_1\dot U,-\partial_2\dot U,\dot V]\,
       [e_1-\partial_1 U,e_2-\partial_2 U,e_3+V]^{-1},
\end{equation}
so the third column of the first factor contains $\dot V$ in
$H^{k+\eta}$ in place of $-\partial_3\dot U$, for which we only
control $H^k$. At $M=k=3/2$ the gain of $\eta$ derivatives will
give a summable factor $\lambda_j^{-\eta}$ in the estimate of the
transported source. On each window $I_T$, including the initial
interval at scale one, we have
\begin{equation}\label{frame:data}
 \begin{aligned}
 \|(D_{\rm in}(v)-I,N_{\rm in}(v),C_{\rm in}(v),\ell(v)V(v))\|_{C^\gamma}
     &\lesssim\eps,\\
 \|(D_{\rm in}-I,N_{\rm in})\|_{\mathcal Y_2^{k,\infty}(I_T)}
    +\|(C_{\rm in},\sqrt T V)\|_{\mathcal Y_2^{k+\eta,\infty}(I_T)}
     &\lesssim\eps T^{1/4}.
 \end{aligned}
\end{equation}
The scalar coefficients in \eqref{frame:interpolation} and their
dotted derivatives are uniformly bounded. Thus each block supremum of
$U,\dot U,V,\dot V$ is controlled by the sum of the corresponding
endpoint block norms. In \eqref{frame:columns} the identity
$\nabla_h U_\ell=\ell\nabla_h\Lambda_h^{-1}V_\ell$ transfers the
$H^{k+\eta}$ bound on $\ell V_\ell$ in \eqref{lab:damped} to
$\nabla_h U_\ell$. For each matrix inverse, the difference of the
original matrix from $I$ is $O(\eps)$
in $C^\gamma$. Expanding the inverse about $I$ and applying
\eqref{setup:tame} to its successive powers gives a convergent series
after removal of $I$, since the factor on the highest norm is at most
$C\eps$. This proves \eqref{frame:data}.

\subsection{Transport of the matrix coefficients}

On $[0,S]$ take $u$ from a smooth solenoidal approximation as in
Section~\ref{sec:limit}. In particular $u\in L^1(0,S;W^{1,\infty})$.
The argument also applies to a constant vector plus a smooth
solenoidal Sobolev field. Let $\mathscr S_t q$ denote the
componentwise solution at time $t$ of $D_t g=0$ with $g(0)=q$.
For smooth compactly supported data, Fourier truncation and
integer-order energy estimates give smooth solutions. The unweighted
energy gives the $L^2$ isometry. The weight
$w(X)=\langle X\rangle^{-4}$ belongs to $L^1(\R^3)$ and satisfies
$|\nabla w|\le4w$. Testing against $w|g|^{p-2}g$ for $p\ge2$ gives
\[
 \|\mathscr S_t q\|_{L^p(w\,\dif X)}
 \le \exp\left(\frac C p\int_0^t\|u\|_\infty\dd s\right)
       \|q\|_{L^p(w\,\dif X)} .
\]
Letting $p\to\infty$ and extending by bounded approximation in
$L^2(w\,\dif X)$ yields the maximum principle. For spatial mollifiers
of radius at most one, the commutator with $u\cdot\nabla$ has
$L^2(w\,\dif X)$ operator norm bounded by $C\|\nabla u\|_\infty$,
by kernel integration by parts and local comparability of $w$.
It converges strongly to zero by density, so the weighted energy
estimate also gives uniqueness in $C([0,S];L^2(w\,\dif X))$.
By approximation, $\mathscr S_t$ preserves products of bounded
functions and products of a bounded function with an $L^2$ function.
For the matrix equation below, the bounded coefficient $\nabla u$
allows the same construction by Gronwall's inequality.
Approximation also justifies the product rule for a passive factor
multiplying a bounded matrix solution.

For each fixed $v\ge0$ we solve the transport equation in the first
line below. In the second line we evaluate the parameter at $v=t$.
\begin{equation}\label{frame:def}
 \begin{aligned}
 D_t\mathsf P^{[v]}&=-\mathsf P^{[v]}\nabla u,\qquad
       \mathsf P^{[v]}(0)=D_{\rm in}(v),\\
 \mathsf P(t)&=\mathsf P^{[t]}(t),\qquad
       \mathsf R(t)=I-\mathsf P(t).
 \end{aligned}
\end{equation}
For fixed $v$, the perturbation $H^{[v]}=\mathsf P^{[v]}-I$ belongs to
$C([0,S];H^1)$. Indeed, $D_t H^{[v]}=-(I+H^{[v]})\nabla u$, so for
smooth initial perturbations the $H^1$ energy estimate gives
\[
 \frac{\dif}{\dif t}\|H^{[v]}\|_{H^1}
 \lesssim \|\nabla u\|_{W^{1,\infty}}\|H^{[v]}\|_{H^1}+\|\nabla u\|_{H^1}.
\]
The coefficients are integrable for each smooth approximation.
Applying the homogeneous estimate to differences gives the claimed
continuity by approximation of $D_{\rm in}(v)-I$ in $H^1$.
For any $v,v'\ge0$, uniqueness implies
\[
 \mathsf P^{[v]}(t)=\big(\mathscr S_t(D_{\rm in}(v)D_{\rm in}(v')^{-1})\big)
                      \mathsf P^{[v']}(t),
\]
so setting $v'=t$ and applying \eqref{frame:data} yields
\begin{equation}\label{frame:compare}
 \sup_{v\ge0}\|\mathsf P^{[v]}(t)-I\|_\infty
 \lesssim \eps+\|\mathsf R(t)\|_\infty .
\end{equation}
For $\mathsf C(t)=\mathscr S_t C_{\rm in}(t)$ and
$\mathsf V(t)=\mathscr S_t V(t)$, the initial datum at parameter $t$
is likewise held fixed during the evolution from $0$ to $t$. We have
\begin{equation}\label{frame:laws}
 \begin{aligned}
 \nabla\mathscr S_t q
    &=\big(\mathscr S_t((\nabla q)D_{\rm in}(t)^{-1})\big)\mathsf P,\\
 D_t\mathsf P&=-\mathsf P\nabla u+\tau^{-1}\mathsf C\mathsf P,\\
 D_B\mathsf P&=-\mathsf P\nabla b+\nabla\mathsf V .
 \end{aligned}
\end{equation}
For the first identity, we replace $D_{\rm in}(t),\mathsf P$ by
$D_{\rm in}(v),\mathsf P^{[v]}$ with $v$ fixed. Both sides satisfy
the same linear equation $D_t\mathsf H=-\mathsf H\nabla u$ with
initial datum $\nabla q$, also for $q\in H^1$ by approximation. In the comparison identity we differentiate in $v$
at fixed $v'$ and then set $v'=v$. The derivative acts only on the
scalar coefficients in \eqref{frame:interpolation}, giving
\[
 (1+v)\partial_v\mathsf P^{[v]}(t)
       =(\mathscr S_t C_{\rm in}(v))\mathsf P^{[v]}(t).
\]
The chain rule on the diagonal $v=t$ gives the second identity.

For the third identity, \eqref{setup:frozen} gives
\[
 D_t\nabla b=D_B\nabla u+(\nabla u)\nabla b-(\nabla b)\nabla u .
\]
For $\mathsf Z^{[v]}=D_B\mathsf P^{[v]}+\mathsf P^{[v]}\nabla b$,
the commutation $[D_t,D_B]=0$ therefore gives
\[
 \begin{aligned}
 D_t\mathsf Z^{[v]}
 &=-D_B(\mathsf P^{[v]}\nabla u)-\mathsf P^{[v]}(\nabla u)\nabla b
        +\mathsf P^{[v]}D_t\nabla b\\
 &=-(D_B\mathsf P^{[v]})\nabla u-\mathsf P^{[v]}(\nabla b)\nabla u
   =-\mathsf Z^{[v]}\nabla u .
 \end{aligned}
\]
The identity for $D_{B_0}D_{\rm in}(v)$ gives
$\mathsf Z^{[v]}(0)=\nabla V(v)$.
The $C_tH^1$ approximation above justifies this computation in
distributions and gives $\mathsf Z^{[v]}\in C([0,S];L^2)$.
Thus $L^2$ uniqueness gives $\mathsf Z^{[v]}=\nabla\mathscr S_t V(v)$,
as required at $v=t$.

\subsection{A block estimate for forward transport}

Splitting the initial coefficient in \eqref{frame:laws} before
applying $\mathscr S_t$ allows the current matrix $\mathsf R$ to
enter the estimate only once. We use the notation
\[
 \mathfrak c_\beta(q)=
 \begin{cases}
  \|q\|_\infty,&\beta=0,\\
  \|q\|_{C^\beta},&0<\beta<1 .
 \end{cases}
\]

\begin{lemma}\label{frame:blocklemma}
Let $0\le\beta<1$ and $a>\beta$. Suppose on a time interval $I$ that
\[
 \|\mathsf R\|_{L^\infty(I\times\R^3)}\le1,\qquad
 \|N_{\rm in}\|_{L^\infty(I\times\R^3)}\le1 .
\]
With the block cutoffs fixed, the implicit constant below depends
only on $a,\beta$. For a family of initial data $q(t)$ indexed by the
observation time $t\in I$, we have
\begin{equation}\label{frame:transport}
 \begin{aligned}
 \|\mathscr S_t q(t)\|_{\mathcal Y_2^{a,\infty}(I)}
 &\lesssim \|q(t)\|_{\mathcal Y_2^{a,\infty}(I)}\\
 &\quad+\sup_{t\in I}\mathfrak c_\beta(q(t))\,
      \|(N_{\rm in},\mathsf R)\|_{\mathcal Y_2^{a-\beta,\infty}(I)} .
 \end{aligned}
\end{equation}
At a single time the same estimate holds with each
$\mathcal Y_2^{d,\infty}(I)$ replaced by $H^d$ and all quantities
evaluated at that time.
\end{lemma}

\begin{proof}
At a fixed $t\in I$ we write $q=q(t)$ and take $n=\lfloor a\rfloor+1$.
For $j\ge0$ and $\lambda=\lambda_j$, the subscript $<$ denotes a
smooth low pass supported in $|\xi|\le c_n\lambda$ and equal to one
for $|\xi|\le c_n\lambda/2$. The subscript $>$ denotes its complement.
We choose $c_n>0$ sufficiently small depending only on $n$ and the
block cutoffs. We define the initial tensors recursively by
\[
 q^{[0]}=q_{<},\qquad q^{[d+1]}=(\nabla q^{[d]})\big(I+(N_{\rm in})_{<}\big),\qquad 0\le d<n .
\]
For any list of preceding indices $\mathbf i$, right multiplication
contracts the new derivative index according to
\[
 (q^{[d+1]})_{\mathbf i l}=
      \sum_{r=1}^3(\partial_r q^{[d]})_{\mathbf i}
        \big(I+(N_{\rm in})_{<}\big)_{rl}.
\]
The first identity of \eqref{frame:laws} now gives
\[
 \nabla\mathscr S_t q^{[d]}=
  \left(\mathscr S_t q^{[d+1]}+
     \mathscr S_t((\nabla q^{[d]})(N_{\rm in})_{>})\right)(I-\mathsf R).
\]
Each $q^{[d]}$ has Fourier support in $|\xi|\le(d+1)c_n\lambda$,
and $\|I+(N_{\rm in})_{<}\|_\infty\lesssim1$. We therefore have
\[
 \|\nabla q^{[d]}\|_\infty+\|q^{[d+1]}\|_\infty
      \lesssim_n\lambda^{d+1-\beta}\mathfrak c_\beta(q).
\]
At $d=0$ this follows by differentiating the low-pass kernel and
subtracting $q(X)$ under the integral when $\beta>0$. Bernstein's
inequality gives the remaining steps.

Starting with $\Pi_{j,0}=\Delta_j$, we choose smooth annular
multipliers $\Pi_{j,d}$ for $1\le d\le n$, each with symbol equal to
one in a $2c_n\lambda$ neighborhood of the preceding support. Taking
$c_n$ small keeps all supports in $|\xi|\simeq\lambda$. Inverting one
derivative on each annulus yields
\[
 \begin{aligned}
 \|\Pi_{j,d}\mathscr S_t q^{[d]}\|_2
 &\lesssim_n\lambda^{-1}\|\Pi_{j,d+1}\mathscr S_t q^{[d+1]}\|_2\\
 &\quad+\lambda^{d-\beta}\mathfrak c_\beta(q)
       (\|\mathsf R_{>}\|_2+\|(N_{\rm in})_{>}\|_2).
 \end{aligned}
\]
In the product with $I-\mathsf R_{<}$ only the part of
$\mathscr S_t q^{[d+1]}$ in the next cutoff contributes. For
$\mathsf R_{>}$ we use the maximum principle on the transported
tensor, and for $(N_{\rm in})_{>}$ we use the $L^2$ isometry on the entire
initial product. Iterating for $0\le d<n$ and using the same isometry
on $q_{>}$ and $q^{[n]}$ gives
\begin{equation}\label{frame:iterate}
 \begin{aligned}
 \|\Delta_j\mathscr S_t q\|_2\lesssim_n{}&
   \|q_{>}\|_2+\lambda^{-n}\|q^{[n]}\|_2\\
   &+\lambda^{-\beta} \mathfrak c_\beta(q)
      (\|\mathsf R_{>}\|_2+\|(N_{\rm in})_{>}\|_2).
 \end{aligned}
\end{equation}

Every term in the expansion of $q^{[n]}$ has $n$ derivatives,
including at least one on $q_{<}$. Grouping the dyadic inputs by
the largest index $i$ and breaking ties by first occurrence lets us
sum the remaining blocks as low passes through $i$ or $i-1$. If
$\Delta_i q$ is the highest input, we take it in $L^2$ and bound each
derivative of order $d$ of the coefficient low passes in $L^\infty$
by $C_d\lambda_i^d$. If $\Delta_i N_{\rm in}$ is the highest input, we take it
in $L^2$ and bound the differentiated low pass of $q$ by
$C_d\lambda_i^{d-\beta}\mathfrak c_\beta(q)$ with $d\ge1$. The original cutoff
$<$ preserves these bounds. Hence
\[
 \|q^{[n]}\|_2\lesssim_n\sum_{i\le j+C_n}
     \left(\lambda_i^n\|\Delta_i q\|_2+
       \lambda_i^{n-\beta} \mathfrak c_\beta(q)\|\Delta_i N_{\rm in}\|_2\right).
\]
Multiplying \eqref{frame:iterate} by $\lambda^a$ gives the summable
kernel $2^{-(n-a)(j-i)}$ for $i\le j+C_n$. The high-pass terms sum
over $i\ge j-C_n$ with positive exponents $a$ and $a-\beta$.
For the bottom block the $L^2$ isometry and $a>0$ give
\[
 \sup_{t\in I}\|\Delta_{-1}\mathscr S_t q(t)\|_2
 \lesssim\sum_{i\ge-1}\sup_{t\in I}\|\Delta_i q(t)\|_2
 \le\|(\lambda_i^{-a})_i\|_{\ell^2}
       \|q\|_{\mathcal Y_2^{a,\infty}(I)} .
\]
Taking the time supremum on each higher block before applying discrete
convolution in $\ell^2$ proves \eqref{frame:transport}. The same
calculation at fixed $t$ gives the single-time bound.
\end{proof}

\subsection{Bounds for the matrix and its sources}

On $[0,1]$ the profiles are constant in their parameter, so
$C_{\rm in}=\mathsf C=0$ and $\mathsf R$ solves
$D_t\mathsf R=(I-\mathsf R)\nabla u$
with $\mathsf R(0)=\nabla U_1$. The initial velocity bound
$\|\nabla u\|_{L^1(0,1;H^k\cap L^\infty)}\lesssim\eps$ implies
\begin{equation}\label{frame:initial}
 \|\mathsf R\|_{\mathcal Y_2^{k,\infty}([0,1])}
     +\|\mathsf R\|_{L^\infty([0,1]\times\R^3)}\lesssim\eps .
\end{equation}
The maximum principle gives the supremum bound. Block energy and the
pointwise versions of \eqref{setup:tame} and \eqref{setup:comm} give
\[
 \|\mathsf R\|_{\mathcal Y_2^{k,\infty}([0,t])}
 \lesssim \eps+\int_0^t
 \big((1+\|\mathsf R\|_\infty)\|\nabla u\|_{H^k}
        +\|\nabla u\|_\infty\|\mathsf R\|_{H^k}\big)\dd s ,
\]
from which Gronwall's inequality gives \eqref{frame:initial}.
For this argument we may first mollify the initial perturbation
in $H^k$ with a uniform $L^\infty$ bound, pass to the limit in
finite block sums by $C_tH^1$ convergence, and then sum all blocks.
On any compact interval $[0,S]$ of smooth
existence, the same argument for each fixed $I-\mathsf P^{[v]}$
shows that its block norm is finite. By linearity, only two such
solutions enter $\mathsf R$ on each window through
\eqref{frame:interpolation}. The weighted sum is also finite because
$(\sup_{t\le S}\omega_j(t))_j\in\ell^2$.

For $\mathcal M$ from \eqref{setup:size} with $\mathcal M\le c_0$, testing
$D_t\mathsf R=\mathsf P\nabla u-\tau^{-1}\mathsf C\mathsf P$ in $L^2$
yields
\begin{equation}\label{frame:bottom}
 \|\mathsf R(t)\|_2
    \lesssim\eps\tau^{1/4}+\int_0^t\|\nabla u(s)\|_2\dd s ,
\end{equation}
since $\|\mathsf C(t)\|_2=\|C_{\rm in}(t)\|_2\lesssim\eps\tau^{1/4}$ by
\eqref{frame:data} and $\int_0^t(1+s)^{-3/4}\dd s\lesssim\tau^{1/4}$.

\begin{proposition}\label{frame:estimates}
Assume $\mathcal M\le c_0$ and recall the auxiliary norm
\[
 X_R=\sup_T T^{-1/4}\|\mathsf R\|_{\Yn{k}{\infty}(I_T)}.
\]
Then, with implicit constants independent of $S$ and $T$, we have for
every $t\in[0,S]$ (with $\ell=\ell(t)$)
\begin{equation}\label{frame:rough}
 \|\mathsf C(t)\|_{H^{k+\eta}}+\ell\|\mathsf V(t)\|_{H^{k+\eta}}
 \lesssim\eps\big(\sqrt\ell+\|\mathsf R(t)\|_{H^k}\big),
\end{equation}
and on each window $I_T$ (including $[0,1]$ at scale one),
\begin{equation}\label{frame:sources}
 \begin{aligned}
 \|\tau^{-1}\mathsf C\mathsf P\|_{\Yn{k}{1}(I_T)}
       &\lesssim\eps(1+X_R)T^{1/4},\\
 \|\nabla\mathsf V\|_{\Yn{k-1}{\infty}(I_T)}
       &\lesssim\eps(1+X_R)T^{-1/4},\\
 \|\nabla\mathsf V\|_{\Yn{k-1}{2}(I_T)}
       &\lesssim\eps(1+X_R)T^{1/4}.
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
The smallness assumption and \eqref{frame:data} give both supremum
bounds in Lemma~\ref{frame:blocklemma}. With $a=k+\eta$ and
$\beta=\gamma$ we have $0<a-\beta\le k$ in both regimes. At a
fixed $t$, Lemma~\ref{frame:blocklemma} applied to
$q=(C_{\rm in}(t),\ell V(t))$ gives \eqref{frame:rough} by \eqref{frame:data}.
On $I_T$ applying \eqref{frame:transport} to
$q(t)=(C_{\rm in}(t),\sqrt T\,V(t))$ gives
\[
 \|\mathsf C\|_{\mathcal Y_2^{k+\eta,\infty}(I_T)}
    +\sqrt T\,\|\mathsf V\|_{\mathcal Y_2^{k+\eta,\infty}(I_T)}
       \lesssim\eps(1+X_R)T^{1/4}.
\]
At $M=k=3/2$ we use $\omega_j\le1$ and Cauchy--Schwarz with
$(\lambda_j^{-\eta})_j$ to obtain absolute summability at order $k$.
The conversion constant $\|(\lambda_j^{-\eta})_j\|_{\ell^2}$ depends
only on $\eta$, independently of $A_0$ and $N$. Thus in both cases
we may replace $\mathcal Y_2^{k+\eta,\infty}(I_T)$ on the left by
$\Yn{k}{\infty}(I_T)$.
The maximum principle gives $\|\mathsf C(t)\|_\infty\lesssim\eps$,
so \eqref{setup:tame} applied to $\mathsf C\mathsf R$ with the
moving weight on the high input, together with
$\int_{I_T}\tau^{-1}\dd t\lesssim1$, proves the first bound in
\eqref{frame:sources}. Taking the spatial gradient of $\mathsf V$
yields the second, and the third follows from $|I_T|^{1/2}\le\sqrt T$.
\end{proof}

\subsection{The angular matrix as a limit}

\begin{proposition}\label{frame:angleprop}
On any compact interval $[0,S]$ of smooth existence, there is a
matrix $A$ of spatial regularity $C^\gamma$ satisfying the following
identities and bounds with implicit constants independent of $S$.
\begin{equation}\label{frame:angular}
 \begin{aligned}
 D_t A&=-A\nabla u,\qquad D_B A=-A\nabla b,\qquad AB=e_3,\\
 \|A(0)-I\|_{C^\gamma}&\lesssim\eps,\qquad
 \|A(t)-I\|_\infty\lesssim\eps+\|\mathsf R(t)\|_\infty .
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
For $T_n=2^n$, $n\ge1$, we take $A_n(t)=\mathsf P^{[T_n]}(t)$.
The parameter $T_n$ specifies only the initial datum, so $A_n$ exists
on $[0,S]$ even when $T_n>S$. By \eqref{frame:data} and local
compactness, a subsequence of $D_{\rm in}(T_n)$ converges locally uniformly to
a matrix $A_{\rm in}$ with $\|A_{\rm in}-I\|_{C^\gamma}\lesssim\eps$.
The same subsequence converges in $L^2(w\,\dif X)$ by dominated
convergence. The weighted energy estimate then gives
$A_n\to A$ in $C([0,S];L^2(w\,\dif X))$, where $A$ solves
$D_t A=-A\nabla u$ with $A(0)=A_{\rm in}$. The supremum bound in
\eqref{frame:angular} follows from \eqref{frame:compare}.

For a fixed smooth velocity, we apply the maximum principle in
$(X,X')$ with transport velocity $(u(t,X),u(t,X'))$ to
\[
 \frac{A(t,X)-A(t,X')}{(|X-X'|^2+d^2)^{\gamma/2}} .
\]
The power test uses the product weight $w(X)w(X')$. At fixed time
we split
\[
 A(X)\nabla u(X)-A(X')\nabla u(X')
 =(A(X)-A(X'))\nabla u(X)+A(X')(\nabla u(X)-\nabla u(X')).
\]
The first term costs $\|\nabla u\|_\infty$ times the quotient,
and the second contributes at most $\|A\|_\infty[\nabla u]_{C^\gamma}$.
The logarithmic derivative of the denominator is bounded by
$\gamma\|\nabla u\|_\infty$. Gronwall's inequality followed by
$d\searrow0$ preserves spatial $C^\gamma$ regularity.

Finally, $D_t(A_n B)=0$ by \eqref{setup:frozen}, and at the node
$T_n$ the profile in \eqref{frame:interpolation} is
$V(T_n)=V_{\sqrt{T_n}}$. Together with the identity for
$\mathsf Z^{[T_n]}$ this yields
\[
 A_n B-e_3=\mathscr S_t V_{\sqrt{T_n}},\qquad
 D_B A_n+A_n\nabla b=\nabla\mathscr S_t V_{\sqrt{T_n}} .
\]
The first right-hand side is $O(\eps T_n^{-1/2})$ in $L^\infty$ by
\eqref{lab:regularity}, so its gradient tends to zero in distributions.
Since $w$ is bounded below by a positive constant on each compact set,
the weighted convergence of $A_n$ suffices to pass to the limit on the
left in distributions. This proves both remaining identities in
\eqref{frame:angular}.
\end{proof}

\section{Frozen-matrix multipliers and endpoint high-frequency tail damping}\label{tail:section}

The multiplier and block estimates in
Sections~\ref{tail:kernel-section}--\ref{tail:ordinary-section}
hold for all admissible $(M,m,k)$. We use the ordinary block energy
in Sections~\ref{sec:start} and~\ref{sec:limit} and the multiplier
estimates in Section~\ref{sec:top}. Freezing the matrix at the
output point $X$ makes the symbol depend on $A(X)^{-\mathsf T}\xi/\lambda$.
When $D_t$ or $D_B$ differentiates this symbol, the matrix equation
cancels the affine part of the corresponding velocity or magnetic
increment. The remaining commutator involves the Taylor remainder
$\mathfrak T_v$ in \eqref{tail:comm}.

From Section~\ref{tail:endpoint-section} onward in this section we
specialize to $M=k=3/2$. Near the horizontal plane the magnetic
damping degenerates. Inside a cone about this plane we propagate
part of the additional horizontal regularity of $b_0$. Outside the
cone we use the dissipation of $f$ and the equation for $D_B\mathsf R$.
We first estimate the tails above a fixed dyadic index $J$. The
frequency gain $2^{-\theta_0 J}$ then compensates for growth of
order $e^{Ct}$ when we evaluate the bounds at the moving threshold
$J(t)=A_0(1+t)$ of \eqref{setup:choices} with $A_0$ sufficiently large.

\subsection{Scalar multipliers with a frozen matrix}\label{tail:kernel-section}

We work on a compact interval of smooth existence and assume that
the matrix $A$ in \eqref{frame:angular} satisfies
$\|A-I\|_\infty\ll1$. Both transport equations have the form
$\mathscr D A=-A\nabla v$, with $(\mathscr D,v)=(D_t,u)$ or $(D_B,b)$.
For $j\ge0$ let $\lambda=\lambda_j=2^j$ and denote the radial symbol of $\Delta_j$
at unit scale by $\varphi$. We multiply it by a smooth, real, even
cutoff $\chi$ homogeneous of degree zero on $\R^3\setminus\{0\}$.
The choice $\chi\equiv1$ gives the full annuli in Section~\ref{sec:top}.
With $\mathfrak m=\varphi\chi$ we define the scalar operator
\begin{equation}\label{tail:frozen}
 \mathcal Q_j g(X)=(2\pi)^{-3/2}\int_{\R^3} e^{iX\cdot\xi}
       \mathfrak m(A(X)^{-\mathsf T}\xi/\lambda)\widehat g(\xi)\dd\xi .
\end{equation}
We apply $\mathcal Q_j$ componentwise and write $\mathcal Q_j^\chi$ to specify the cutoff.
For all admissible $A$, the symbol and its matrix derivatives
have input frequencies in a fixed enlargement of the annulus.
Write $g_{\sim j}=\widetilde\Delta_j^{\rm ann}g$, where the smooth
symbol $\widetilde\varphi(\xi/\lambda)$ equals one on this input
band and is supported in
$c_{\rm ann}\lambda\le|\xi|\le C_{\rm ann}\lambda$ with
$c_{\rm ann}>0$, also for $j=0$. We may enlarge this band to cover
a fixed number of neighboring annuli while keeping it away from zero.
The $X$ dependence allows other frequencies in the output.
Freezing $A$ at the output point $X$ gives the kernel representation
\begin{equation}\label{tail:kernel}
 \begin{aligned}
 \mathcal Q_j g(X)&=\int K_A(y)g(X-y)\dd y,\\
 K_A(y)&=(2\pi)^{-3}\int e^{iy\cdot\xi}
                 \mathfrak m(A(X)^{-\mathsf T}\xi/\lambda)\dd\xi .
 \end{aligned}
\end{equation}
For each fixed number of matrix derivatives, integration by parts in
frequency bounds the corresponding kernels by
$C_{n_{\rm ker}}\lambda^3(1+\lambda|y|)^{-n_{\rm ker}}$
for every positive integer $n_{\rm ker}$. A $y$ derivative costs
one more power of $\lambda$. All polynomial moments vanish
because the symbol vanishes near zero. Integrating the matrix
derivative along the segment from $I$ to $A(X)$ thus gives, for
$1\le q\le\infty$,
\begin{equation}\label{tail:compare}
 \begin{aligned}
 \|\mathcal Q_j g\|_q&\lesssim\|g_{\sim j}\|_q,\\
 \|\mathcal Q_j g-\mathfrak m(D/\lambda)g\|_q
   &\lesssim\|A-I\|_\infty\|g_{\sim j}\|_q .
 \end{aligned}
\end{equation}

\begin{lemma}\label{tail:freeze-lemma}
Let $a\in\R$, $0<\gamma<1$, $j\ge0$ and $\lambda=\lambda_j=2^j$.
Set $\Psi_j=\lambda^a\psi_0(D/\lambda)$, where $\psi_0$ is a
constant plus a smooth compactly supported function.
For $i\ge0$ with $|i-j|\le n_0$, the following bound holds uniformly
in $i,j$, with a constant depending on $a,\gamma,n_0$ and the
symbols. The enlarged input band here includes all the indicated
neighboring annuli.
\begin{equation}\label{tail:freeze}
 \|[\Psi_j,\mathcal Q_i]g\|_2
   \lesssim\lambda^{a-\gamma}[A]_{C^\gamma}\|g_{\sim j}\|_2 .
\end{equation}
\end{lemma}
\begin{proof}
The constant part of the symbol commutes with $\mathcal Q_i$. For the
smooth remainder, replacing $A(X-y)$ by $A(X)$ in the outer
convolution of $\Psi_j\mathcal Q_i$ gives exactly $\mathcal Q_i\Psi_j$
for that part. Writing $K_{A(X),i}$ for the kernel in
\eqref{tail:kernel} at scale $\lambda_i$, the matrix derivative
estimate gives, for $n_{\rm ker}>3$,
\[
 |K_{A(X-y),i}(y')-K_{A(X),i}(y')|
 \lesssim [A]_{C^\gamma}|y|^\gamma
     \lambda_i^3(1+\lambda_i|y'|)^{-n_{\rm ker}} .
\]
Both kernels act only on $g_{\sim j}$. The outer kernel for the
smooth remainder has absolute $\gamma$ moment $O(\lambda^{a-\gamma})$,
so Young's inequality proves \eqref{tail:freeze}.
\end{proof}

For $\mathfrak m_A(\xi)=\mathfrak m(A(X)^{-\mathsf T}\xi/\lambda)$ the
equation for $A$ and Fourier integration by parts give
\[
 \mathscr D_X\mathfrak m_A
 =((\nabla v)^{\mathsf T}\xi)\cdot\nabla_\xi\mathfrak m_A,\qquad
 \mathscr D_X K_A=-\divg_y\big(K_A(\nabla v)(X)y\big).
\]
Since $\divg v=0$, expanding the last divergence introduces no trace
term. For $D_B$ the constant vector $e_3$ drops out of the increment,
so $\mathfrak T_B=\mathfrak T_b$. Differentiating \eqref{tail:kernel}
and integrating in $y$ now yield
\begin{equation}\label{tail:comm}
 \begin{aligned}
 {}[\mathscr D,\mathcal Q_j]g(X)
   &=\int K_A(y)(\nabla g)(X-y)\,\mathfrak T_v(X,y)\dd y,\\
 \mathfrak T_v(X,y)&=v(X)-v(X-y)-(\nabla v)(X)y .
 \end{aligned}
\end{equation}
For a matrix $g$ the contraction acts on each entry.

By Proposition~\ref{frame:angleprop}, $A$ has a finite spatial $C^\gamma$
norm on compact intervals. To justify the computation in this regularity
class we use a spatial mollifier $S_{r_{\rm m}}$ of radius
$r_{\rm m}>0$ and set $A_{r_{\rm m}}=S_{r_{\rm m}} A$.
The residual satisfies
\begin{align*}
 \mathfrak r_{\rm m}
 &=\mathscr D A_{r_{\rm m}}+A_{r_{\rm m}}\nabla v\\
 &=[v\cdot\nabla,S_{r_{\rm m}}]A+A_{r_{\rm m}}\nabla v
                              -S_{r_{\rm m}}(A\nabla v),\\
 \|\mathfrak r_{\rm m}\|_\infty
 &\lesssim r_{\rm m}^\gamma[A]_{C^\gamma}\|\nabla v\|_\infty
      +r_{\rm m}\|A\|_\infty\|\nabla^2 v\|_\infty .
\end{align*}
For the commutator, integration by parts using $\divg v=0$ allows us
to subtract $A(X)$ inside the convolution. The remaining product
difference contains the increment of $\nabla v$. Thus the additional
term $(\partial_A \mathcal Q_j[\mathfrak r_{\rm m}])g$ in
\eqref{tail:comm}, evaluated at $A_{r_{\rm m}}$, has $L^2$ norm at
most $C\|\mathfrak r_{\rm m}\|_\infty\|g_{\sim j}\|_2$.
The mollified equations justify absolutely continuous energy tests
in time, including products with $A_{r_{\rm m}}$. Since
$\|A_{r_{\rm m}}-A\|_\infty\lesssim r_{\rm m}^\gamma[A]_{C^\gamma}$,
the matrix derivative bounds for the kernels in \eqref{tail:kernel}
give convergence of the mollified operators in $L^2\to L^2$ norm,
uniformly on compact time intervals for each fixed block.
We let $r_{\rm m}\searrow0$ for fixed smooth fields and finitely
many blocks before summing, so the bound for $\nabla^2v$ enters
only in this limit.

To avoid a bound on $\|\nabla b\|_\infty$, we separate the terms
where a gradient multiplies an undifferentiated block. This also
exposes the products that cancel against derivatives of
$\mathsf M=A^{\mathsf T}A$ in Section~\ref{sec:top}. We set
\begin{align*}
 \mathfrak E_j(v,g)&=[\mathscr D,\mathcal Q_j]g+(\nabla g)\mathcal Q_j v,\\
 T_{b,j}&=\mathfrak E_j(u,b)-\mathfrak E_j(b,u),\qquad
 T_{u,j}=\mathfrak E_j(u,u)-\mathfrak E_j(b,b)-\mathcal Q_j\nabla\pi .
\end{align*}
Applying $\mathcal Q_j$ to \eqref{main:pde} gives
\begin{equation}\label{tail:system}
 \begin{aligned}
 D_t(\mathcal Q_j b)-D_B(\mathcal Q_j u)&=(\nabla u)\mathcal Q_j b-(\nabla b)\mathcal Q_j u+T_{b,j},\\
 D_t(\mathcal Q_j u)-D_B(\mathcal Q_j b)&=\mathcal Q_j\Delta u+(\nabla b)\mathcal Q_j b
                             -(\nabla u)\mathcal Q_j u+T_{u,j}.
 \end{aligned}
\end{equation}
Here $\mathfrak E_j(u,g)$ uses $\mathscr D=D_t$ and $\mathfrak E_j(b,g)$ uses
$\mathscr D=D_B$. Subtracting the correction in each $\mathfrak E_j$ produces
the explicit gradient products.

\subsection{Bounds on the commutators and pressure}\label{tail:comm-section}

For each $\lambda=2^j$ we decompose $g=g_{\rm lo}+g_{\rm hi}$, where
$g_{\rm lo}$ is a smooth low pass supported in $|\xi|\le c\lambda$ and
equal to $g$ in Fourier variables on the ball of half this radius.
We choose $c$ small enough that the sum of two low bands misses
the input supports of $\mathcal Q_j$ and $\Delta_j$. We shall use the quantities
\[
 B_\lambda^*=\|b_{\rm hi}\|_2+\lambda^{-1}\|\nabla b_{\rm hi}\|_2,
 \qquad U_\lambda^*=\|u_{\rm hi}\|_2 .
\]
With $\delta_y g=g(X-y)-g(X)$ the two useful forms of
\eqref{tail:comm} are
\begin{align*}
 {}[\mathscr D,\mathcal Q_j]g&=\int (\nabla_y K_A\cdot \mathfrak T_v)\,\delta_y g\dd y,\\
 \mathfrak E_j(v,g)&=\int K_A(\delta_y\nabla g)\mathfrak T_v\dd y .
\end{align*}
Indeed, $\divg_y\mathfrak T_v=\divg v(X-y)-\divg v(X)=0$,
so after integration by parts the constant $g(X)$ can be subtracted.
The vanishing zeroth and first moments of $K_A$ give
$\int K_A\mathfrak T_v\dd y=-\mathcal Q_j v$, which yields the
second identity. With $A$ fixed, both expressions are bilinear in
$v,g$ and vanish on pairs of low inputs by support separation.
For $0<\beta<1$ it follows that
\begin{equation}\label{tail:basic}
 \|[D_t,\mathcal Q_j]g\|_2\lesssim
 \lambda^{-\beta}[\nabla u]_{C^\beta}\|g_{\rm hi}\|_2
       +\lambda^{1-\beta}[g]_{C^\beta}U_\lambda^* .
\end{equation}
For $g_{\rm hi}$, the first integral formula gains a power of
$|y|$ through $|\mathfrak T_u|\lesssim |y|^{1+\beta}[\nabla u]_{C^\beta}$. For $g_{\rm lo}$,
we have $\mathcal Q_j g_{\rm lo}=0$ and
$\mathcal Q_j\partial_t g_{\rm lo}=0$. The product
$u_{\rm lo}\cdot\nabla g_{\rm lo}$ also misses the input band.
Thus $[D_t,\mathcal Q_j]g_{\rm lo}=-\mathcal Q_j(u_{\rm hi}\cdot\nabla g_{\rm lo})$,
where $\|\nabla g_{\rm lo}\|_\infty\lesssim\lambda^{1-\beta}[g]_{C^\beta}$.
When $g=u$, using $|\mathfrak T_u|\lesssim|y|\|\nabla u\|_\infty$ bounds the
sum of the two contributions by $C\|\nabla u\|_\infty U_\lambda^*$.

The mixed and pure products satisfy, respectively,
\begin{equation}\label{tail:mixed}
 \begin{aligned}
 &\|\mathfrak E_j(u,b)\|_2+\|\mathfrak E_j(b,u)\|_2+\|(\nabla b)\mathcal Q_j u\|_2\\
 &\hspace{15mm}\lesssim\lambda^{-\beta}[\nabla u]_{C^\beta} B_\lambda^*
                       +\lambda^{1-\beta} [b]_{C^\beta} U_\lambda^*
 \end{aligned}
\end{equation}
and
\begin{equation}\label{tail:pure}
 \begin{aligned}
 \|\mathfrak E_j(b,b)\|_2+\|(\nabla b)\mathcal Q_j b\|_2
       &\lesssim\lambda^{1-\beta} [b]_{C^\beta} B_\lambda^*,\\
 \|\mathfrak E_j(u,u)\|_2+\|(\nabla u)\mathcal Q_j u\|_2
       &\lesssim\|\nabla u\|_\infty U_\lambda^* .
 \end{aligned}
\end{equation}
To verify these estimates for the terms with coefficient $b$, we
first decompose $b$ at frequency $c\lambda$. The bounds
\[
 \begin{aligned}
 \|\mathfrak T_{b_{\rm hi}}(\cdot,y)\|_2&\lesssim(1+\lambda|y|)B_\lambda^*,\\
 \|\mathfrak T_{b_{\rm lo}}(\cdot,y)\|_\infty
        &\lesssim\lambda^{1-\beta}[b]_{C^\beta}|y|
 \end{aligned}
\]
follow directly from the definition. For $[D_B,\mathcal Q_j]b$, the integral
against $\nabla_y K_A$ pairs the first bound with
$|\delta_y b|\le [b]_{C^\beta}|y|^\beta$ and the second with
$\|\delta_y b_{\rm hi}\|_2\le 2 B_\lambda^*$. For $\mathfrak E_j(b,u)$ the
first bound instead pairs with $|\delta_y\nabla u|\le [\nabla u]_{C^\beta}|y|^\beta$
under $K_A$. For the term with $b_{\rm lo}$ and $u_{\rm hi}$ we have
$\int K_A\mathfrak T_{b_{\rm lo}}\dd y=-\mathcal Q_j b_{\rm lo}=0$.
Since $\divg_y\mathfrak T_{b_{\rm lo}}=0$, integration by parts
in $y$ at fixed $X$ gives
\[
 \int K_A(\delta_y\nabla u_{\rm hi})\mathfrak T_{b_{\rm lo}}\dd y
 =\int(\nabla_y K_A\cdot\mathfrak T_{b_{\rm lo}})\delta_y u_{\rm hi}\dd y .
\]
The first absolute moment of $\nabla_y K_A$ is uniformly bounded.
Using $\|\delta_y u_{\rm hi}\|_2\le2U_\lambda^*$ therefore bounds
this term in $L^2$ by $C\lambda^{1-\beta}[b]_{C^\beta}U_\lambda^*$.

In the corrections $(\nabla b)\mathcal Q_j g$ for $g=b,u$, the low gradient
$\|\nabla b_{\rm lo}\|_\infty\lesssim\lambda^{1-\beta}[b]_{C^\beta}$
multiplies $\|\mathcal Q_j g\|_2\lesssim\|g_{\rm hi}\|_2$. The high gradient
satisfies $\|\nabla b_{\rm hi}\|_2\le\lambda B_\lambda^*$, while
the vanishing zeroth and first moments allow us to subtract $b(X)$
and $u(X)-(\nabla u)(X)y$ in the respective kernel integrals. Thus
\[
 \|\mathcal Q_j b\|_\infty\lesssim\lambda^{-\beta}[b]_{C^\beta},\qquad
 \|\mathcal Q_j u\|_\infty\lesssim\lambda^{-1-\beta}[\nabla u]_{C^\beta}.
\]
These bounds together with \eqref{tail:basic} and its velocity
variant give \eqref{tail:mixed} and \eqref{tail:pure}.

For products, including matrix products, the zero mean of the
kernel yields the identity
\begin{align*}
 \mathcal R_j(g,w)&=\mathcal Q_j(gw)-g\mathcal Q_j w-(\mathcal Q_j g)w\\
                  &=\int K_A(y)(\delta_y g)(\delta_y w)\dd y .
\end{align*}
Since the low pair contributes zero, we may always place one high
input in $L^2$ and bound the other increment by its H\"older seminorm.
A smooth low pass preserves this seminorm up to a constant. We obtain
\begin{equation}\label{tail:matrix-product}
 \|\mathcal R_j(g,w)\|_2\lesssim\lambda^{-\beta}
 \left([g]_{C^\beta}\|w_{\rm hi}\|_2+[w]_{C^\beta}\|g_{\rm hi}\|_2\right).
\end{equation}
The same proof works with the Lipschitz seminorm at $\beta=1$
and for any smooth symbol on the enlarged annulus with the same
uniform kernel bounds.

Motivated by the pressure increment formula in \cite{ConstantinPressure},
we split $\pi=\pi_b-\pi_u$, where
$\Delta\pi_g=\sum_{r,r'=1}^3\partial_r\partial_{r'}((g)_r (g)_{r'})$.
For each coordinate $l$ let $K_{lrr'}$ be the kernel with symbol
\[
 \mathfrak m_A(\xi)\frac{i\xi_l\xi_r\xi_{r'}}
                             {\lambda|\xi|^2}.
\]
These kernels satisfy the same bounds as $K_A$. For fixed $r'$
the sum over $r$ of their integrals against $(g)_r(X-y)$ vanishes
since the matrix is frozen at $X$ and $\sum_r \xi_r(\widehat g)_r=0$.
The same holds with $r',r$ exchanged. By zero mean and the pressure
equation we therefore have
\[
 \mathcal Q_j\partial_l\pi_g(X)
   =\lambda\sum_{r,r'}\int K_{lrr'}(y)
             (\delta_y (g)_r)(\delta_y (g)_{r'})\dd y .
\]
The product estimate \eqref{tail:matrix-product} applies to each
kernel, with the Lipschitz bound for the velocity. Hence
\begin{equation}\label{tail:pressure}
 \begin{aligned}
 \|\mathcal Q_j\nabla\pi_b\|_2&\lesssim
   \lambda^{1-\beta}[b]_{C^\beta}\|b_{\rm hi}\|_2,\\
 \|\mathcal Q_j\nabla\pi_u\|_2&\lesssim\|\nabla u\|_\infty U_\lambda^* .
 \end{aligned}
\end{equation}

\subsection{Energy on ordinary blocks}\label{tail:ordinary-section}

For any $a>0$ the energy estimates below hold both for the ordinary
weights $m_j=\lambda_j^a$ and, uniformly in integers $J\ge1$, for
the following weights with $0<\theta_0<1$ fixed.
\begin{equation}\label{tail:weights}
 m_j=\lambda_j^a\min\{1,(\lambda_j/2^J)^{\theta_0}\}.
\end{equation}
Section~\ref{sec:limit} uses these estimates at $a=M$.
Writing $\mathbf m=(m_j)_{j\ge-1}$ for either weight sequence and
$\mathcal J=(1-\Delta)^{-1}\partial_3$, we set
\begin{align*}
 e_j&=\|f_j\|_2^2-2\varkappa\langle u_j,\mathcal J b_j\rangle,
 &\mathcal E_{\mathbf m}&=\sum_jm_j^2 e_j,\\
 d_j^2&=\|\nabla u_j\|_2^2+\|\partial_3 b_j\|_{H^{-1}}^2,
 &\mathcal Z_{\mathbf m}^2&=\sum_jm_j^2 d_j^2 .
\end{align*}
For sufficiently small fixed $\varkappa>0$, $e_j\simeq\|f_j\|_2^2$.
The two nonlinear contributions involve the norms
\begin{align*}
 \mathfrak n_{Q,j}&=\|\Delta_j Q\|_2+\|\Delta_j\mathcal F\|_2,\\
 \mathfrak n_{b,j}&=\|[u\cdot\nabla,\Delta_j]b\|_2+
        \|\Delta_j(b\cdot\nabla u)\|_2 .
\end{align*}
Testing the block equations yields, for some $c_*>0$ independent of $j$,
\begin{equation}\label{tail:blocks}
 e_j'+c_*d_j^2\lesssim \mathfrak n_{Q,j} d_j+\mathfrak n_{b,j}\sqrt{e_j}.
\end{equation}
The diagonal test cancels the two linear coupling terms and the
transport of $b_j$ by $u$ since $\divg u=0$, leaving the two induction
terms in $\mathfrak n_{b,j}$. Since $\mathcal J^*=-\mathcal J$ and
$\divg(\mathcal J b_j)=0$, the pressure drops out and the linear
couplings in the cross term contribute
$-2\varkappa\|\partial_3 b_j\|_{H^{-1}}^2
+2\varkappa\|\partial_3 u_j\|_{H^{-1}}^2$, and the mixed diffusion term
is bounded by $2\varkappa\|\nabla u_j\|_2\|\partial_3 b_j\|_{H^{-1}}$.
For the nonlinearities in this test, writing both tensors in divergence
form gives the bound $C\mathfrak n_{Q,j}d_j$ by
$\|\nabla\mathcal J b_j\|_2\le\|\partial_3 b_j\|_{H^{-1}}$ and
$\|\nabla\mathcal J u_j\|_2\le\|\nabla u_j\|_2$.

For $j\le i$, monotonicity of $s\mapsto\min\{1,s^{\theta_0}\}$
gives $m_j/m_i\le(\lambda_j/\lambda_i)^a$. For $i<j\le i+C$ the
extra ratio is bounded by $2^{C\theta_0}$. Hence
$m_j/m_i\lesssim 2^{a(j-i)}$ for $j\le i+C$, uniformly in $J$.
This summable kernel allows the pointwise arguments of
Lemma~\ref{setup:blocklemma} to give
\begin{align*}
 \|(m_j\mathfrak n_{Q,j})_j\|_{\ell^2}
 &\lesssim(\|u\|_\infty+\|b\|_\infty)\sqrt{\mathcal E_{\mathbf m}},\\
 \|(m_j\mathfrak n_{b,j})_j\|_{\ell^2}
 &\lesssim\|\nabla u\|_\infty\sqrt{\mathcal E_{\mathbf m}}
                  +\|b\|_\infty\mathcal Z_{\mathbf m} .
\end{align*}
In the commutator the low velocity blocks, including the bottom
block, give a kernel moment times $\|\nabla u\|_\infty$.
For $i\ge j-C$ with $i\ge0$ both $\Delta_j(u_i\cdot\nabla b)$ and
$u_i\cdot\nabla b_j$ cost at most $C\lambda_i\|u_i\|_2\|b\|_\infty$,
since the first term only sees $b$ through scale $i+C'$.

Applying Cauchy--Schwarz in the weighted sum of \eqref{tail:blocks}
and absorbing part of the dissipation yields
\begin{equation}\label{tail:energy}
 \mathcal E_{\mathbf m}'+c_1\mathcal Z_{\mathbf m}^2
 \le C \big(\|\nabla u\|_\infty+\|u\|_\infty^2+\|b\|_\infty^2\big)\mathcal E_{\mathbf m} .
\end{equation}
On $[s,t]$ this also gives
\begin{equation}\label{tail:cl}
 \begin{aligned}
 &\sum_jm_j^2\sup_{s\le t'\le t}\|f_j(t')\|_2^2
       +\int_s^t\mathcal Z_{\mathbf m}^2\dd t'\\
 &\qquad\lesssim \mathcal E_{\mathbf m}(s)
    \exp\left(C\int_s^t \big(\|\nabla u\|_\infty+\|u\|_\infty^2+\|b\|_\infty^2\big)\dd t'\right).
 \end{aligned}
\end{equation}
For the block suprema we integrate \eqref{tail:blocks} and take
the supremum for each $j$ before summation. The weighted sum of
the absolute integrals on the right is bounded by
\[
 C\int_s^t\left(\big(\|\nabla u\|_\infty+\|u\|_\infty^2+\|b\|_\infty^2\big)\mathcal E_{\mathbf m}+\mathcal Z_{\mathbf m}^2\right)\dd t',
\]
which \eqref{tail:energy} and Gronwall's inequality control by the
right side of \eqref{tail:cl}.

\subsection{The initial interval and H\"older estimates}\label{tail:endpoint-section}

For the rest of this section we assume $M=k=3/2$ and take
$0<\eta<\gamma<1/2$ as in \eqref{lab:data}--\eqref{lab:damped}.
All estimates
are uniform in the smooth approximation, and we truncate the time
intervals at the current terminal time. For $t\le1$, the square of
$E(t)$ in Section~\ref{sec:start} is equivalent to the left side of
\eqref{tail:cl} with $s=0$ and $m_j=\lambda_j^k$, since
$\|\partial_3 b_j\|_{H^{-1}}\le\|b_j\|_2$. For arbitrary $t$ we set
\begin{align*}
 \mathfrak b_\gamma(t)&=\sup_{0\le s\le t}\|b(s)\|_{C^\gamma},\qquad
 D_u(t)=\|\nabla u\|_{L^2(0,t;L^\infty)},\\
 \mathcal L_\gamma(t)&=\int_0^t\|\nabla u\|_{C^\gamma}\dd s,\qquad
 \mathcal V_{uu}(t)=\|u\otimes u\|_{L^2(0,t;H^2)} .
\end{align*}
By interpolation and the algebra property of $H^2$,
\begin{equation}\label{tail:tensor}
 \mathcal V_{uu}(t)\lesssim\|u\|_{L^4(0,t;H^2)}^2
  \lesssim\|u\|_{L^\infty(0,t;H^k)}\|u\|_{L^2(0,t;H^{k+1})}.
\end{equation}
Our starting estimate is
\begin{equation}\label{tail:initial}
 \begin{aligned}
 E(1)+\mathfrak b_\gamma(1)+D_u(1)+\mathcal L_\gamma(1)&\lesssim\eps,\\
 \|u(1)\|_\infty+\|\mathsf R\|_{L^\infty([0,1]\times\R^3)}
    +\|\mathsf R\|_{\mathcal Y_2^{k,\infty}([0,1])}&\lesssim\eps .
 \end{aligned}
\end{equation}
On shorter intervals we omit $u(1)$ and evaluate the other quantities
at the terminal time.

We first prove estimates on $[0,t]$ for arbitrary $t$ as long as
$\|b\|_{L^\infty(0,t;L^\infty)}\le1$. The equation
$D_tb=(\nabla u)(e_3+b)$ gives
\begin{equation}\label{tail:holder}
 \mathfrak b_\gamma(t)\lesssim\eps+\mathcal L_\gamma(t)
    +\int_0^t\|\nabla u(s)\|_\infty \mathfrak b_\gamma(s)\dd s.
\end{equation}
As in Proposition~\ref{frame:angleprop}, we apply the maximum
principle both to $b$ and to
$(b(X)-b(X'))/(|X-X'|^2+d^2)^{\gamma/2}$. The logarithmic derivative
of the denominator is bounded by $\gamma\|\nabla u\|_\infty$, and
the source in the difference quotient by
$2[\nabla u]_{C^\gamma}+\|\nabla u\|_\infty[b]_{C^\gamma}$.
Testing the two-point equation in $L^p(w\otimes w)$, letting
$p\to\infty$ and then $d\searrow0$, and using \eqref{lab:data}
gives \eqref{tail:holder}.

The heat formula from time zero gives
\begin{equation}\label{tail:startheat}
 \begin{aligned}
 \mathcal L_\gamma(t)&\lesssim \eps(1+t)+\sqrt t\,\mathcal V_{uu}(t)
                          +\int_0^t \mathfrak b_\gamma(s)\dd s,\\
 D_u(t)&\lesssim\eps+\mathcal V_{uu}(t)+\sqrt t\, \mathfrak b_\gamma(t)
                                              \qquad (t\le1).
 \end{aligned}
\end{equation}
Moreover for $I=[s,\min(s+1,t)]$ with $1\le s\le t$,
\begin{equation}\label{tail:lateheat}
 \sup_{t'\in I}\|u(t')\|_{C^\gamma}+\|\nabla u\|_{L^2(I;C^\gamma)}
       \lesssim\eps+\mathfrak b_\gamma(t)+\mathcal V_{uu}(t).
\end{equation}
We use $\|g\|_{C^\gamma}\simeq
\sup_{j\ge-1}\lambda_j^\gamma\|g_j\|_\infty$. The upper bound on
the supremum follows from the zero mean on each annulus, and the
converse follows by summing the increments bounded by
$C\min(1,\lambda_j|y|)\|g_j\|_\infty$.
The bottom blocks of $u,\nabla u$ cost $C\eps$ pointwise by
\eqref{main:energy}. On an enlarged annulus the convolution
kernel for $r_{\rm der}\in\{0,1,2\}$ derivatives of the heat
operator, also with $\mathbb P$, has $L^1$ norm at most
$C_{r_{\rm der}}\lambda^{r_{\rm der}} e^{-c\lambda^2 s}$
at time $s$ by the argument of \cite[Lemma~2.1]{DanchinFourier}.
Indeed, after rescaling, the derivatives of the annular symbol of
$\mathbb P$ are bounded, and the polynomial factors in $\lambda^2s$
from integration by parts are absorbed by the Gaussian.

For the free heat evolution $u^{\rm heat}(s)=e^{s\Delta}u_0$, let
$a_j=\lambda_j^k\|\Delta_j u_0\|_2$. By Bernstein the annular
contribution to $\mathcal L_\gamma(t)$ is bounded by
$C\sum_{j\ge0}\lambda_j^{\gamma-1}a_j\lesssim\eps$.
For $D_u(t)$ we square $\sum_{j\ge0}\lambda_j e^{-c\lambda_j^2 s}a_j$
before integrating, which gives a matrix with entries bounded by
$C\lambda_i\lambda_j/(\lambda_i^2+\lambda_j^2)\lesssim 2^{-|i-j|}$.
For $s\ge1$ exponential decay on each annulus controls both free terms
in \eqref{tail:lateheat}.

The forcing is $\mathbb P\divg(b\otimes e_3+b\otimes b-u\otimes u)$.
For $0\le s\le t$, the bound $\|b\|_{L^\infty(0,t;L^\infty)}\le1$
and the H\"older product estimate give
$\sup_{0\le t'\le s}\|(b\otimes b)(t')\|_{C^\gamma}
\lesssim\mathfrak b_\gamma(s)$.
Hence the block of $b\otimes e_3+b\otimes b$ at frequency $\lambda$
has $L^\infty$ norm at most $C\lambda^{-\gamma}\mathfrak b_\gamma(s)$
up to time $s$. The kernels with
one and two derivatives have uniformly bounded time integrals.
Thus at time $s$ the magnetic contributions to $u,\nabla u$
on positive blocks have $C^\gamma$ norm at most $C\mathfrak b_\gamma(s)$.
The velocity tensor has block norm at most
$C\lambda^{-1/2}\mathcal V_{uu}(t)$ in $L^2(0,t;L^\infty)$ by Bernstein.
The heat kernel with one derivative has uniformly bounded time
$L^2$ norm on each annulus and therefore controls $u$ in time
$L^\infty$. With two derivatives its time $L^1$ norm controls
$\nabla u$ in time $L^2$. Summing $\lambda^{\gamma-1/2}$ over
positive blocks and using Cauchy--Schwarz for $\mathcal L_\gamma(t)$ gives
\eqref{tail:startheat} and \eqref{tail:lateheat}.

On the initial interval where $t\le1$ and $E(t)+\mathfrak b_\gamma(t)+D_u(t)\le1$,
we have $\|u\|_{L^2(0,t;H^{k+1})}\lesssim E(t)$, so that
$\mathcal V_{uu}(t)\lesssim E(t)^2$ and
\[
 \begin{aligned}
 &\int_0^t \big(\|\nabla u\|_\infty+\|u\|_\infty^2+\|b\|_\infty^2\big)\dd s\\
 &\qquad\lesssim D_u(t)+E(t)^2+\mathfrak b_\gamma(t)^2\lesssim1.
 \end{aligned}
\]
Consequently \eqref{tail:cl} gives $E(t)\lesssim\eps$. Substituting
the first bound of \eqref{tail:startheat} into \eqref{tail:holder}
and applying Gronwall's inequality yields $\mathfrak b_\gamma(t)+\mathcal L_\gamma(t)\lesssim\eps$.
The second bound in \eqref{tail:startheat} then gives
$D_u(t)\lesssim\eps$, closing the continuity argument. The second
line of \eqref{tail:initial} follows from \eqref{tail:lateheat} at
$s=t=1$ and \eqref{frame:initial}.

\subsubsection*{Estimates on longer intervals}

Beyond the initial interval we work under the bootstrap assumption
$\eps\le\mathcal M\ll1$, with $K_*=\eps+\mathcal M^2$. We need only
the bounds
\begin{equation}\label{tail:hyp}
 \begin{aligned}
 \sup_{1\le t\le S}(\|f(t)\|_{H^k}+\|\mathsf R(t)\|_\infty)
      +\|\nabla u\|_{L^2([1,S];H^k)}&\lesssim\mathcal M,\\
 \|b\|_{L^\infty(I_T;L^\infty)}
       +\|(u,\nabla u)\|_{L^2(I_T;L^\infty)}
     &\lesssim\mathcal M T^{-1/2}.
 \end{aligned}
\end{equation}
These are unweighted bounds from \eqref{setup:boot} and
\eqref{setup:size}. We sum the squared velocity dissipation bounds
over dyadic windows using $\sum_T T^{-1/2}<\infty$ and use $U_\infty$
for the undifferentiated velocity in $L^2(I_T;L^\infty)$. Thus all
constants below can be fixed before $A_0$ and $N$
as in Proposition~\ref{setup:prop}.
In particular, \eqref{frame:angular} gives
$\|A-I\|_\infty\lesssim\mathcal M$ on the whole interval.
Summing over dyadic windows and using \eqref{tail:initial} and
\eqref{tail:tensor}, we obtain
\begin{equation}\label{tail:integrals}
 \begin{aligned}
 \int_0^t \big(\|\nabla u\|_\infty+\|u\|_\infty^2+\|b\|_\infty^2\big)\dd s&\lesssim\mathcal M\log(2+t),\\
 \mathcal V_{uu}(t)&\lesssim\mathcal M^2\sqrt{1+t}.
 \end{aligned}
\end{equation}
These bounds lead to the following estimates for the fields and
matrix coefficients,
\begin{equation}\label{tail:rough}
 \begin{aligned}
 \mathfrak b_\gamma(t)+\mathcal L_\gamma(t)+[A(t)]_{C^\gamma}
      &\lesssim K_*e^{Ct},\\
 {}[\mathsf R(t)]_{C^\gamma}+[\mathsf C(t)]_{C^\gamma}
      &\lesssim K_*e^{Ct},\\
 \|\mathsf R(t)\|_{H^k}&\lesssim\mathcal M e^{Ct},\\
 \|\mathsf C(t)\|_{H^{k+\eta}}
   +\|\nabla\mathsf V(t)\|_{H^{k-1+\eta}}
      &\lesssim K_*e^{Ct}.
 \end{aligned}
\end{equation}
Combining \eqref{tail:holder}, \eqref{tail:startheat} and
\eqref{tail:integrals} with Gronwall's inequality first gives
$\mathfrak b_\gamma(t)+\mathcal L_\gamma(t)\lesssim K_*e^{Ct}$. Thus \eqref{tail:lateheat}
on each truncated unit interval $I=[s,t]$, $1\le s\le S$ and
$t=\min(s+1,S)$, yields
\begin{equation}\label{tail:unit}
 \sup_{t'\in I}\|f(t')\|_{C^\gamma}
      +\|\nabla u\|_{L^2(I;C^\gamma)}\lesssim K_*e^{Cs}.
\end{equation}

Apply the two-point estimate of \eqref{tail:holder} to
$D_tA=-A\nabla u$ and $D_t\mathsf P^{[v]}=-\mathsf P^{[v]}\nabla u$
at fixed $v$. Both matrices are uniformly bounded in the supremum
norm by \eqref{frame:angular} and \eqref{frame:compare}, so
\[
 \begin{aligned}
 {}[A(t)]_{C^\gamma}+[\mathsf P^{[v]}(t)]_{C^\gamma}
 &\lesssim\big([A(0)]_{C^\gamma}+[\mathsf P^{[v]}(0)]_{C^\gamma}
                  +\mathcal L_\gamma(t)\big)\\
 &\qquad{}\times\exp\left(C\int_0^t\|\nabla u\|_\infty\dd s\right).
 \end{aligned}
\]
For the passive field $\mathscr S_t C_{\rm in}(v)$, the initial
seminorm is multiplied by the same exponential without a source term.
The initial seminorms are $O(\eps)$ uniformly in $v$ by
\eqref{lab:regularity}, \eqref{frame:def}, \eqref{frame:data}
and \eqref{frame:angular}. Taking $v=t$ gives the first two lines
of \eqref{tail:rough}.

For the $H^k$ norm of $\mathsf R$ we use the single-time bound
$\|\mathsf C\|_{H^k}\lesssim
\eps(\sqrt\ell+\|\mathsf R\|_{H^k})$ from \eqref{frame:rough},
where $\ell=\ell(t)$, and $\|\mathsf C\|_\infty\lesssim\eps$.
Applying the block energy test to
$D_t\mathsf R=\mathsf P\nabla u-\tau^{-1}\mathsf C\mathsf P$ and
using $\mathsf P=I-\mathsf R$ in the product and commutator
estimates of Section~\ref{sec:rules} gives, in the integrated sense
and with an equivalent block norm,
\[
 \begin{aligned}
 \frac{\dif}{\dif t}\|\mathsf R\|_{H^k}
 &\lesssim (1+\|\mathsf R\|_\infty)\|\nabla u\|_{H^k}
         +\tau^{-1}\eps\sqrt\ell\\
 &\quad+(\|\nabla u\|_\infty+\tau^{-1}\eps)\|\mathsf R\|_{H^k}.
 \end{aligned}
\]
Indeed, apply the block tests first to
$\big(r^2+\sum_{j=-1}^{J_{\rm tr}}\lambda_j^{2k}
\|\Delta_j\mathsf R\|_2^2\big)^{1/2}$ with $r>0$.
Cauchy--Schwarz bounds its derivative by the displayed right-hand
side, which is locally integrable by the finiteness of the block
norm established after \eqref{frame:initial}. Integrate before
letting $J_{\rm tr}\to\infty$ and $r\searrow0$.
Since $\int_0^t\|\nabla u\|_{H^k}\dd s\lesssim\mathcal M\sqrt t$
by Cauchy--Schwarz, Gronwall's inequality gives the third line of
\eqref{tail:rough}. The last line follows by a second application
of \eqref{frame:rough}, since $\ell\ge1$ and
$\|\nabla\mathsf V\|_{H^{k-1+\eta}}\le\|\mathsf V\|_{H^{k+\eta}}$.
In particular these estimates precede the bound for $X_R$.

\subsection{Angular energy after removing the free heat flow}

For $0<\alpha_{\rm cone}<1/16$ we choose the angular cutoff $\chi$ in
\eqref{tail:frozen} equal to one when $|z|/|\xi|\le3\alpha_{\rm cone}$ and
zero when $|z|/|\xi|\ge4\alpha_{\rm cone}$. We define $\Delta_j^{\rm in}$
by multiplying the ordinary annular symbol by a smooth angular
cutoff equal to one for ratios at most $\alpha_{\rm cone}$ and zero for
ratios at least $2\alpha_{\rm cone}$. Its complement on that annulus is
$\Delta_j^{\rm out}=\Delta_j-\Delta_j^{\rm in}$. Require
$\|A-I\|_\infty\ll\alpha_{\rm cone}$ so that the angle ratio changes
by at most $\alpha_{\rm cone}$ under $\xi\mapsto A^{-\mathsf T}\xi$.
Since $|A^{-\mathsf T}\xi|\simeq|\xi|$ uniformly, choose $n_0$ large
enough that on the support of $\Delta_j^{\rm in}$ for $j\ge n_0$
the transformed frequency misses the bottom ball and meets only
annuli $|i-j|\le n_0$. This choice depends only on the fixed cutoffs
and the prescribed bound on $\|A-I\|_\infty$. Then
\begin{equation}\label{tail:recover}
 \left\|\Delta_j^{\rm in}g-
     \Delta_j^{\rm in}\sum_{|i-j|\le n_0}\mathcal Q_i^\chi g\right\|_2
 \lesssim \lambda^{-\gamma}[A]_{C^\gamma}\|g_{\sim j}\|_2 .
\end{equation}
After enlarging the input band to cover the finite sum,
Lemma~\ref{tail:freeze-lemma} with $a=0$ allows us to commute
$\Delta_j^{\rm in}$ past the $\mathcal Q_i^\chi$ at the indicated cost.
On the support of $\Delta_j^{\rm in}$ the argument $A^{-\mathsf T}\xi$
lies in the region where $\chi=1$, and the neighboring radial symbols
sum to one. This gives \eqref{tail:recover}.

We now use $\mathcal Q_j=\mathcal Q_j^\chi$. To isolate the contribution of the
initial velocity we set $\widetilde u=u-u^{\rm heat}$ with $u^{\rm heat}(t)=e^{t\Delta}u_0$.
The fields $\mathsf X_j=\mathcal Q_j b$ and $\mathsf Y_j=\mathcal Q_j\widetilde u$ satisfy
\begin{equation}\label{tail:angular}
 \lambda^k\left(
 \|(\mathsf X_j,\mathsf Y_j)\|_{L^\infty(0,t;L^2)}
      +\lambda\|\mathsf Y_j\|_{L^2(0,t;L^2)}\right)
       \lesssim K_*e^{Ct}\lambda^{-\eta} .
\end{equation}
Subtracting the free heat evolution gives $\mathsf Y_j(0)=0$. Since
$|\xi_h|\gtrsim\lambda$ throughout the input support, we may insert
a smooth annular cutoff $\chi_h(D_h/\lambda)$ in \eqref{tail:compare},
with $\chi_h(\xi_h/\lambda)=1$ on the horizontal projection of
the input support.
The bound for $b_0$ in $L_x^2H_h^{k+\eta}$ in \eqref{lab:data}
then yields $\|\mathsf X_j(0)\|_2\lesssim\eps\lambda^{-k-\eta}$.

To preserve coercivity even for outputs outside the input band, we
choose a smooth real radial function $d_*$ bounded above and below by
positive constants, equal to $|\xi|^2$ on the enlarged unit annulus
and constant outside a large ball. For
$\mathfrak L_j^2=\lambda^2d_*(D/\lambda)$ we have
\begin{equation}\label{tail:diffusion}
 \begin{aligned}
 \mathcal Q_j\Delta\widetilde u&=-\mathfrak L_j^2\mathsf Y_j+[\mathfrak L_j^2,\mathcal Q_j]\widetilde u,\\
 \|[\mathfrak L_j^2,\mathcal Q_j]\widetilde u\|_2
 &\lesssim\lambda^{2-\gamma}[A]_{C^\gamma}\|\widetilde u_{\sim j}\|_2 .
 \end{aligned}
\end{equation}
The identity uses the input support. Since $d_*$ is a constant
plus a function in $C_c^\infty$, Lemma~\ref{tail:freeze-lemma} with
$a=2$ gives the estimate. The positive lower bound on $d_*$ gives
$\langle\mathfrak L_j^2 g,g\rangle\gtrsim\lambda^2\|g\|_2^2$
for arbitrary outputs $g$.

The system \eqref{tail:system} becomes
\begin{equation}\label{tail:subtract}
 \begin{aligned}
 D_t \mathsf X_j-D_B \mathsf Y_j&=(\nabla u)\mathsf X_j+T_{b,j}
             -(\nabla b)\mathcal Q_j u+\mathcal R_{B,j},\\
 D_t \mathsf Y_j-D_B \mathsf X_j+\mathfrak L_j^2\mathsf Y_j
            &=\mathfrak P_j-\mathcal R_{t,j},\\
 \mathfrak P_j&=[\mathfrak L_j^2,\mathcal Q_j]\widetilde u+T_{u,j}
              +(\nabla b)\mathcal Q_j b-(\nabla u)\mathcal Q_j u,\\
 \mathcal R_{B,j}&=D_B(\mathcal Q_j u^{\rm heat}),\qquad
 \mathcal R_{t,j}=D_t(\mathcal Q_j u^{\rm heat})-\mathcal Q_j\Delta u^{\rm heat} .
 \end{aligned}
\end{equation}
With time norms on $[0,t]$ we have
\begin{equation}\label{tail:sources}
 \begin{aligned}
 &\|(T_{b,j},(\nabla b)\mathcal Q_j u,\mathcal R_{B,j},
                   \mathcal R_{t,j})\|_{L^1_tL^2}
       +\lambda^{-1}\|\mathfrak P_j\|_{L^2_tL^2}\\
 &\hspace{35mm}\lesssim K_*e^{Ct}\lambda^{-k-\eta}.
 \end{aligned}
\end{equation}

For $\beta=\gamma$ we apply \eqref{tail:mixed}--\eqref{tail:pressure}
with $B_\lambda^*\lesssim\lambda^{-k}\|b\|_{H^k}$, valid since $k>1$,
and $U_\lambda^*\lesssim\lambda^{-k-1}\|\nabla u\|_{H^k}$.
In the momentum equation we use $U_\lambda^*\lesssim\lambda^{-k}\|u\|_{H^k}$.
This gives
\begin{align*}
 &\|T_{b,j}\|_2+\|(\nabla b)\mathcal Q_j u\|_2\\
 &\qquad\lesssim\lambda^{-k-\gamma}
       \big([\nabla u]_{C^\gamma}\|b\|_{H^k}+[b]_{C^\gamma}\|\nabla u\|_{H^k}\big),\\
 &\|\mathfrak P_j-[\mathfrak L_j^2,\mathcal Q_j]\widetilde u\|_2\\
 &\qquad\lesssim\lambda^{1-k-\gamma}[b]_{C^\gamma}\|b\|_{H^k}
      +\lambda^{-k}\|\nabla u\|_\infty\|u\|_{H^k}.
\end{align*}
For the first estimate, integration in time uses
$\int_0^t [\nabla u]_{C^\gamma}\dd s\le \mathcal L_\gamma(t)$ and Cauchy--Schwarz on the
velocity dissipation. For the second, \eqref{tail:initial},
\eqref{tail:hyp} and \eqref{tail:rough} control the time $L^2$
norm. The commutator contribution satisfies
\[
 \lambda^{-1}\|[\mathfrak L_j^2,\mathcal Q_j]\widetilde u\|_{L^2_tL^2}
 \lesssim\lambda^{-k-\gamma}\sup_{[0,t]}[A]_{C^\gamma}
      \big(\|\nabla u\|_{L^2_tH^k}+\|\nabla u^{\rm heat}\|_{L^2_tH^k}\big)
\]
by \eqref{tail:diffusion}. The heat norm is $O(\eps)$ by Plancherel.

For $(a_{\rm c},a_{\rm p})=(e_3,b)$ or $(0,u)$, respectively, differentiation
of the symbol and $\partial_t u^{\rm heat}=\Delta u^{\rm heat}$ express the remainders
$\mathcal R_{B,j}$ and $\mathcal R_{t,j}$ as
\[
 (\mathcal Q_j\nabla u^{\rm heat})(a_{\rm c}+a_{\rm p})
           +\big(\partial_A \mathcal Q_j[-A\nabla a_{\rm p}]\big)u^{\rm heat} .
\]
The matrix derivative acts at the output point. By
$\|\nabla a_{\rm p}\|_3\lesssim\|a_{\rm p}\|_{H^{3/2}}$ and Bernstein from $L^2$
to $L^6$, the second term costs one power of $\lambda$ on the
heat input, as does the derivative in $\mathcal Q_j\nabla u^{\rm heat}$ against $e_3+b$.
Since $\|(u^{\rm heat})_{\sim j}(s)\|_2\lesssim
\eps\lambda^{-k}e^{-c\lambda^2s}$, these contributions are bounded
by $C\eps(1+\mathcal M)\lambda^{-k-1}$ in $L^1_tL^2$.
For the remaining product with $u$ we use
\[
 \|u\|_{L^4_tL^\infty}\lesssim\mathcal M(1+t)^{1/4},
 \qquad
 \|\lambda e^{-c\lambda^2 s}\|_{L^{4/3}(0,\infty)}
          \lesssim\lambda^{-1/2}.
\]
The first bound follows from the second inequality in \eqref{tail:tensor}
and $H^2\hookrightarrow L^\infty$, since \eqref{tail:initial} and
\eqref{tail:hyp} give $\|u\|_{L^2(0,t;H^{k+1})}\lesssim\mathcal M(1+t)^{1/2}$.
Since $\eta<\gamma<1/2$, this proves \eqref{tail:sources}.

In the energy test of \eqref{tail:subtract} against $(\mathsf X_j,\mathsf Y_j)$,
the two $D_B$ terms cancel since $\divg B=0$. With
\[
 \begin{aligned}
 \mathcal E_j^\chi&=\|\mathsf X_j\|_2^2+\|\mathsf Y_j\|_2^2,\\
 \mathfrak r_j^\chi&=\|(T_{b,j},(\nabla b)\mathcal Q_j u,
                       \mathcal R_{B,j},\mathcal R_{t,j})\|_2 ,
 \end{aligned}
\]
the energy inequality reads
\[
 \frac{\dif}{\dif t}\mathcal E_j^\chi+c\lambda^2\|\mathsf Y_j\|_2^2
 \lesssim\|\nabla u\|_\infty\mathcal E_j^\chi
       +\mathfrak r_j^\chi\sqrt{\mathcal E_j^\chi}
       +\lambda^{-2}\|\mathfrak P_j\|_2^2 .
\]
After multiplication by $\exp(-C\int_0^t\|\nabla u(s)\|_\infty\dd s)$
we pair $\mathfrak r_j^\chi$ with the running supremum of the square root
of the weighted energy and absorb half of this supremum squared.
The reciprocal of the integrating factor grows at most polynomially
by \eqref{tail:integrals}. The initial bounds and \eqref{tail:sources}
therefore imply \eqref{tail:angular}.

By \eqref{tail:recover} and \eqref{tail:angular},
\begin{equation}\label{tail:inner}
 \lambda^k\|\Delta_j^{\rm in}b(t)\|_2+
     \lambda^{k+1}\int_0^t\|\mathcal Q_j^\chi u(s)\|_2\dd s
       \lesssim K_*e^{Ct}\lambda^{-\eta}.
\end{equation}
For the first term the freezing error after weighting is at most
$C\lambda^{-\gamma}[A]_{C^\gamma}\|b\|_{H^k}$, and \eqref{main:energy}
suffices on the finitely many small blocks. For the second term
we combine Cauchy--Schwarz in time on $\mathsf Y_j$ with
$\lambda^{k+1}\int_0^t\|\mathcal Q_j^\chi u^{\rm heat}\|_2\dd s\lesssim\eps\lambda^{-1}$.
To place a derivative on the input, for each $l\in\{1,2,3\}$ take
$\Psi_j=\partial_l\widetilde\Delta_j^{\rm ann}$. The identity
$\mathcal Q_j\partial_l u=\Psi_j\mathcal Q_j u+[\mathcal Q_j,\Psi_j]u$
and \eqref{tail:freeze} with $a=1$ give
\[
 \|\mathcal Q_j\partial_l u\|_2\lesssim\lambda\|\mathcal Q_j u\|_2+
          \lambda^{1-\gamma}[A]_{C^\gamma}\|u_{\sim j}\|_2 .
\]
By annular localization,
$\lambda\|u_{\sim j}\|_2\simeq\|\nabla u_{\sim j}\|_2$, so the
second term integrated with weight $\lambda^k$ costs at most
$C\lambda^{-\gamma}\sqrt t\,\sup_{[0,t]}[A]_{C^\gamma}
 \|\nabla u\|_{L^2_tH^k}$. Thus \eqref{tail:inner} gives
\begin{equation}\label{tail:input-derivative}
 \lambda^k\int_0^t\|\mathcal Q_j^\chi\nabla u\|_2\dd s
      \lesssim K_*e^{Ct}\lambda^{-\eta}.
\end{equation}

\subsection{Damping outside the inner cone}

For $a\ge0$ and integers $J\ge1$ we write
\[
 \mathcal T_J^a(g)=
   \left(\sum_{j\ge J}\lambda_j^{2a}\|\Delta_jg\|_2^2\right)^{1/2}.
\]
In \eqref{tail:weights} we now choose $0<\theta_0<\eta$ and $a=k$,
keeping $J$ fixed throughout each application of \eqref{tail:energy}.
All positive velocity frequencies have full damping, while on the
support of $\Delta_j^{\rm out}$, $j\ge0$, we have
$|z|/\langle\xi\rangle\gtrsim\alpha_{\rm cone}$. Consequently
\begin{equation}\label{tail:coercivity}
 \mathcal Z_{\mathbf m}^2\ge c_{\alpha_{\rm cone}}\mathcal E_{\mathbf m}-
                   CK_*^2 e^{Ct}2^{-2\theta_0 J}.
\end{equation}
The bottom block contributes $O(\eps^2 2^{-2\theta_0 J})$ by
\eqref{main:energy}. For the inner magnetic contribution we use
\eqref{tail:inner}. Since $0<\theta_0<\eta$, the geometric sum satisfies
\[
 \sum_{0\le j<J}2^{2\theta_0(j-J)}2^{-2\eta j}
           +\sum_{j\ge J}2^{-2\eta j}\lesssim2^{-2\theta_0 J}.
\]
The outer contribution is estimated directly by
$\|\partial_3 b_j\|_{H^{-1}}$ since the outer cutoff acts on $b_j$.

Combining \eqref{tail:energy} and \eqref{tail:coercivity} gives,
for a constant $\mu_0>0$ independent of $J$,
\[
 \begin{aligned}
 &\mathcal E_{\mathbf m}'+\tfrac12 c_1\mathcal Z_{\mathbf m}^2+\mu_0\mathcal E_{\mathbf m}\\
 &\qquad\le C \big(\|\nabla u\|_\infty+\|u\|_\infty^2+\|b\|_\infty^2\big)\mathcal E_{\mathbf m}+CK_*^2e^{Ct}2^{-2\theta_0 J}.
 \end{aligned}
\]
We have $\mathcal E_{\mathbf m}(0)\lesssim\eps^2$ uniformly in $J$. By
\eqref{tail:integrals} the time integral of the coefficient of
$\mathcal E_{\mathbf m}$ on the right grows at most logarithmically.
The resulting factor $(2+t)^{C\mathcal M}$ times $e^{-\mu_0t}$
is bounded by $C e^{-\mu_0t/2}$ for $\mathcal M\le1$, and the
same polynomial factor in the source term is absorbed by increasing
the positive exponential rate. Integration therefore gives
\[
 \sqrt{\mathcal E_{\mathbf m}(t)}
 \lesssim\eps e^{-ct}+K_*e^{Ct}2^{-\theta_0 J}.
\]
On $[t,\min(t+1,S)]$ the coefficient has uniformly bounded integral
by \eqref{tail:hyp} and \eqref{tail:initial}. Thus \eqref{tail:cl} yields
\begin{equation}\label{tail:fixed}
 \begin{aligned}
 &\left(\sum_{j\ge J}\lambda_j^{2k}
 \left[\sup_{t\le s\le\min(t+1,S)}\|f_j(s)\|_2^2
       +\int_t^{\min(t+1,S)}\|\nabla u_j(s)\|_2^2\dd s\right]\right)^{1/2}\\
 &\hspace{24mm}\lesssim\eps e^{-ct}+K_*e^{Ct}2^{-\theta_0 J}.
 \end{aligned}
\end{equation}
The first term reflects the size of the initial square sum, while
the second gains a power of the frequency cutoff.

\subsection{The inner cone for the transported matrix}

We use \eqref{frame:laws} and \eqref{tail:rough} to prove
\begin{equation}\label{tail:matrix-in}
 \lambda^k\|\Delta_j^{\rm in}\mathsf R(t)\|_2
     \lesssim K_*e^{Ct}\lambda^{-\eta}\qquad(j\ge n_0).
\end{equation}
We again use $\mathcal Q_j=\mathcal Q_j^\chi$. At time zero $\mathsf R(0)=\nabla U_1$.
On the input support $|\xi_h|\simeq\lambda$ and $|\xi|\simeq\lambda$.
Use the horizontal cutoff $\chi_h(D_h/\lambda)$ from the estimate
of $\mathsf X_j(0)$. By
\eqref{tail:compare} and the horizontal bound in \eqref{lab:damped},
\[
 \begin{aligned}
 \|(\mathcal Q_j\mathsf R)(0)\|_2
 &\lesssim\lambda\|\chi_h(D_h/\lambda)(U_1)_{\sim j}\|_2\\
 &\lesssim\lambda^{-k-\rho_h}\|U_1\|_{L_x^2H_h^{k+1+\rho_h}}
 \lesssim\eps\lambda^{-k-\eta},
 \end{aligned}
\]
since $\eta<\rho_h$. The horizontal cutoff is essential here because
the enlarged annulus alone also contains nearly vertical frequencies.

Expanding the products in the time equation of \eqref{frame:laws}
and using $\mathcal Q_j\mathsf P=-\mathcal Q_j\mathsf R$, we obtain
\[
 \begin{aligned}
 D_t(\mathcal Q_j\mathsf R)
 &=\mathsf P \mathcal Q_j\nabla u-(\mathcal Q_j\mathsf R)\nabla u
       -\tau^{-1}(\mathcal Q_j\mathsf C)\mathsf P\\
 &\quad+\tau^{-1}\mathsf C(\mathcal Q_j\mathsf R)+\mathcal R_j^*,\\
 \mathcal R_j^*
 &=[D_t,\mathcal Q_j]\mathsf R-\mathcal R_j(\mathsf R,\nabla u)
          +\tau^{-1}\mathcal R_j(\mathsf C,\mathsf R).
 \end{aligned}
\]
By \eqref{tail:basic} and \eqref{tail:matrix-product} with $\beta=\gamma$,
\begin{align*}
 \lambda^{k+\gamma}\|\mathcal R_j^*\|_2
 &\lesssim [\nabla u]_{C^\gamma}\|\mathsf R\|_{H^k}
              +[\mathsf R]_{C^\gamma}\|\nabla u\|_{H^k}\\
 &\quad+\tau^{-1}\big([\mathsf C]_{C^\gamma}\|\mathsf R\|_{H^k}
              +[\mathsf R]_{C^\gamma}\|\mathsf C\|_{H^k}\big).
\end{align*}
Its integral up to time $t$ is bounded by $CK_*e^{Ct}$ using
\eqref{tail:rough} and the square sum for the velocity dissipation.
The terms with $\mathcal Q_j\nabla u$ and $\mathcal Q_j\mathsf C$ have combined
$L^1_tL^2$ norm at most $CK_*e^{Ct}\lambda^{-k-\eta}$ by
\eqref{tail:input-derivative}, \eqref{tail:compare} and
\eqref{tail:rough}. The terms linear in $\mathcal Q_j\mathsf R$ have
coefficient bounded by $\|\nabla u\|_\infty+C\tau^{-1}\eps$, whose
time integral is $O(\mathcal M\log(2+t))$. The $L^2$ transport
test and Gronwall give
$\lambda^k\|(\mathcal Q_j\mathsf R)(t)\|_2\lesssim K_*e^{Ct}\lambda^{-\eta}$.
Applying \eqref{tail:recover} introduces an error bounded after
weighting by
$C\lambda^{-\gamma}[A]_{C^\gamma}\|\mathsf R\|_{H^k}$.
This proves \eqref{tail:matrix-in}.

\subsection{The outer cone and the moving threshold}

On the outer cone we have
$\|\partial_3 \Delta_j^{\rm out}\mathsf R\|_2\gtrsim
\alpha_{\rm cone}\lambda\|\Delta_j^{\rm out}\mathsf R\|_2$. As $\|b\|_\infty$
is small compared with $\alpha_{\rm cone}$, this lower bound absorbs
$\|b\cdot\nabla \Delta_j^{\rm out}\mathsf R\|_2$ by Bernstein.
Using $D_B\mathsf R=\nabla b-\mathsf R\nabla b-\nabla\mathsf V$
from \eqref{frame:laws} gives
\begin{align*}
 \lambda\|\Delta_j^{\rm out}\mathsf R\|_2
 &\lesssim_{\alpha_{\rm cone}}\lambda\|\Delta_j^{\rm out} b\|_2
       +\|\Delta_j^{\rm out}(\mathsf R\nabla b)\|_2+\|\Delta_j^{\rm out}(\nabla\mathsf V)\|_2\\
 &\quad+\|[b\cdot\nabla,\Delta_j^{\rm out}]\mathsf R\|_2 .
\end{align*}
The two low inputs give zero both in $\Delta_j^{\rm out}(\mathsf R\nabla b)$
and in the commutator. Since $\divg b=0$, writing $K_j^{\rm out}$ for the
kernel of $\Delta_j^{\rm out}$ gives the commutator formula
\[
 [b\cdot\nabla,\Delta_j^{\rm out}]\mathsf R(X)=
 \int \nabla K_j^{\rm out}(y)\cdot\big(b(X)-b(X-y)\big)\mathsf R(X-y)\dd y .
\]
For $b_{\rm lo}$, the low gradient in the product and the absolute
$\gamma$ moment of the differentiated kernel in the commutator
together give $C\lambda^{1-\gamma}[b]_{C^\gamma}\|\mathsf R_{\rm hi}\|_2$.
For $b_{\rm hi}$ the product costs at most
$C\|\nabla b_{\rm hi}\|_2\|\mathsf R\|_\infty$. In the commutator,
$\|b_{\rm hi}(\cdot)-b_{\rm hi}(\cdot-y)\|_2\le2\|b_{\rm hi}\|_2$
and $\|\nabla K_j^{\rm out}\|_1\lesssim\lambda$. The two bounds
therefore sum to at most $C\lambda B_\lambda^*\|\mathsf R\|_\infty$.
It follows that
\begin{equation}\label{tail:matrix-out}
 \begin{aligned}
 \lambda^k\|\Delta_j^{\rm out}\mathsf R\|_2
 &\lesssim_{\alpha_{\rm cone}}\lambda^{-\gamma}[b]_{C^\gamma}\|\mathsf R\|_{H^k}
       +\lambda^k B_\lambda^*\\
 &\quad+\lambda^{k-1}\|\Delta_j^{\rm out}(\nabla\mathsf V)\|_2 .
 \end{aligned}
\end{equation}
The middle term retains the high magnetic derivative. For a
fixed overlap constant $C_1$ and $J>C_1$, almost orthogonality gives
\[
 \begin{aligned}
 \sum_{j\ge J}\lambda_j^{2k} (B_{\lambda_j}^*)^2
 &\lesssim\sum_{i\ge J-C_1}\|b_i\|_2^2
        \sum_{J\le j\le i+C_1}
           \big(\lambda_j^{2k}+\lambda_j^{2k-2}\lambda_i^2\big)\\
 &\lesssim \mathcal T_{J-C_1}^k(b)^2 ,
 \end{aligned}
\]
where both exponents $k$ and $k-1$ are positive. The remaining
terms in \eqref{tail:matrix-out} have square sum norm at most
$CK_*e^{Ct}2^{-\eta J}$ by \eqref{tail:rough}.
Combining \eqref{tail:fixed}, \eqref{tail:matrix-in} and
\eqref{tail:matrix-out} gives, for every sufficiently large
fixed integer $J$,
\begin{equation}\label{tail:matrix-fixed}
 \mathcal T_J^k(\mathsf R(t))\lesssim
             \eps e^{-ct}+K_*e^{Ct}2^{-\theta_0 J}.
\end{equation}

We fix an integer $j_{\rm ov}$ large enough to allow for the
frequency shifts in the two products in Section~\ref{sec:field}.
Let $C_{\rm H}>0$ bound the exponential growth rates in
\eqref{tail:rough} and \eqref{tail:unit}, and let $C_{\rm tail}>0$
bound those in \eqref{tail:fixed} and \eqref{tail:matrix-fixed}.
We take $A_0$ so large that $J(t)-j_{\rm ov}$ exceeds the fixed
lower thresholds for every $t\ge0$ and
\[
 \theta_0 A_0\log 2>C_{\rm tail}+1,\qquad
 \gamma A_0\log 2>2C_{\rm H}+1 .
\]
For $J=\lceil J(t)-j_{\rm ov}\rceil$ the first slope condition gives
\[
 e^{C_{\rm tail}t}2^{-\theta_0J}
 \le 2^{\theta_0(j_{\rm ov}-A_0)}e^{-t}\le e^{-t}
\]
since $A_0\ge j_{\rm ov}$. Evaluating the fixed-threshold estimates
at this $J$ gives, for some $c_2>0$,
\begin{equation}\label{tail:moving}
 \mathcal T_{\lceil J(t)-j_{\rm ov}\rceil}^k(f(t))
       +\mathcal T_{\lceil J(t)-j_{\rm ov}\rceil}^k(\mathsf R(t))
                   \lesssim K_*e^{-c_2t}.
\end{equation}
The second slope condition allows two factors from \eqref{tail:unit} in
the projected product of Section~\ref{sec:first}. In particular,
\begin{equation}\label{tail:holder-product}
 2^{-\gamma J(t)}e^{2C_{\rm H}t}\le e^{-t}\qquad(t\ge0).
\end{equation}
The constant in \eqref{tail:moving} is independent of
$A_0$. All constants in this section are independent of $N$. The
choice of $A_0$ uses only the unweighted square sums and supremum
bounds in \eqref{tail:initial} and \eqref{tail:hyp}, together with
the fixed indices and cutoffs.

\section{Low-frequency estimates, vertical moments, and velocity window bounds}\label{low:section}

Near $z=0$, summing the available absolute bounds for the induction
source loses a logarithm. Indeed, on every dyadic
window $I_D$, \eqref{low:sources} below gives
\[
 \|\mathcal F\|_{L^1(I_D;L^1)}
 \le \sqrt D\,\|\mathcal F\|_{L^2(I_D;L^1)}\lesssim\mathcal M^2 .
\]
Summing this bound up to time $T$ costs $O(\rho\mathcal M^2\log(2+T))$
for the Fourier transform of the integrated divergence. We first
estimate the time integral at each frequency and then use the
cancellation for large time lags.

We fix a smooth radial cutoff $\chi_{\rm lo}$ with values in $[0,1]$,
equal to one on the unit ball and supported in the ball of radius two.
For $r>0$ set $P_{\ge r}=I-\chi_{\rm lo}(D/r)$ and put
$P_{\rm lo}=I-P_{\ge N}$. We take $N$ large enough that the symbol
of $P_{\rm lo}$ is one on the support of the bottom block.
All intervals are truncated at $S$, and the suprema include $[0,1]$
at scale one. We estimate $B_*,Z_b,Z_u,U_{\rm all},U_{\rm vert}$
and $U_\infty$ from Section~\ref{setup:lowquant} in terms of
\begin{equation}\label{low:inputs}
\begin{aligned}
 \mathcal E_{\rm low}
 &=\sup_{t\le S}\left(\tau^{1/4}\|\nabla b(t)\|_2+
                     \tau^{1/2}\|b(t)\|_\infty\right)\\
 &\quad+\sup_T\left(T^{1/2}\|\nabla u\|_{L^2(I_T;L^\infty)}
       +T^{3/4}\|\partial_3\nabla u\|_{L^2(I_T;L^2)}\right).
\end{aligned}
\end{equation}
On the initial interval the spatial supremum of $u$ enters only
through a time $L^2$ norm.

\begin{lemma}\label{low:lemma}
Suppose that for a smooth solution the six quantities above,
$\mathcal E_{\rm low}$ and $\eps$ are bounded by $C_{\rm low}\mathcal M$
with $\mathcal M$ sufficiently small. For every sufficiently large
$N$, both $C$ and $C_N$ below are independent of $A_0$, $S$ and
the smoothing of the initial data. Both may depend on $C_{\rm low}$,
and only $C_N$ may depend on $N$.
With $K_*=\eps+\mathcal M^2$, we have
\begin{equation}\label{low:fixed}
\begin{aligned}
 \tau^{1/4}\|P_{\rm lo} b(t)\|_2+\tau^{-1/4}\|xP_{\rm lo} b(t)\|_2
       +\tau^{3/4}\|P_{\rm lo}u(t)\|_2&\le C_N K_*,\\
 T^{1/4+n/2}\|\partial_3^n P_{\rm lo}u\|_{L^2(I_T;L^2)}
     &\le C_N K_*,\qquad n=0,1 .
\end{aligned}
\end{equation}
For the full fields we have
\begin{equation}\label{low:out}
 B_*+Z_b+Z_u+U_{\rm all}+U_{\rm vert}+U_\infty
   \le C_N K_*+C N^{-1}\mathcal E_{\rm low}.
\end{equation}
\end{lemma}

Of the initial bounds in \eqref{main:data}, the proof uses only
$\|f_0\|_2+\|xf_0\|_2+\mathcal B_0^{\rm iso}\lesssim\eps$.
In the fixed ball estimate \eqref{low:fixed} the
unknown norms enter quadratically, and the linear term in \eqref{low:out} has a
coefficient that tends to zero as $N$ increases.

\subsection{The sources and their time integrals}

On each source interval $I_D$ write
$\|\cdot\|_{p,q}=\|\cdot\|_{L^p(I_D;L^q(\R^3))}$.
For estimates spanning several windows we specify the interval.
The energy law \eqref{main:energy} from the left
endpoint gives $\|\nabla u\|_{2,2}\lesssim B_*D^{-1/4}$.
The equations take the form
\[
 u_t-\Delta u=\partial_3 b+\mathbb P\divg Q,\qquad
 b_t=\partial_3u+\divg\mathcal F,\qquad
 \mathcal F=u\otimes b-b\otimes u .
\]
The tensors satisfy the following estimates on each $I_D$.
\begin{equation}\label{low:sources}
\begin{aligned}
 \|(Q,\mathcal F)\|_{\infty,1}+\|\mathcal F\|_{2,1}
    &\lesssim\mathcal M^2D^{-1/2},\\
 \|(\mathcal F,u\otimes u)\|_{2,2}
    &\lesssim\mathcal M^2D^{-3/4},\\
 \|Q\|_{2,2}&\lesssim\mathcal M^2D^{-1/4},\\
 \|x\mathcal F\|_{2,1}&\lesssim\mathcal M^2,\\
 \|xQ\|_{2,2}&\lesssim\mathcal M^2D^{1/4},\\
 \|\partial_t(b\otimes b)\|_{2,1}
    &\lesssim\mathcal M^2D^{-1}.
\end{aligned}
\end{equation}
The bounds on $\mathcal F$ in $L^2_tL^1$ follow from
$U_{\rm all}$ for $u$ and $B_*$ for $b$, with $Z_b$ in place
of $B_*$ when the weight $x$ falls on $b$. For the second and third
lines of \eqref{low:sources}, H\"older's inequality gives
\[
\begin{aligned}
 \|(\mathcal F,u\otimes u)\|_{2,2}
 &\lesssim \|u\|_{2,\infty}\|f\|_{\infty,2}
 \lesssim \mathcal M^2D^{-3/4},\\
 \|Q\|_{2,2}
 &\le \sqrt D\,\|b\|_{\infty,\infty}\|b\|_{\infty,2}
     +\|u\|_{2,\infty}\|u\|_{\infty,2}
 \lesssim \mathcal M^2D^{-1/4}.
\end{aligned}
\]
For $xQ$, the
pairing of $xb$ with $b$ in $L^\infty_tL^\infty$ costs an extra
$\sqrt D$ from time integration, while $xu$ is paired with $u$ in
$L^2_tL^\infty$. The last line follows by pairing $b$ with $b_t$
and using
\[
 \|b_t\|_{2,2}\le \|\partial_3u\|_{2,2}
    +\|b\|_{\infty,\infty}\|\nabla u\|_{2,2}
    +\|u\|_{2,\infty}\|\nabla b\|_{\infty,2}
 \lesssim(\mathcal M+\mathcal M^2)D^{-3/4}.
\]
The $L^2$ multiplier bound gives $\|\pi\|_2\lesssim\|Q\|_2$,
which will enter the moment estimate.

\subsection{A resolvent estimate for the induction source}

For $\rho=|\xi|$ and $\Phi_\xi(X)=e^{-iX\cdot\xi}$, we define
\[
 \mathfrak b_{x,h}(v)=\|b(v)\|_{L_x^1 L_h^2},\qquad
 \mathcal I_{t_1,t_2}(\xi)=\int_{t_1}^{t_2}\widehat{\divg\mathcal F}(v,\xi)\dd v .
\]
Splitting the integral in $x$ at $|x|=d$ gives
$\mathfrak b_{x,h}\lesssim d^{1/2}\|b\|_2+d^{-1/2}\|xb\|_2$.
Minimizing in $d$ yields $\mathfrak b_{x,h}\lesssim(B_*Z_b)^{1/2}$.
We claim that for $0\le t_1\le t_2\le S$,
\begin{equation}\label{low:primitive}
 |\mathcal I_{t_1,t_2}(\xi)|\lesssim \rho\left(
 \mathfrak b_{x,h}(t_1)^2+\mathfrak b_{x,h}(t_2)^2+
 |z|^{1/2}\int_{t_1}^{t_2} \mathfrak b_{x,h}(v)\|u(v)\|_2\dd v\right).
\end{equation}

We freeze $B$ at each physical time $v$ and denote by
$\mathcal S_\varsigma^B g$ the solution at auxiliary time
$\varsigma\ge0$ of
\[
 (\partial_\varsigma+D_B)(\mathcal S_\varsigma^B g)=0,\qquad
 \mathcal S_0^B g=g(v),\qquad B=B(v).
\]
The Fourier truncation and integer Sobolev estimates of
Section~\ref{lab:section} apply to $B(v)=e_3+b(v)$ since $b(v)$
is a smooth solenoidal Sobolev field and the constant part
contributes zero to the energy.
Uniqueness, the $L^2$ identity
and density give a strongly continuous semigroup of isometries on $L^2$.
For smooth Sobolev data on bounded intervals in $\varsigma$, the
difference quotients of $\mathcal S_\varsigma^B g$ in $v$ converge to the solution with
datum $\partial_v g$ and source $-(\partial_v b)\cdot\nabla (\mathcal S_\varsigma^B g)$.
This follows from the same estimates with one extra spatial
derivative on $\mathcal S_\varsigma^B g$. By \eqref{setup:frozen}, the two directional
derivatives of $\mathcal S_\varsigma^B g$ solve the homogeneous transport
equation. Uniqueness gives
\[
\begin{aligned}
 D_t(\mathcal S_\varsigma^B g)&=\mathcal S_\varsigma^B(D_t g),
 \qquad D_t=\partial_v+u(v)\cdot\nabla,\\
 D_B(\mathcal S_\varsigma^B g)&=\mathcal S_\varsigma^B(D_B g)
      =-\partial_\varsigma(\mathcal S_\varsigma^B g).
\end{aligned}
\]
Since the semigroup acts by isometries, its Laplace transform converges
for every $\lambda_{\rm r}>0$ and defines a resolvent on $L^2$
\cite[Theorem~3.1.7]{Arendt}. We write
\[
 \mathscr R_{\lambda_{\rm r}} g
 =\lim_{L_0\to\infty}\mathscr R_{\lambda_{\rm r},L_0}g,\qquad
 \mathscr R_{\lambda_{\rm r},L_0}g
 =\int_0^{L_0}e^{-\lambda_{\rm r}\varsigma}\mathcal S_\varsigma^B g\dd\varsigma .
\]
For $L_0>0$ and $q=\mathscr R_{\lambda_{\rm r},L_0}g$, differentiation in $v$
and integration by parts in $\varsigma$ yield
\begin{equation}\label{low:scalar}
 \begin{aligned}
 D_tq&=\mathscr R_{\lambda_{\rm r},L_0}D_tg,\\
 (D_B+\lambda_{\rm r})q&=\mathscr R_{\lambda_{\rm r},L_0}(D_B+\lambda_{\rm r})g
               =g-e^{-\lambda_{\rm r} L_0}\mathcal S_{L_0}^B g.
 \end{aligned}
\end{equation}
The isometry bounds the tail in $C([0,S];L^2)$ by
$\lambda_{\rm r}^{-1}e^{-\lambda_{\rm r} L_0}\sup_v\|g(v)\|_2$. Applying this
estimate also to $D_tg$ and $D_Bg$ gives strong convergence
of both directional derivatives, identified in distributions.
Thus $\mathscr R_{\lambda_{\rm r}}=(D_B+\lambda_{\rm r})^{-1}$,
where $D_B$ has domain $\{q\in L^2:D_Bq\in L^2\}$ with the derivative
taken in distributions. Indeed, the limiting
equation extends by density to $g\in L^2$. For an $L^2$ solution of
the homogeneous equation, spatial mollification leaves a commutator
tending to zero in $L^2$ by the Lipschitz bound on $B$ and density.
Taking the real part of the $L^2$ test and using $\lambda_{\rm r}>0$
then gives uniqueness.

For the slice estimate, fix $v$ and first take $g\in C_c^\infty(\R^3)$.
For $0<L_0<\infty$ the auxiliary transport estimates give
$q=\mathscr R_{\lambda_{\rm r},L_0}g\in H^1(\R^3)$. Solenoidality gives
$\operatorname{Re}(\overline q B\cdot\nabla q)=\tfrac12\divg(B|q|^2)$.
Testing \eqref{low:scalar} against $\overline q$ on a horizontal
slice and taking real parts yields
\[
\begin{aligned}
 &\tfrac12\partial_x\int_{\R^2}(B)_3|q|^2\dd x_h+\lambda_{\rm r}\|q\|_{L_h^2}^2\\
 &\qquad=\operatorname{Re}\int_{\R^2}\overline q
       \big(g-e^{-\lambda_{\rm r} L_0}\mathcal S_{L_0}^B g\big)\dd x_h .
\end{aligned}
\]
By \eqref{low:inputs}, the vertical component satisfies
$1/2\le (B)_3\le3/2$. Since $q\in H^1_x L_h^2\hookrightarrow
C_0(\R_x;L_h^2)$, it vanishes at both ends in $L_h^2$. Integrating
from $-\infty$ to an arbitrary slice and over the entire line, then using
$\|q\|_2\le\lambda_{\rm r}^{-1}\|g\|_2$, we obtain
\[
 \|q\|_{L_x^\infty L_h^2}^2+\lambda_{\rm r}\|q\|_2^2
 \lesssim \int_\R\|q\|_{L_h^2}\|g\|_{L_h^2}\dd x
       +e^{-\lambda_{\rm r} L_0}\lambda_{\rm r}^{-1}\|g\|_2^2 .
\]
The two pairings $L_x^\infty,L_x^1$ and $L_x^2,L_x^2$ in the integral
give two bounds. In each case Young's inequality absorbs half the
left side. Strong $L^2$ convergence gives convergence in $L_h^2$ on
almost every slice along a subsequence. Lower semicontinuity of
the essential supremum as $L_0\to\infty$ then gives
\begin{equation}\label{low:scalarbound}
 \|\mathscr R_{\lambda_{\rm r}} g\|_{L_x^\infty L_h^2}
 +\sqrt{\lambda_{\rm r}}\|\mathscr R_{\lambda_{\rm r}} g\|_2
 \lesssim\min\big\{\|g\|_{L_x^1 L_h^2},\lambda_{\rm r}^{-1/2}\|g\|_2\big\} .
\end{equation}
By $L^2$ continuity of the resolvent and the same lower semicontinuity
argument, \eqref{low:scalarbound} extends to $g\in L^2$. When
$g\in L^2\cap L_x^1L_h^2$, truncation and mollification give
simultaneous approximation in both norms.

We now take $g=-b\cdot\nabla\Phi_\xi=-(D_B+iz)\Phi_\xi$,
$w_\xi=u\cdot\nabla\Phi_\xi=D_t\Phi_\xi$ and $q_{\lambda_{\rm r}}=\mathscr R_{\lambda_{\rm r}} g$.
For fixed $\xi$, multiplication by $\nabla\Phi_\xi$ preserves the
Sobolev regularity of $b$ and $u$. Since $D_tg=-(D_B+iz)w_\xi$,
the limit of \eqref{low:scalar} gives
\[
 D_tq_{\lambda_{\rm r}}=-w_\xi+(\lambda_{\rm r}-iz)\mathscr R_{\lambda_{\rm r}} w_\xi,\qquad
 D_Bq_{\lambda_{\rm r}}=g-\lambda_{\rm r}q_{\lambda_{\rm r}} .
\]
Here $q_{\lambda_{\rm r}}$ is scalar. For the bilinear pairing
$\mathfrak J_\xi(v)=\int_{\R^3} bq_{\lambda_{\rm r}}\dd X\in\mathbb C^3$, we use
$D_tb=D_Bu$, the two divergence constraints and
\[
 -ug-bw_\xi=(u\otimes b-b\otimes u)\nabla\Phi_\xi
       =\mathcal F\nabla\Phi_\xi
\]
to obtain
\[
 \frac{\dif}{\dif v}\mathfrak J_\xi(v)
 =\int_{\R^3}\big(\mathcal F\nabla\Phi_\xi+
      \lambda_{\rm r} uq_{\lambda_{\rm r}}+(\lambda_{\rm r}-iz)b\,\mathscr R_{\lambda_{\rm r}} w_\xi\big)\dd X .
\]
To justify this identity, fix $\lambda_{\rm r}>0$ and first use
$\mathscr R_{\lambda_{\rm r},L_0}g$ and
$\mathscr R_{\lambda_{\rm r},L_0}w_\xi$ in place of the two full
resolvents. With $q=\mathscr R_{\lambda_{\rm r},L_0}g$, insert the
spatial cutoff $\chi_{{\rm sp},R_{\rm x}}(X)=\chi_{\rm sp}(X/R_{\rm x})$, where
$\chi_{\rm sp}\in C_c^\infty(\R^3)$ equals one near the origin.
The terms in which a derivative falls on the cutoff satisfy
\[
 \left|\int_{\R^3}\big((u\cdot\nabla\chi_{{\rm sp},R_{\rm x}})b
             -(B\cdot\nabla\chi_{{\rm sp},R_{\rm x}})u\big)q\dd X\right|
 \lesssim R_{\rm x}^{-1}\big(\|u\|_\infty\|b\|_2+\|B\|_\infty\|u\|_2\big)\|q\|_2 .
\]
The right-hand side tends to zero in $L^1(0,S)$ as $R_{\rm x}\to\infty$ at fixed
$\lambda_{\rm r},L_0$. After this limit, \eqref{low:scalar} gives
one additional term on the right-hand side for finite $L_0$, namely
\[
 e^{-\lambda_{\rm r}L_0}\int_{\R^3}
 \big(u\,\mathcal S_{L_0}^B g+b\,\mathcal S_{L_0}^B w_\xi\big)\dd X .
\]
We integrate the truncated identity over $[t_1,t_2]$
before letting $L_0\to\infty$. The time integral of this additional
term tends to zero by the $L^2$ isometry and Cauchy--Schwarz.
The other terms converge by the strong convergence following
\eqref{low:scalar}.
The integral of $\mathcal F\nabla\Phi_\xi$ over space and
$[t_1,t_2]$ equals $-(2\pi)^{3/2}\mathcal I_{t_1,t_2}$.
For the endpoint pairing and the term $\lambda_{\rm r} uq_{\lambda_{\rm r}}$ we use
the $L^1_xL^2_h$ bound in \eqref{low:scalarbound} for $g$. For the
last term we use the $L^2$ bound there for $w_\xi$. More precisely,
\[
\begin{aligned}
 \|q_{\lambda_{\rm r}}\|_{L_x^\infty L_h^2}+\sqrt{\lambda_{\rm r}}\,\|q_{\lambda_{\rm r}}\|_2
 &\lesssim\|g\|_{L_x^1L_h^2}\le\rho\mathfrak b_{x,h},\\
 \|\mathscr R_{\lambda_{\rm r}} w_\xi\|_{L_x^\infty L_h^2}
 &\lesssim\lambda_{\rm r}^{-1/2}\|w_\xi\|_2\le\rho\lambda_{\rm r}^{-1/2}\|u\|_2 .
\end{aligned}
\]
Thus $|\mathfrak J_\xi|\lesssim\rho\mathfrak b_{x,h}^2$ and
\[
 \begin{aligned}
 |\mathcal I_{t_1,t_2}|
 &\lesssim \rho\big(\mathfrak b_{x,h}(t_1)^2+\mathfrak b_{x,h}(t_2)^2\big)\\
 &\quad+\rho(\sqrt{\lambda_{\rm r}}+|z|/\sqrt{\lambda_{\rm r}})
                \int_{t_1}^{t_2} \mathfrak b_{x,h}(v)\|u(v)\|_2\dd v .
 \end{aligned}
\]
Taking $\lambda_{\rm r}=|z|$ for $z\ne0$ and letting $\lambda_{\rm r}\searrow 0$
for $z=0$ with $t_1,t_2$ fixed proves \eqref{low:primitive}.
In particular, $\sup_{t_1\le t_2}|\mathcal I_{t_1,t_2}(\xi_h,0)|
\lesssim|\xi_h| B_*Z_b$.

\subsection{Fourier estimates on the fixed ball}

The linear solution matrix at elapsed time $\theta\ge0$ is
$\mathsf G(\theta,\xi)=\exp(\theta\mathscr A(\xi))$, where
\[
 \mathscr A(\xi)=\begin{pmatrix}-\rho^2& iz\\ iz&0\end{pmatrix},
 \qquad
 \mu,\nu=\tfrac12\big(\rho^2\pm\sqrt{\rho^4-4z^2}\big).
\]
Here $\mu$ corresponds to the plus sign. With
$\mathscr K(\theta,\xi)=(e^{-\theta\nu}-e^{-\theta\mu})/(\mu-\nu)$,
extended continuously at a double root, direct exponentiation gives
\begin{equation}\label{low:G}
 \begin{aligned}
 \mathsf G_{uu}&=\partial_\theta\mathscr K,&
 \mathsf G_{ub}=\mathsf G_{bu}&=iz\mathscr K,\\
 \mathsf G_{bb}&=\mathsf G_{uu}+\rho^2\mathscr K,&
 \mathscr K(0,\xi)&=0 .
 \end{aligned}
\end{equation}
For the homogeneous system,
$\partial_\theta(|\widehat u|^2+|\widehat b|^2)=-2\rho^2|\widehat u|^2$.
Thus $\|\mathsf G(\theta,\xi)\|\le1$.
Suppressing the argument $\xi$, the solution satisfies
\[
 \widehat f(t)=\mathsf G(t)\widehat f_0+
 \int_0^t\mathsf G(t-s)
 \binom{\widehat{\mathbb P\divg Q}(s)}
       {\widehat{\divg\mathcal F}(s)}\dd s .
\]

We split the ball $\rho\le2N$ into two regions. For fixed
$0<c_{\rm sep}<1/2$, the first is given by $\rho\le2(1+\theta)^{-1/2}$
or $|z|\ge c_{\rm sep}\rho^2$. There we have
\begin{equation}\label{low:wave}
 |\mathsf G|+\frac{|\partial_z\mathsf G|+|\mathscr K|}{1+\theta}
       \lesssim_N e^{-c(1+\theta)\rho^2}.
\end{equation}
For $|z|\ge\rho^2$ away from the origin, the imaginary gap is
comparable to $|z|$ and both rates have real part $\rho^2/2$.
In the range $c_{\rm sep}\rho^2\le|z|\le\rho^2$ the real parts are
bounded below by $c\rho^2$. The integral representation
$\mathscr K=\int_0^\theta e^{-(\theta-v)\mu-v\nu}\dd v$
then bounds $\mathsf G$ by
$C(1+\theta\rho^2)e^{-c\theta\rho^2}$, including at a double root.
Differentiating the exponential gives
$\partial_z\mathsf G=\int_0^\theta\mathsf G(\theta-v)
(\partial_z\mathscr A)\mathsf G(v)\dd v$.
On $\rho\le2(1+\theta)^{-1/2}$, contraction and
$|\mathscr K|\le\theta$ suffice.

In the remaining region we use dyadic shells
$\rho\simeq R\gtrsim(1+\theta)^{-1/2}$ and denote the vertical
width by $\ell_{R,\theta}=R/\sqrt{1+\theta}$. Write
$\mathsf G_{[0]}=\mathsf G_{bb}$, $\mathsf G_{[1]}=\mathsf G_{bu}$
and $\mathsf G_{[2]}=\mathsf G_{uu}$.
For $d=0,1,2$, $r_1,r_2\in\{0,1\}$ and any fixed large $n_{\rm dec}$,
\begin{equation}\label{low:shell}
\begin{aligned}
 |\partial_z^{r_1}\partial_\theta^{r_2}\mathsf G_{[d]}|
 &\lesssim_{N,n_{\rm dec}}\ell_{R,\theta}^{-r_1}(1+\theta)^{-r_2}
       (R\sqrt{1+\theta})^{-d}\langle z/\ell_{R,\theta}\rangle^{-n_{\rm dec}},\\
 |\mathscr K|&\lesssim_{N,n_{\rm dec}}R^{-2}\langle z/\ell_{R,\theta}\rangle^{-n_{\rm dec}}.
\end{aligned}
\end{equation}
Here $\mu\simeq\mu-\nu\simeq R^2$ and $\nu=z^2/\mu$. At fixed
$\xi_h$, differentiation of $\nu^2-\rho^2\nu+z^2=0$ gives
\[
 (\mu-\nu)\partial_z\nu=2z(1-\nu),\qquad
 |\partial_z\nu|\lesssim_N |z|/R^2 .
\]
To include the mixed derivative in \eqref{low:shell}, put
\[
 s_R=R\sqrt{1+\theta},\qquad \eta_z=z/\ell_{R,\theta},\qquad
 a_\mu=\mu/R^2,\qquad d_\mu=(\mu-\nu)/R^2 .
\]
Then $s_R\gtrsim1$, $|\eta_z|\lesssim s_R$ and $a_\mu,d_\mu\simeq1$.
At fixed $R,\theta,\xi_h$, the identities
$\rho^2/R^2=|\xi_h|^2/R^2+\eta_z^2/(1+\theta)$ and $z/R^2=\eta_z/s_R$
give bounded first derivatives in $\eta_z$, since $|z|\lesssim R^2$
and
\[
 \frac{|\eta_z|}{1+\theta}=\frac{|z|}{s_R}
 \lesssim\frac{R^2}{s_R}=\frac R{\sqrt{1+\theta}}\lesssim N .
\]
The root formula and $d_\mu\simeq1$ therefore bound
$\partial_{\eta_z}a_\mu$ and $\partial_{\eta_z}d_\mu$ in terms of $N$.
For $d=0,1,2$ the respective coefficients of $e^{-\theta\nu}$ are
\[
 \frac{a_\mu}{d_\mu},\qquad \frac{i\eta_z}{s_Rd_\mu},\qquad
 -\frac{\eta_z^2}{s_R^2a_\mu d_\mu}.
\]
These coefficients and their first derivatives in $\eta_z$ are bounded by
$C_N s_R^{-d}\langle \eta_z\rangle^2$. The fast coefficients are the
corresponding entries of the identity minus the slow coefficients.
If $r_2=1$, first differentiate in $\theta$ at fixed $\xi$.
This multiplies the slow and fast terms by
$-\nu=-\eta_z^2/((1+\theta)a_\mu)$ and $-\mu=-s_R^2a_\mu/(1+\theta)$,
respectively. Applying $\partial_z=\ell_{R,\theta}^{-1}\partial_{\eta_z}$
at fixed $\theta$ then costs the inverse width and at most polynomial
factors in $\eta_z$ for the slow term and in $s_R$ for the fast term.
For $\theta\ge1$, $e^{-c\eta_z^2}$ and $e^{-cs_R^2}$ absorb these factors.
Since $|\eta_z|\lesssim s_R$, the latter also supplies
$s_R^{-d}\langle \eta_z\rangle^{-n_{\rm dec}}$. For $\theta<1$ both
$s_R$ and $|\eta_z|$ are bounded in terms of $N$. The same exponential
bounds and $(\mu-\nu)^{-1}\lesssim R^{-2}$ give the estimate for
$\mathscr K$.
The radius $2(1+\theta)^{-1/2}$ separating the two regions can
be replaced by any comparable radius with fixed comparison constants.

We denote either divergence symbol by $\mathfrak d$, including
the projection $\mathbb P$ in the momentum equation. Homogeneity
and smoothness off the origin give $|\mathfrak d|\lesssim\rho$
and $|\partial_z\mathfrak d|\lesssim1$, also for the weak derivative.
For $n=0,1,2$ the following table gives upper bounds for the
$L^2_\xi$ norms up to constants depending on $N$.
\begin{equation}\label{low:symbols}
\begin{array}{c|c|c}
 \text{symbol}& \text{slow shell}& \rho\le2N\\ \hline
 \partial_z(\mathsf G_{bu}\mathfrak d)
      & R^{1/2}(1+\theta)^{-1/4}&(1+\theta)^{-1/4}\\
 \mathsf G_{bu}\mathfrak d
      & R^{3/2}(1+\theta)^{-3/4}&(1+\theta)^{-3/4}\\
 \mathsf G_{bb}\mathfrak d
      & R^{5/2}(1+\theta)^{-1/4}&(1+\theta)^{-1/4}\\
 z^n\mathsf G_{uu}\mathfrak d
      & R^{n+1/2}(1+\theta)^{-5/4-n/2}&(1+\theta)^{-5/4-n/2}\\
 z^n\mathscr K\mathfrak d
      & R^{n+1/2}(1+\theta)^{-1/4-n/2}&(1+\theta)^{-1/4-n/2}
\end{array}
\end{equation}
In \eqref{low:shell} the volume contributes $R \ell_{R,\theta}^{1/2}$,
each $z$ costs $\ell_{R,\theta}$, and a derivative on $\mathsf G_{bu}$ or
$\mathfrak d$ costs at most $\ell_{R,\theta}^{-1}$ or $C/R$ relative to
its bound. The resulting powers of $R$ sum geometrically.
In the region of \eqref{low:wave}, Gaussian integration gives
$C_N(1+\theta)^{-5/4-n/2}$ for $z^n\mathsf G\mathfrak d$,
with an extra factor $1+\theta$ for $\mathscr K$ or
$\partial_z\mathsf G$ in place of $\mathsf G$.
We also obtain
$\|(\partial_z\mathsf G_{bb})\mathfrak d\|_{L^\infty(\rho\le2N)}
\lesssim_N(1+\theta)^{1/2}$ from $R/\ell_{R,\theta}$ in \eqref{low:shell}
and $\rho(1+\theta)e^{-c(1+\theta)\rho^2}$ in \eqref{low:wave}.

For the time convolutions we need, at each fixed frequency with
$\rho\le2N$ and for $\iota=u,b$,
\begin{equation}\label{low:time}
 \int_0^\infty\rho^2|\mathsf G_{u\iota}|^2\dd\theta\le\tfrac12,
 \qquad
 \int_0^\infty |z|\rho |\mathsf G_{u\iota}|\dd\theta\le C_N .
\end{equation}
The first bound follows from the energy identity for each unit
column and also applies to $\mathsf G_{bu}=\mathsf G_{ub}$.
For the second bound, when $0<|z|\le c_{\rm sep}\rho^2$, the slow $ub$
term contributes at most $C|z|\rho(|z|/\rho^2)(\rho^2/z^2)=C\rho$,
and the slow $uu$ term has an additional bounded factor.
The fast and wave terms contribute at most $C_N|z|/\rho$ for
$\rho>0$. Since $|z|\le\rho\le2N$, these estimates give
\eqref{low:time}. At $z=0$ the second integrand vanishes.

\subsection{Initial data and the two time ranges}

For $R\le2N$, let $f_0^{[R]}$ be a smooth radial shell localization
of $f_0$. The ball hypothesis and the initial moment give
\[
 \|\widehat f_0^{[R]}\|_2\lesssim_N\eps R^{3/2},\qquad
 \|\partial_z\widehat f_0^{[R]}\|_2\lesssim_N\eps,\qquad
 \|\sup_z|\widehat f_0^{[R]}|\|_{L^2_{\xi_h}}\lesssim_N\eps R^{3/4}.
\]
The derivative of the shell cutoff costs $O(R^{-1})$. For the
last bound, the fundamental theorem of calculus in $z$ followed
by Cauchy--Schwarz gives
\[
 \big\|\sup_z|\widehat f_0^{[R]}|\big\|_{L^2_{\xi_h}}^2
 \le 2\int_{\R^3}|\widehat f_0^{[R]}|\,|\partial_z\widehat f_0^{[R]}|\dd\xi
 \le 2\|\widehat f_0^{[R]}\|_2\|\partial_z\widehat f_0^{[R]}\|_2 .
\]
In \eqref{low:shell} with $\theta=t$, the bound for the supremum
contributes $R^{3/4}\ell_{R,\theta}^{1/2}$ to the homogeneous
$L^2$ norms, and $z^n$ contributes $\ell_{R,\theta}^n$.
Thus the contributions on each shell, up to $C_N\eps$, are
\[
\begin{array}{c|c}
 \mathsf G_{bb} & R^{5/4}\tau^{-1/4}\\
 z^n\mathsf G_{ub},\ z^n\mathsf G_{uu}
      & R^{1/4+n}\tau^{-3/4-n/2},\ R^{-3/4+n}\tau^{-5/4-n/2}\\
 \partial_z\mathsf G_{bb},\ \partial_z\mathsf G_{bu}
      & R^{1/4}\tau^{1/4},\ R^{-3/4}\tau^{-1/4}.
\end{array}
\]
We use $\mathsf G_{bu}=\mathsf G_{ub}$ and sum the negative powers
of $R$ from $R\gtrsim\tau^{-1/2}$. In \eqref{low:wave} the
initial ball bound and the Gaussian give $\tau^{-3/4-n/2}$ for
$z^n\mathsf G$ and $\tau^{1/4}$ for $\partial_z\mathsf G$.
Contraction controls the derivative on the data or the fixed cutoff.
This proves the homogeneous part of \eqref{low:fixed}. In particular,
the homogeneous contribution to $\partial_3^n P_{\rm lo}u(t)$ has
$L^2$ norm at most $C_N\eps\tau^{-3/4-n/2}$ for $n=0,1,2$.

For $t\in I_T$, $T\ge2$, we split the Duhamel integral at $s_0=T/2$.
On $0\le s\le s_0$ the lag $\theta=t-s$ is comparable to $T$,
so we can use the fixed radius $2h$ with $h=T^{-1/2}$ in the
frequency division. The velocity bound gives
\[
 \int_0^{s_0}\|u(v)\|_2\dd v\lesssim U_{\rm all}\sum_{D\le T}D^{1/4}
       \lesssim U_{\rm all} h^{-1/2}.
\]
Writing $\mathcal I_s=\mathcal I_{0,s}$ in \eqref{low:primitive},
we obtain on each slow shell $\rho\simeq R\gtrsim h$, $R\lesssim N$,
\[
 \sup_{s\le s_0}|\mathcal I_s(\xi)|
 \lesssim\mathcal M^2 R(1+\sqrt{|z|/h})
 \lesssim_N\mathcal M^2 R\langle z/(Rh)\rangle^{1/2}.
\]
For $\mathfrak g=\mathsf G_{bb},\partial_z\mathsf G_{bb}$ or
$(iz)^n\mathsf G_{ub}$, we use $\mathcal I_0=0$ and
$\partial_s[\mathfrak g(t-s)]=-(\partial_\theta\mathfrak g)(t-s)$.
Integration by parts at fixed frequency gives
\begin{equation}\label{low:early}
\begin{aligned}
 &\int_0^{s_0}\mathfrak g(t-s)\widehat{\divg\mathcal F}(s)\dd s\\
 &\qquad=\mathfrak g(t-s_0)\mathcal I_{s_0}
   +\int_0^{s_0}(\partial_\theta\mathfrak g)(t-s)\mathcal I_s\dd s .
\end{aligned}
\end{equation}
The decay in \eqref{low:shell} absorbs the extra half power of
$\langle z/(Rh)\rangle$. Since the lag derivative gains $h^2$
and $Th^2=1$, both terms have the same bound.
Multiplying $R^2(Rh)^{1/2}$ by the respective kernel bounds
$1,(Rh)^{-1},(Rh)^n h/R$ gives the following $L^2_\xi$ estimates,
up to $C_N\mathcal M^2$.
\[
\begin{array}{c|c|c}
 \mathfrak g&\text{one slow shell}&\text{sum of slow shells}\\ \hline
 \mathsf G_{bb} & R^{5/2}h^{1/2} & T^{-1/4}\\
 \partial_z\mathsf G_{bb} & R^{3/2}h^{-1/2}& T^{1/4}\\
 (iz)^n\mathsf G_{ub} & R^{n+3/2}h^{n+3/2}& T^{-3/4-n/2}
\end{array}
\]
For the magnetic moment we distribute $\partial_z$ in the original
Duhamel formula before restricting in frequency and apply
\eqref{low:early} only to the term with $\partial_z\mathsf G_{bb}$.
In this order the derivative acts on neither $\mathcal I_s$ nor
the frequency partition.

For the nonlinear terms below we suppress $C_N\mathcal M^2$
unless indicated otherwise. All sums over source scales are dyadic.
For $0\le t\le2$ the estimates follow from \eqref{low:sources}
and the boundedness of the symbols and their first $z$ derivatives
on the fixed ball of finite volume.

\smallskip
\noindent\textit{Magnetic field.}
For the momentum contribution to $P_{\rm lo}b$,
\eqref{low:symbols} gives
$T^{-3/4}\int_0^{s_0}(1+s)^{-1/2}\dd s\lesssim T^{-1/4}$
on the early interval. On the recent interval Cauchy--Schwarz
at each frequency and the first bound in \eqref{low:time} give
$\|Q\|_{L^2([s_0,t];L^2)}\lesssim T^{-1/4}$.
The recent induction term is bounded by $\sqrt T\,T^{-3/4}$
since $|\mathsf G_{bb}\mathfrak d|\lesssim_N1$.
For the early induction term, \eqref{low:wave} gives
$T^{-5/4}\log(2+T)$ since $\|\mathcal F\|_{1,1}\lesssim1$
on each source interval. The slow part follows from \eqref{low:early}.

\smallskip
\noindent\textit{Magnetic moment.}
We first estimate $P_{\rm lo}(xb)$ using $x=i\partial_z$
on the Fourier side. The momentum term with
$\partial_z(\mathsf G_{bu}\mathfrak d)$ applied to $Q$
is bounded by
\[
 C\int_0^t(1+t-s)^{-1/4}(1+s)^{-1/2}\dd s\lesssim T^{1/4}.
\]
For $xQ$, Cauchy--Schwarz in time at each frequency, the first
bound in \eqref{low:time} and Plancherel give
\[
 \left\|\int_0^t\mathsf G_{bu}(t-s)\mathfrak d\,\widehat{xQ}(s)\dd s
       \right\|_{L^2(\rho\le2N)}
 \lesssim\|xQ\|_{L^2(0,t;L^2)}
 \lesssim\left(\sum_{D\le2T}D^{1/2}\right)^{1/2}
 \lesssim T^{1/4}.
\]
For $\mathsf G_{bb}\mathfrak d$ applied to $x\mathcal F$, the
early bound is $T^{-1/4}\sum_{D\le T}D^{1/2}\lesssim T^{1/4}$
and the recent one is
$\|(1+\theta)^{-1/4}\|_{L^2(0,2T)}\lesssim T^{1/4}$.
A derivative on the induction divergence contributes at most
$C\sum_{D\le 2T}D^{-1/4}\lesssim1$ by the $L^2$ bound for $\mathcal F$.

For $(\partial_z\mathsf G_{bb})\widehat{\divg\mathcal F}$ on the
recent interval, \eqref{low:sources} on the two adjacent windows gives
$\|\mathcal F\|_{L^2([s_0,t];L^2)}\lesssim\mathcal M^2 T^{-3/4}$.
Since $\|(1+\theta)^{1/2}\|_{L^2(0,2T)}\lesssim T$, Cauchy--Schwarz
bounds this contribution by $C_N\mathcal M^2 T^{1/4}$.
On the early interval, with $C_N\mathcal M^2$ again suppressed,
\eqref{low:wave}
gives $CT^{-1/4}\log(2+T)$, and \eqref{low:early} gives
$CT^{1/4}$ on the slow region. Finally,
$\|[x,P_{\rm lo}]b\|_2\le CN^{-1}\|\chi_{\rm lo}(D/(2N))b\|_2$.
The preceding unweighted estimate on the enlarged ball controls
this term with the same dependence on $K_*$.

\smallskip
\noindent\textit{Velocity.}
For $\partial_3^n P_{\rm lo}u$, $n=0,1,2$, \eqref{low:symbols}
bounds the early $Q$ term by $CT^{-5/4-n/2}T^{1/2}$ at each time.
The early induction term is bounded by $CT^{-5/4-n/2}\log(2+T)$
in \eqref{low:wave} and $CT^{-3/4-n/2}$ on the slow region.

For $Q_b=b\otimes b$ on the recent interval we use
$\partial_s[\mathscr K(t-s)]=-\mathsf G_{uu}(t-s)$ and integrate
by parts. Since $\mathscr K(0)=0$, the contribution of $Q_b$ before
applying the cutoff is
\begin{equation}\label{low:stress}
 (iz)^n\mathscr K(t-s_0)\mathfrak d\widehat Q_b(s_0)
 +\int_{s_0}^t (iz)^n\mathscr K(t-s)\mathfrak d
                        \partial_s\widehat Q_b(s)\dd s .
\end{equation}
After applying $P_{\rm lo}$, the boundary term has $L^2$ norm
at most $CT^{-1/4-n/2}T^{-1/2}$. Restoring constants, we obtain
the following bound for the combined contribution of the homogeneous
term, the early terms and this boundary term to $\partial_3^n P_{\rm lo}u$.
\begin{equation}\label{low:remainder}
 C_N K_* T^{-3/4-n/2}\quad\text{in }L^\infty(I_T;L^2),\qquad n=0,1,2 .
\end{equation}
We estimate the remaining recent terms here for $n=0,1$.
The case $n=2$ uses the second directional dissipation in
Section~\ref{sec:speed}.

With $\mathcal U_u=-u\otimes u$, $\mathcal U_b=\mathcal F$
and $I^*=[T/2,2T]\cap[0,S]$, we write for $\iota=u,b$
\[
 \mathfrak v_\iota(t,\xi)=\int_{s_0}^t
       \chi_{\rm lo}(\xi/N)\mathsf G_{u\iota}(t-s)
        \mathfrak d\widehat{\mathcal U_\iota}(s,\xi)\dd s .
\]
By \eqref{low:time} we can apply Cauchy--Schwarz to
$\mathfrak v_\iota$ and Young's inequality to $z\mathfrak v_\iota$
at each frequency. Plancherel then gives
\begin{equation}\label{low:point}
 \begin{aligned}
 \|\mathfrak v_\iota\|_{L^\infty(I_T;L^2_\xi)}
      +\|z\mathfrak v_\iota\|_{L^2(I_T;L^2_\xi)}
 &\lesssim_N\|\mathcal U_\iota\|_{L^2(I^*;L^2)}\\
 &\lesssim_N\mathcal M^2 T^{-3/4}.
 \end{aligned}
\end{equation}
For the integral in \eqref{low:stress} we take the $L^2_\xi$ norm
inside the time integral. By \eqref{low:symbols} and
$\|\partial_t Q_b\|_{L^2(I^*;L^1)}\lesssim\mathcal M^2 T^{-1}$,
the same bounds hold for $n=0,1$ by Cauchy--Schwarz and Young's
inequality in time, respectively, since
\begin{equation}\label{low:lags}
 \|(1+\theta)^{-1/4}\|_{L^2(0,2T)}
 +\|(1+\theta)^{-3/4}\|_{L^1(0,2T)}
 \lesssim T^{1/4}.
\end{equation}
Multiplication by $\sqrt T$ converts the pointwise estimate for $n=0$
to the interval bound and completes the proof of \eqref{low:fixed}.

\subsection{Recovery of the field and interval bounds}

For $t\in I_T$, $T\ge2$, energy monotonicity gives
$\|f(t)\|_2\le(2/T)^{1/2}\|f\|_{L^2(I_{T/2};L^2)}$.
On the preceding interval we combine \eqref{low:fixed} with
$\|P_{\ge N} b\|_2\lesssim N^{-1}\|\nabla b\|_2$ and the energy bound
$\|P_{\ge N}u\|_{L^2(0,S;L^2)}\lesssim N^{-1}\eps$.
Including the initial energy estimate for $t\le2$, we obtain
\begin{equation}\label{low:field}
 B_*\le C_NK_*+CN^{-1}\mathcal E_{\rm low}.
\end{equation}
Starting \eqref{main:energy} afresh on $I_T$ and using
$\nabla\partial_3u$ for the differentiated high frequencies gives
\[
 U_{\rm all}\le C_NK_*+CN^{-1}B_*,
 \qquad U_{\rm vert}\le C_NK_*+CN^{-1}\mathcal E_{\rm low}.
\]
For the spatial supremum, horizontal Bernstein and one-dimensional
interpolation in $x$ on the same interval yield
\[
 \|P_{\rm lo}u\|_{L^2_tL^\infty}
 \lesssim_N\|P_{\rm lo}u\|_{L^2_tL^2}^{1/2}
       \|\partial_3P_{\rm lo}u\|_{L^2_tL^2}^{1/2}
 \lesssim_N K_* T^{-1/2}.
\]
On each positive annulus, scaling gives an $L^1$ kernel norm
$O(\lambda_j^{-1})$ for
$\widetilde\Delta_j^{\rm ann}\Delta^{-1}\divg$, which recovers $u_j$
from $\nabla u_j$. The high-pass cutoff is uniformly bounded on
$L^\infty$, being the identity minus a convolution with uniformly
bounded $L^1$ kernel. Summing
$\sum_{\lambda_j\gtrsim N}\lambda_j^{-1}\lesssim N^{-1}$ gives
$\|P_{\ge N}u\|_{L^2_tL^\infty}\lesssim N^{-1}\|\nabla u\|_{L^2_tL^\infty}$,
which supplies the high-frequency part of the bound on $U_\infty$.

\subsection{The joint moment and the high-frequency magnetic moment}\label{low:moments}

The two weighted fields satisfy
\[
\begin{aligned}
 (D_t-\Delta)(xu)+x\nabla\pi
     &=D_B(xb)-(B)_3 b+(u)_3u-2\partial_3u,\\
 D_t(xb)&=D_B(xu)-(B)_3u+(u)_3 b .
\end{aligned}
\]
Here $(B)_3=1+(b)_3$ and $(u)_3,(b)_3$ denote the vertical components.
The two $D_B$ terms cancel in the joint energy test against
$(xu,xb)$. Integrating by parts gives
\[
\begin{aligned}
 \langle x\nabla\pi,xu\rangle
 &=-\langle\pi,\divg(x^2u)\rangle=-2\langle\pi,x(u)_3\rangle,\\
 -2\langle\partial_3u,xu\rangle
 &=-\int_{\R^3}x\partial_3|u|^2\dd X=\|u\|_2^2 .
\end{aligned}
\]

To justify the test, we first replace $x$ by
$\chi_{{\rm v},R_{\rm x}}=x\chi_{\rm v}(x/R_{\rm x})$ with $\chi_{\rm v}\in C_c^\infty(\R)$
equal to one near zero. The transport and pressure corrections
acquire a factor $\chi_{{\rm v},R_{\rm x}}'$, and the diffusion correction is
$-2\chi_{{\rm v},R_{\rm x}}'\partial_3u-\chi_{{\rm v},R_{\rm x}}''u$. For $\chi_{{\rm v},R_{\rm x}}-\chi_{{\rm v},R'_{\rm x}}$ the
first two derivatives are uniformly bounded for $R_{\rm x},R'_{\rm x}\ge1$ and
vanish on $|x|\le c\min(R_{\rm x},R'_{\rm x})$. Thus the joint energy estimate
for the difference involves only the weighted initial difference
and the $L^1_tL^2$ tails of $u,b,\nabla u,\pi$ times bounded
coefficients on compact intervals of smooth existence.
These tend to zero, giving convergence of $\chi_{{\rm v},R_{\rm x}} f$ to $xf$
in $C_tL^2$ and of $\nabla(\chi_{{\rm v},R_{\rm x}}u)$ to $\nabla(xu)$ in $L^2_tL^2$.
The energy identity follows by passage to the limit.

We set $\mathfrak Z=\sup_{t\le S}\tau^{-3/4}\|xf(t)\|_2$.
On $I_D$, each unweighted quadratic term, including the pressure,
has $L^2_tL^2$ norm at most $C\mathcal M^2 D^{-1/4}$ by the product
bounds in \eqref{low:sources}. Pairing with the moments and
integrating therefore contributes at most
$C\mathcal M^2 D^{-1/4}\sqrt D\,\mathfrak Z D^{3/4}$.
The two linear terms from $(B)_3$ are bounded by
$CB_*\mathfrak Z D^{3/2}$ and the diffusion correction by
$CB_*^2 D^{1/2}$. Summation over $D$ and division by $\tau^{3/2}$
give
\begin{equation}\label{low:joint}
 \mathfrak Z^2\lesssim\eps^2+B_*^2+\mathfrak Z(B_*+\mathcal M^2),\qquad
 Z_u\lesssim K_*+B_* .
\end{equation}
The joint estimate allows the magnetic moment to grow like $\tau^{3/4}$,
whereas we need $\tau^{1/4}$. At high frequencies we combine $b$ with
an order-$(-1)$ multiple of $u$ to isolate the slow linear mode, whose
damping controls the derivative of its symbol in the moment test.

We choose $N$ large enough that the roots are real and separated
for $\rho\ge N/8$, with $\mu\simeq\mu-\nu\simeq\rho^2$ and
$\nu=z^2/\mu$. Define the smooth nonnegative symbol
$\nu_N(\xi)=(1-\chi_{\rm lo}(8\xi/N))\nu(\xi)$ for $\rho>N/8$
and set it to zero elsewhere. Thus $\nu_N=\nu$ on $\rho\ge N/4$.
Writing $p_N(\xi)=1-\chi_{\rm lo}(\xi/N)$, we set
\[
 \mathfrak a_N(\xi)=p_N(\xi)\frac{iz}{\mu},\qquad
 \widetilde b_N=P_{\ge N} b+\mathfrak a_N(D)u ,
\]
where $\mathfrak a_N$ is set to zero for $\rho<N$. In particular,
the symbol of $P_{\ge N/4}$ equals one on the support of $\mathfrak a_N$.
On $\rho\ge N/4$,
\[
 |\mathfrak a_N|\lesssim \rho^{-1},\quad
 |\partial_z\mathfrak a_N|\lesssim \rho^{-2},\quad
 \rho|\mathfrak a_N|\lesssim\sqrt\nu,\quad
 |\partial_z\nu|\lesssim N^{-1}\sqrt\nu .
\]
These bounds follow from $|\partial_z\mu|\lesssim|z|$,
$\nu=z^2/\mu$ and the support of the cutoff derivative on
$\rho\simeq N$.

We first control $xP_{\ge N/4}u$ by the heat equation
\[
\begin{aligned}
 (\partial_t-\Delta)(xP_{\ge N/4}u)
   &=\partial_3(xP_{\ge N/4}b)-P_{\ge N/4}b-2\partial_3P_{\ge N/4}u\\
   &\quad+P_{\ge N/4}\mathbb P\divg(xQ)
                   +[x,P_{\ge N/4}\mathbb P\divg]Q .
\end{aligned}
\]
On these frequencies the $L^2$ operator norms of the heat kernel
with one or zero derivatives are bounded by
$C\theta^{-1/2}e^{-cN^2\theta}$ and $Ce^{-cN^2\theta}$, respectively.
Their time integrals are $O(N^{-1})$ and $O(N^{-2})$.
For the first line we use
$\|xP_{\ge N/4}b\|_2\le\|xb\|_2+CN^{-1}\|b\|_2$,
placing the derivative of $P_{\ge N/4}u$ on the kernel and invoking
\eqref{main:energy}. The commutator symbol is bounded, so
Cauchy--Schwarz in time bounds its contribution by
$CN^{-1}\|Q\|_{L^2(0,t;L^2)}\lesssim N^{-1}\mathcal M^2$.
For $xQ$ we use Cauchy--Schwarz at each frequency with
$\int_0^\infty\rho^2e^{-2\theta\rho^2}\dd\theta=1/2$ for $\rho>0$,
and then $\|xQ\|_{L^2(0,t;L^2)}\lesssim\mathcal M^2\tau^{1/4}$
by \eqref{low:sources}. Including the initial term $C\eps$ yields
\begin{equation}\label{low:ux}
 U_{\rm mom}:=\sup_{t\le S}\tau^{-1/4}\|xP_{\ge N/4}u(t)\|_2
      \le C(K_*+N^{-1}Z_b+N^{-2}B_*).
\end{equation}

On the support of $p_N$, the identities $\mu+\nu=\rho^2$ and
$\mu\nu=z^2$ give
\[
\begin{aligned}
 iz\,\mathfrak a_N&=-p_N z^2/\mu=-\nu p_N,\\
 iz\,p_N-\rho^2\mathfrak a_N&=(\mu-\rho^2)\mathfrak a_N
                             =-\nu\mathfrak a_N.
\end{aligned}
\]
These are the coefficients of $\widehat b$ and $\widehat u$ in the
linear part of $\partial_t\widehat{\widetilde b_N}$. Thus
$\widetilde b_N$ solves
\[
\begin{aligned}
 (D_t+\nu_N(D))\widetilde b_N
   &=P_{\ge N}(b\cdot\nabla u)+[u\cdot\nabla,P_{\ge N}]b\\
   &\quad+u\cdot\nabla(\mathfrak a_N(D)u)
                 +\mathfrak a_N(D)\mathbb P\divg Q .
\end{aligned}
\]
After multiplication by $x$, we test against $x\widetilde b_N$.
Both $\widehat{\widetilde b_N}$ and
$\widehat{x\widetilde b_N}=i\partial_z\widehat{\widetilde b_N}$ are
supported in $\rho\ge N$, where $\nu_N=\nu$. Since
$\widehat{[\nu_N(D),x]\widetilde b_N}
=-i(\partial_z\nu_N)\widehat{\widetilde b_N}$, we obtain
\[
 |\langle [\nu_N(D),x]\widetilde b_N,x\widetilde b_N\rangle|
 \le CN^{-1}\|\widetilde b_N\|_2\|\nu_N(D)^{1/2}(x\widetilde b_N)\|_2 .
\]
The principal stress term contributes at most
$C\|xQ\|_2\|\nu_N(D)^{1/2}(x\widetilde b_N)\|_2$, and the bound on
$\partial_z(\mathfrak a_N\mathfrak d)$ gives
$CN^{-1}\|Q\|_2\|x\widetilde b_N\|_2$ for its commutator. For the first two
terms on the right we have
\[
 \|xP_{\ge N}(b\cdot\nabla u)\|_2+\|x[u\cdot\nabla,P_{\ge N}]b\|_2
 \le C\|\nabla u\|_\infty\big(\|xb\|_2+N^{-1}\|b\|_2\big).
\]
Since $\divg u=0$, the transport commutator involves the derivative
of the kernel of $I-P_{\ge N}$, the difference $u(X)-u(X-y)$ and $b(X-y)$.
Writing $x=(x-y_3)+y_3$ leads to the first and second absolute
moments of the differentiated kernel, bounded by $C$ and $C/N$.
Commuting $x$ with $P_{\ge N}$ in the first term costs $C/N$.

For the remaining velocity term the support and derivative bounds
on $\mathfrak a_N$ yield
\[
 \|x\nabla(\mathfrak a_N(D)u)\|_2
       \lesssim\|xP_{\ge N/4}u\|_2+N^{-1}\|u\|_2 .
\]
Multiplication by $\|u\|_\infty$ and integration on $I_D$ give
at most $C\mathcal M^2D^{1/4}$, using \eqref{low:ux} only in the
form $U_{\rm mom}\lesssim\mathcal M$. The same bound holds for the
additional $(u)_3\widetilde b_N$ from transport since $\|\widetilde b_N\|_2\lesssim B_*\tau^{-1/4}$.

The transport pairing vanishes by incompressibility. This cancellation
is justified by spatial mollification of $x\widetilde b_N\in C_tL^2$, since the
mollifier commutator is bounded in $L^2$ by
$C\|\nabla u\|_\infty\|x\widetilde b_N\|_2$ and converges to zero by density.
We collect the coefficients of the terms linear in
$\|x\widetilde b_N\|_2$ in $\mathfrak e_N(t)$. This includes the
stress commutator bound $CN^{-1}\|Q\|_2$, whose integral on $I_D$ is
at most $CN^{-1}\sqrt D\,\|Q\|_{2,2}\lesssim N^{-1}\mathcal M^2D^{1/4}$.
Young's inequality for the two damping pairings then gives
\[
\begin{aligned}
 &\frac{\dif}{\dif t}\|x\widetilde b_N\|_2^2+c\|\nu_N(D)^{1/2}(x\widetilde b_N)\|_2^2\\
 &\qquad\lesssim N^{-2}\|\widetilde b_N\|_2^2+\|xQ\|_2^2+\mathfrak e_N(t)\|x\widetilde b_N\|_2 ,\\
 &\int_{I_D} \mathfrak e_N\dd t\lesssim\mathcal M^2D^{1/4}.
\end{aligned}
\]
Writing $Z_{\widetilde b}=\sup_{t\le S}\tau^{-1/4}\|x\widetilde b_N(t)\|_2$, we integrate
from zero and use $\|x\widetilde b_N(0)\|_2\lesssim\eps$ and
$\sum_{D\le 2\tau}D^{1/2}\lesssim\tau^{1/2}$. It follows that
\[
 Z_{\widetilde b}^2\lesssim \eps^2+N^{-2}B_*^2+\mathcal M^4+\mathcal M^2 Z_{\widetilde b} ,
 \qquad Z_{\widetilde b}\lesssim K_*+N^{-1}B_* .
\]
Finally $\mathfrak a_N(D)=\mathfrak a_N(D)P_{\ge N/4}$ gives
$\|x\mathfrak a_N(D)u\|_2\le CN^{-1}\|xP_{\ge N/4}u\|_2+CN^{-2}\|u\|_2$.
Substituting this bound into $xP_{\ge N}b=x\widetilde b_N-x\mathfrak a_N(D)u$ and using
\eqref{low:fixed} and \eqref{low:ux}, we find
\[
 Z_b\le C_N K_*+CN^{-1}B_*+CN^{-2} Z_b .
\]
We fix $N$ large enough that $CN^{-2}\le1/2$ before choosing the
bootstrap threshold. Absorbing the last term and substituting
\eqref{low:field} here and in \eqref{low:joint} yields \eqref{low:out},
completing the proof of Lemma~\ref{low:lemma}.

\section{Coercive magnetic energy on positive annuli}\label{sec:field}

The linear damping of $b$ degenerates near $z=0$ even on a fixed
positive annulus. To recover the full $L^2$ norm of $b_j$, we combine
the matrix block $\Delta_j\mathsf R$ with $\mathcal K_j u$, where
$\mathcal K_j=\nabla\Delta_j(-\Delta)^{-1}$ for $j\ge0$.
The viscous term $\mathcal K_j\Delta u=-\nabla u_j$ cancels
$\nabla u_j$ in $\Delta_j D_t\mathsf R$.
Testing the equation for $\Gamma_j=\Delta_j\mathsf R+\mathcal K_j u$
and integrating by parts along $B$ then produces
$\langle\mathcal K_j b,\nabla b_j\rangle=\|b_j\|_2^2$, uniformly
in the direction of the frequency.

\subsection{The derivative of the moving weight}
At $M=k=3/2$, we use the slope $A_0$ chosen for
\eqref{tail:moving} and \eqref{tail:holder-product}.
The continuous, piecewise smooth weight $\omega_j$ satisfies $\omega'_j=\delta A_0(\log 2)\omega_j$ for
$j>J(t)$ and $\omega'_j=0$ for $j<J(t)$. The geometric sum
$\sum_{j>J(t)}\omega_j(t)^2\lesssim_\delta1$ is uniform in $t$.
Consequently, for any family $(g_j)$ satisfying
\[
\left(\sum_{j>J(t)}\lambda_j^{2\alpha}\|g_j(t)\|_2^2\right)^{1/2}
      \le CK_*e^{-ct}\qquad (1\le t\le S),
\]
Cauchy--Schwarz in $j$ and
$\int_{I_T}e^{-ct}\dd t\le c^{-1}e^{-cT}$ on
$I_T=[T,2T]\cap[1,S]$ give, for dyadic $1\le T\le S$,
\begin{equation}\label{field:weight}
 \sum_j\lambda_j^\alpha\|\omega'_j g_j\|_{L^1(I_T;L^2)}
       \lesssim_{A_0,\delta,c}K_*e^{-cT}.
\end{equation}
By \eqref{tail:moving}, this estimate applies directly to $f$ and
$\mathsf R$ at order $k$. We also apply it to $F$ at order $k-1$ and
to $W$ at order $k-2$. For $F$, the nonlinear correction is
$\mathbb P\divg(f\otimes b)$ (acting on each component of the pair),
so an output above $J(t)$ requires at least one input above $J(t)-C$.
We place the higher input in the square sum \eqref{tail:moving}
and use $\|f(t)\|_\infty\lesssim\mathcal M$ for $t\ge1$ on the
other input. For comparable frequencies $i$ and $l$, the factor
$2^{-k(i-j)}$ for $i\ge j-C$ is summable.
For $W$, the divergence costs one derivative, so we estimate the
tail of $F\otimes b$ at order $1/2$. A high-frequency
$F$ contributes its $H^{1/2}$ tail times $\|b\|_\infty$, and a
high-frequency $b_i$ pairs with
$\|F_{\le i+C}\|_\infty\lesssim\lambda_i\|F\|_{H^{1/2}}$.
For comparable inputs $|i-l|\le C$ and $i\ge j-C$, Bernstein gives
\[
 \lambda_j^{1/2}\|\Delta_j(F_i\otimes b_l)\|_2
 \lesssim 2^{-(i-j)/2}
 (\lambda_i^{1/2}\|F_i\|_2)(\lambda_i^{3/2}\|b_l\|_2).
\]
The kernel is summable.
The linear parts $\partial_3 f$ and $\partial_3 F$ are controlled
directly by the respective tails. We use the estimate for $F$
already at $J(t)-C$, so the fixed shift $j_{\rm ov}$ in
\eqref{tail:moving} accommodates both frequency shifts.

\subsection{An exact positive term on every annulus}

For $j\ge0$, the gradient in $\mathcal K_j$ acts componentwise
on vector fields. Recall the matrix
\[
 \Gamma_j=\Delta_j\mathsf R+\mathcal K_j u .
\]
From \eqref{frame:laws} we have
\[
 D_t\mathsf R=\nabla u-\mathsf R\nabla u-\tau^{-1}\mathsf C\mathsf P,
 \qquad D_B\mathsf R=\nabla b-\mathsf R\nabla b-\nabla\mathsf V.
\]
The term $\nabla u_j$ in $\Delta_j D_t\mathsf R$ cancels
$\mathcal K_j\Delta u=-\nabla u_j$ from the momentum equation.
The two derivatives of $\Gamma_j$ therefore satisfy
\begin{equation}\label{field:G}
\begin{aligned}
 D_t\Gamma_j&=D_B(\mathcal K_j b)+\mathfrak f_j,\qquad
 D_B\Gamma_j=\nabla b_j+\mathfrak h_j,\\
 \mathfrak f_j&=[D_t,\Delta_j]\mathsf R-\Delta_j(\mathsf R\nabla u)
   -\tau^{-1}\Delta_j(\mathsf C\mathsf P)\\
 &\quad+\mathcal K_j\mathbb P\divg Q
   +u\cdot\nabla\mathcal K_j u-b\cdot\nabla\mathcal K_j b,\\
 \mathfrak h_j&=[D_B,\Delta_j]\mathsf R-\Delta_j(\mathsf R\nabla b)
              -\Delta_j(\nabla\mathsf V)+D_B(\mathcal K_j u).
\end{aligned}
\end{equation}
Here $\mathbb P$ denotes the Leray projection on vector fields,
whereas $\mathsf P$ is the transported matrix coefficient. Since
$\mathsf R\in C([0,S];H^1)$, frequency localization gives
$\Delta_j\mathsf R\in C([0,S];H^\infty)$, with time derivative
given by \eqref{frame:laws}. Thus on each smooth time interval we
may take the Frobenius inner product of the first equation in
\eqref{field:G} with $\vartheta_j^2 \Gamma_j$.
We integrate by parts using
$\divg u=\divg B=0$ and substitute the second equation to find
\[
 \begin{aligned}
 &\tfrac12\frac{\dif}{\dif t}\|\vartheta_j\Gamma_j\|_2^2
   +\vartheta_j^2\langle\mathcal K_j b,\nabla b_j\rangle\\
 &\quad=\langle\vartheta_j\mathfrak f_j+\vartheta'_j\Gamma_j,\vartheta_j\Gamma_j\rangle
       -\langle\vartheta_j\mathcal K_j b,\vartheta_j\mathfrak h_j\rangle .
 \end{aligned}
\]
To evaluate the magnetic pairing, we use a star for conjugate
transpose and compute at $\rho>0$
\[
 \operatorname{tr}\!\left((\widehat{\mathcal K_j b})^*
                    \widehat{\nabla b_j}\right)
 =\rho^{-2}\sum_{r,l=1}^3\xi_l^2\,|(\widehat b_j)_r|^2
 =|\widehat b_j|^2 .
\]
By Plancherel and the support of $\Delta_j$,
\[
 \langle\mathcal K_j b,\nabla b_j\rangle=\|b_j\|_2^2,\qquad
 \|\mathcal K_j b\|_2\lesssim\lambda_j^{-1}\|b_j\|_2 .
\]
On $[1,S_T]$ with $S_T=\min\{S,2T\}$, integration followed by
Young's inequality and a running supremum on each block gives
\begin{equation}\label{field:test}
\begin{aligned}
 &\lambda_j^k\big(\|\vartheta_j \Gamma_j\|_{L^\infty L^2}
                        +\|\vartheta_j b_j\|_{L^2L^2}\big)\\
 &\quad\lesssim \lambda_j^k\left(\|(\vartheta_j\Gamma_j)(1)\|_2+
       \|\vartheta_j\mathfrak f_j+\vartheta'_j\Gamma_j\|_{L^1L^2}\right)
           +\lambda_j^{k-1}\|\vartheta_j\mathfrak h_j\|_{L^2L^2}.
\end{aligned}
\end{equation}
By \eqref{frame:initial} and the initial field estimate on $[0,1]$,
the summed initial terms at $t=1$ are bounded by
$C_{A_0,\delta}\eps$, independently of $N$. At the endpoint we
use Cauchy--Schwarz and $\sum_j\omega_j(1)^2\lesssim_{A_0,\delta}1$
for the weighted $\ell^1$ sum.

\subsection{Accumulating the estimates over earlier windows}
We collect the block bounds into two quantities, with time norms in
$\mathcal G$ taken over $[1,S_T]$ ($S_T=\min\{S,2T\}$) and pairs
$(\vartheta,\mathfrak s)$ from \eqref{setup:choices}.
The supremum for $\mathcal G$ runs over dyadic $1\le T\le S$,
while $\mathcal P$ also includes $[0,1]$ at scale one.
\[
 \begin{aligned}
 \mathcal G&=\sup_{1\le T\le S}T^{-1/4}\sum_{(\vartheta,\mathfrak s)}
 \Big\|\Big(\lambda_j^k\big(
       \|\vartheta_j\Gamma_j\|_{L^\infty_tL^2}
       +\|\vartheta_jb_j\|_{L^2_tL^2}
              \big)\Big)_{j\ge0}\Big\|_{\ell^{\mathfrak s}},\\
 \mathcal P&=\sup_T T^{-1/4}\|f\|_{\Yn{k}{2}(I_T)} .
 \end{aligned}
\]
With $X_R$ from Proposition~\ref{frame:estimates}, we establish the
following chain. At the endpoint $A_0$ has already been fixed in
the proof of \eqref{tail:moving}, independently of $N$, as in
Proposition~\ref{setup:prop}. Every $C$ is independent of $N$.
The coefficients of $\mathcal G$, $\mathcal P$, $\mathcal M X_R$,
$N^{-2}\mathcal A$ and $N^{-1}\mathcal A$ are also independent of
$A_0$. The constants $C_N$ may depend on both $A_0$ and $N$.
\begin{equation}\label{field:chain}
\begin{aligned}
 X_R&\le C(\mathcal G+B_*+\mathcal B)+C_{A_0,\delta}\eps,\\
 \mathcal G&\le C_N K_*+C\mathcal M X_R+CN^{-2}\mathcal A,\\
 \mathcal P&\le C\mathcal G+C_N K_*+CN^{-1}\mathcal A,\\
 \mathcal A+\mathcal B&\le C_{A_0,\delta}K_*+C\mathcal P.
\end{aligned}
\end{equation}
To verify the first line, we write $\Delta_j\mathsf R=\Gamma_j-\mathcal K_j u$
on positive annuli, while on the bottom block \eqref{frame:bottom} and
the energy bound $\|\nabla u\|_{L^2(I_D;L^2)}\lesssim(B_*+\eps)D^{-1/4}$
yield a time $L^1$ contribution of $C(B_*+\eps)T^{1/4}$ up to $2T$.
The initial window uses \eqref{frame:initial} with the weighted
sum bounded by $C_{A_0,\delta}\eps$.
For the third line, $\mathcal G$ controls the positive magnetic
annuli from time one onward. Since $|I_{\rm init}|=1$, the comparison
following \eqref{setup:Y} and the bound on $E(1)$ in
Section~\ref{sec:start} give
\[
 \|f\|_{\Yn{k}{2}(I_{\rm init})}
 \le \|f\|_{\Yn{k}{\infty}(I_{\rm init})}
 \le C_{A_0,\delta}\eps .
\]
This contribution is covered by $C_N K_*$ since $K_*\ge\eps$.
Since $k\ge3/2$, the square sums
in \eqref{setup:boot} and the suprema in \eqref{setup:size} give
$\mathcal E_{\rm low}\lesssim\mathcal M$ independently of $A_0,N$.
Thus Lemma~\ref{low:lemma} applies with a fixed $C_{\rm low}$.
Using \eqref{low:fixed} with cutoff radius $4N$ controls the
bottom block and all velocity blocks with
$\lambda_j<N$, since the enlarged cutoff is one on their supports.
There are only finitely many such blocks, and the constant may
depend on $N$. For $\lambda_j\ge N$ we gain $N^{-1}$ from $\nabla u$.

For the second line of \eqref{field:chain}, we estimate the right-hand
side of \eqref{field:test} on each earlier window $I_D$ ($D\le T$).
By \eqref{frame:sources}, the contributions of
$\tau^{-1}\mathsf C\mathsf P$ and $\nabla\mathsf V$ are bounded by
$C\eps(1+X_R)D^{1/4}$, while \eqref{field:weight} controls
$\vartheta'_j \Gamma_j$ since $\mathcal K_j$ gains one derivative.
By \eqref{setup:comm} and \eqref{setup:tame} in
Lemma~\ref{setup:blocklemma}, the first two terms of
$\mathfrak f_j$ contribute at order $k$ in $L^1(I_D;L^2)$ at most
\[
 C\sqrt D\left(\mathcal M D^{-1/2}X_RD^{1/4}
   +\|\mathsf R\|_{L^\infty_{t,X}}\mathcal M D^{-1/4}\right)
 \lesssim(\mathcal M X_R+\mathcal M^2)D^{1/4}.
\]
For $\mathfrak h_j$ we write
\[
\begin{aligned}
 {}[D_B,\Delta_j]\mathsf R&=b\cdot\nabla\Delta_j\mathsf R
   -\Delta_j\divg(\mathsf R\otimes b),\\
 {}[\divg(\mathsf R\otimes b)]_{rl}
   &=\sum_{r'=1}^3\partial_{r'}(\mathsf R_{rl}(b)_{r'}).
\end{aligned}
\]
We estimate the first term directly and apply \eqref{setup:tame}
to $\mathsf R\otimes b$ and \eqref{setup:gradprod} to
$\mathsf R\nabla b$. With $\|b\|_{L^\infty_{t,X}}\lesssim\mathcal M D^{-1/2}$
and $\|b\|_{\Yn{k}{\infty}}\lesssim\mathcal M D^{-1/4}$, the first
two terms of $\mathfrak h_j$ satisfy the same bound at order $k-1$
in $L^2(I_D;L^2)$. The last three terms of $\mathfrak f_j$ cost at most
$C\mathcal M^2 D^{1/4}$ at order $k$ in time $L^1$. In the two
magnetic products the interval length is offset by
\[
 D\|b\|_{L^\infty_{t,X}}\|b\|_{\Yn{k}{\infty}}
 \lesssim\mathcal M^2 D^{1/4}.
\]
For the velocity products we use
$\sqrt D\|u\|_{L^2L^\infty}\|u\|_{\Yn{k}{\infty}}$.
The annular operators $\nabla\mathcal K_j$ and
$\mathcal K_j\mathbb P\divg$ have order zero.
For $j\ge0$ we have
$\nabla\mathcal K_j u=\nabla^2(-\Delta)^{-1}u_j$. Since $\lambda_j\ge1$, on $I_D$ we have
\[
 \begin{aligned}
 &\lambda_j^{k-1}\|\vartheta_j b\cdot\nabla\mathcal K_j u\|_{L^2_tL^2}\\
 &\qquad\lesssim\|b\|_{L^\infty_{t,X}}\lambda_j^{k-1}
                    \|\vartheta_j u_j\|_{L^2_tL^2}\\
 &\qquad\lesssim\mathcal M D^{-1/2}\lambda_j^{k-2}
                    \|\vartheta_j\nabla u_j\|_{L^2_tL^2}.
 \end{aligned}
\]
Taking the sums in \eqref{setup:Y} over $j\ge0$ and using
$\lambda_j^{k-2}\le\lambda_j^k$ gives
$C\mathcal M\mathcal A D^{-3/4}\lesssim\mathcal M^2D^{-3/4}$
directly from \eqref{setup:boot}.
Finally, on $I_D$,
\[
 \lambda_j^{k-1}\|\vartheta_j\partial_3\mathcal K_j u\|_{L^2_tL^2}
 \lesssim \lambda_j^{k-2}\|\vartheta_j\nabla u_j\|_{L^2_tL^2}.
\]
On the finitely many positive annuli with $\lambda_j<N$,
\eqref{main:energy} from time zero bounds the sum by $C_N\eps$.
For $\lambda_j\ge N$, we use $\lambda_j^{k-2}\le N^{-2}\lambda_j^k$
to bound the sum by $CN^{-2}\mathcal A D^{-1/4}$. Summing with
$\sum_{D\le T}(D/T)^{1/4}\lesssim1$ yields the second inequality
in \eqref{field:chain}.

\subsection{Choosing an initial time separately for each block}
For $T\ge2$, the preceding window $I_{T/2}$ is complete whenever $I_T$
is reached. For each $j$ and each row in \eqref{setup:choices}, we
select $s_j\in I_{T/2}$ such that
\[
 \|(\vartheta_j f_j)(s_j)\|_2
 \le (2/T)^{1/2}\|\vartheta_j f_j\|_{L^2(I_{T/2};L^2)} .
\]
After summing at order $k$, the right side is bounded by
$C\mathcal P T^{-1/4}$. For $T=1$ we start at $s_j=1$ and use the
initial bound $C_{A_0,\delta}\eps$ directly. For each row and block,
write $\|\cdot\|_{p,2}$ for the $L^p([s_j,S_T];L^2)$ norm.
Testing the weighted equations against $(\vartheta_j u_j,\vartheta_j b_j)$
cancels the linear coupling and the transport of $b_j$ by $u$.
Pairing the stress with $\vartheta_j\nabla u_j$, taking a running
supremum and using Young's inequality give
\[
 \begin{aligned}
 &\|\vartheta_j f_j\|_{\infty,2}+\|\vartheta_j\nabla u_j\|_{2,2}\\
 &\quad\lesssim \|(\vartheta_j f_j)(s_j)\|_2
       +\|\vartheta_j\Delta_j Q\|_{2,2}+\|\vartheta'_j f_j\|_{1,2}\\
 &\qquad+\|\vartheta_j([u\cdot\nabla,\Delta_j]b+
                         \Delta_j(b\cdot\nabla u))\|_{1,2}.
 \end{aligned}
\]
Before summing at order $k$, enlarge the source intervals to
$[\max\{1,T/2\},S_T]$. This interval lies in the union of at most
two windows of scale $D\simeq T$. On each, \eqref{setup:tame}
bounds the stress norm at order $k$ by
$C\mathcal M^2(\sqrt D+1)D^{-3/4}$, using
$\|b\|_{L^\infty_tL^\infty}$ and $\|u\|_{L^2_tL^\infty}$ for the
respective factors. By \eqref{setup:comm} and \eqref{setup:tame}
the last line costs at most $C\mathcal M^2\sqrt D\,D^{-3/4}$.
We use \eqref{field:weight} for $\vartheta'_j f_j$ and multiply
by $T^{1/4}$. The initial window
$I_{\rm init}$ contributes at most $C_{A_0,\delta}\eps$, proving the
last line of \eqref{field:chain}.

First, $B_*+\mathcal B+\eps\lesssim\mathcal M$ and the first two
lines of \eqref{field:chain} give
\[
 \mathcal G\le C_N K_*+C\mathcal M\mathcal G+CN^{-2}\mathcal A.
\]
Second, the last two lines imply
\[
 \mathcal A+\mathcal B+\mathcal P
 \le C_N K_*+C\mathcal G+CN^{-1}\mathcal A.
\]
Substitution gives a coefficient $C(N^{-1}+N^{-2})$ on $\mathcal A$
and $C\mathcal M$ on $\mathcal G$ in the bound for the sum of all
four quantities. We choose $N$ sufficiently large and then the
bootstrap threshold sufficiently small to absorb both terms. Thus,
with the parameters fixed,
\begin{equation}\label{field:done}
 \mathcal G+\mathcal A+\mathcal B+\mathcal P\lesssim K_* ,
\end{equation}
while the remaining improvement of $X_R$ will follow once
\eqref{low:out} is applied.

\section{Projected directional derivatives}\label{sec:dir}

The vertical derivative $\partial_3$ fails to commute with $D_t$,
whereas the induction equation gives $[D_t,D_B]=0$.
Projecting $D_B$ onto solenoidal fields gives $L=\mathbb P D_B$,
whose commutator with the projected transport operator $\mathcal T$
reduces to the lower-order terms $\mathcal C$ in \eqref{dir:ident}.
The second derivative $W=L^2 f$ requires product estimates down to
order $k-2$, which can be as low as $-1/2$.
We treat both directional orders in the same norms and use a
$\tau^3$ weight in Section~\ref{sec:damping} to recover their decay outside the weakly damped
frequencies.

\subsection{A product estimate including negative orders}
Both directional equations rely on a unified set of product bounds on
$I_T$ ($T\ge1$). We first work with the single order $k-1$ and later,
after proving \eqref{main:top}, include $M-1$ whenever $M>k$. More
precisely, the index set $\mathfrak I$ and associated time weights are
\[
 \begin{aligned}
 &\mathfrak I=\{k-1\},\qquad \mathfrak e(k-1)=h^{1/2},\\
 &\mathfrak I=\{k-1,M-1\},\qquad \mathfrak e(k-1)=h^{1/2},\quad
                  \mathfrak e(M-1)=1\qquad(M>k),
 \end{aligned}
\]
where only the first choice applies when $M=k$. On each window we
define, for $1\le p\le\infty$,
\begin{align*}
 Z_d^p(\mathsf w)&=\sum_{q\in\mathfrak I}\mathfrak e(q)^{-1}\|\mathsf w\|_{\Yn{q+d}{p}},\\
 X_d^p(\mathsf g)&= Z_d^p(\mathsf g)+h^{-1}Z_{d-1}^p(\partial_3 \mathsf g)
       +\mathbf1_{\{d=1\}}h^{-1}\|\mathsf g\|_{L^p_tL^\infty}.
\end{align*}

\begin{lemma}\label{dir:product-lemma}
For either admissible choice of $\mathfrak I$, the following bounds
hold uniformly in $A_0,N$ on $I_T$, $T\ge1$, and also on $[0,1]$
with $h=1$ and the square sums alone.
If $(d,e)\in\{(1,0),(0,0),(1,-1)\}$ and
$1/p=1/p_1+1/p_2$ with $p,p_1,p_2\in[1,\infty]$, then
\begin{equation}\label{dir:product}
 Z_{d+e-1}^p(\mathsf g\,\mathsf w)\lesssim h X_d^{p_1}(\mathsf g)Z_e^{p_2}(\mathsf w).
\end{equation}
Set $\zeta_i=\min_{q\in\mathfrak I}\mathfrak e(q)\lambda_i^{-q}$.
Under the normalization $X_d^{p_1}(\mathsf g)=Z_e^{p_2}(\mathsf w)=1$,
for each active pair $(\vartheta,\mathfrak s)$ in \eqref{setup:choices}
(with only $(1,2)$ active on $[0,1]$ in this lemma), there are
nonnegative sequences $\alpha,\beta$ such that
\begin{equation}\label{dir:slices}
\begin{aligned}
 \|\vartheta_i \mathsf g_i\|_{L^{p_1}_t L_x^\infty L_h^2}
   &\lesssim h^{1/2}\lambda_i^{1/2-d}\zeta_i\alpha_i,\\
 \|\vartheta_i \mathsf w_i\|_{L^{p_2}_t L^2}
   &\lesssim\lambda_i^{-e} \zeta_i\beta_i ,
 \qquad\|\alpha\|_{\ell^{\mathfrak s}}+\|\beta\|_{\ell^{\mathfrak s}}\lesssim1 .
\end{aligned}
\end{equation}
For the transport commutator, if $\divg u=0$ and $e\in\{0,-1\}$, then
\begin{equation}\label{dir:comm}
 Z_e^2\big(([\Delta_j,u\cdot\nabla]\mathsf w)_j\big)
 \lesssim h X_1^2(\nabla u) Z_e^\infty(\mathsf w).
\end{equation}
\end{lemma}

\begin{proof}
Since $\mathfrak I$ has at most two elements, $Z_d^p$ is equivalent
to the block norm in \eqref{setup:Y} with factor $\lambda_i^d/\zeta_i$.
Under the stated normalization, interpolation in $x$ at fixed $t$ gives
\[
 \|\vartheta_i\mathsf g_i\|_{L_x^\infty L_h^2}
 \lesssim\|\vartheta_i\mathsf g_i\|_2^{1/2}
          \|\vartheta_i\partial_3\mathsf g_i\|_2^{1/2}.
\]
H\"older's inequality in time and Cauchy--Schwarz on the block
sequences give \eqref{dir:slices}. Indeed, the two $L^{p_1}_tL^2$
norms have respective factors $\lambda_i^{-d}\zeta_i$ and
$h\lambda_i^{1-d}\zeta_i$, and the geometric mean of the two
normalized sequences is bounded in $\ell^{\mathfrak s}$.

Since $k\ge3/2$, we have $\zeta_l\le h^{1/2}\lambda_l^{-1/2}$.
By horizontal Bernstein and the unweighted square sum, the low pass
of $\mathsf w$ costs at most
$Ch^{1/2}\sum_{l<i}\lambda_l^{1/2-e}\lesssim h^{1/2}\lambda_i^{1/2-e}$
in $L^{p_2}_t L_x^2L_h^\infty$, since $1/2-e>0$.
The low pass of $\mathsf g$ costs $Ch\lambda_i$ in $L^{p_1}_tL^\infty$
for $d=0$ by \eqref{dir:slices} and horizontal Bernstein, and $Ch$ for
$d=1$ by the supremum term in $X_1^{p_1}$. Thus separated frequencies
satisfy \eqref{dir:product} with the weight on the higher input.

Write $\widetilde{\mathsf w}_i$ for the sum of the blocks
$\mathsf w_l$ with $l\ge-1$ and $|l-i|\le C$ for a fixed overlap
constant. For comparable inputs at scale $\lambda_i$ and output $j\le i+C$, the
output kernel maps $L_x^2L_h^1$ to $L^2$ with norm $O(\lambda_j)$
(obtained by integrating its horizontal $L^2$ norm in $x$).
Taking a minimizing order for $\zeta_j$ gives, for $j\le i+C$,
\[
 \frac{\zeta_i}{\zeta_j}\lesssim
      \left(\frac{\lambda_j}{\lambda_i}\right)^{k-1},
 \qquad h^{-1/2}\lambda_i^{1/2}\zeta_i\le1 .
\]
We place the chosen weight on $\mathsf g_i$ and use the unweighted
square sum for $\widetilde{\mathsf w}_i$. Since
$\vartheta_j/\vartheta_i\lesssim2^{\delta(i-j)}$, the interaction
kernel after normalization by the right side of \eqref{dir:product}
is bounded by
\[
 C 2^{\delta(i-j)}
 \left(\frac{\lambda_j}{\lambda_i}\right)^{d+e}
 \frac{\zeta_i}{\zeta_j}\,
 h^{-1/2}\lambda_i^{1/2}\zeta_i
 \lesssim 2^{-(k-1+d+e-\delta)(i-j)} .
\]
Since $k\ge3/2$ and $d+e\ge0$ for all three pairs $(d,e)$, the
exponent satisfies $k-1+d+e-\delta\ge1/2-\delta>0$, so discrete
convolution proves \eqref{dir:product} even when $k-2<0$.

We now prove \eqref{dir:comm}.
Keep the entire low pass of $u$ inside the commutator, including
the bottom block even for bounded $j$. The first kernel moment
cancels the derivative on the input, leaving a factor bounded by
$C\|\nabla u\|_\infty$, and
$\|\nabla u\|_{L^2_tL^\infty}\le h X_1^2(\nabla u)$.
For
high velocity and low differentiated $\mathsf w$, normalize
$X_1^2(\nabla u)=Z_e^\infty(\mathsf w)=1$. For $i\ge0$, apply
\eqref{dir:slices} and horizontal Bernstein to $\nabla u_i$,
then invert one derivative on the annulus at cost $C\lambda_i^{-1}$.
Together with the low-frequency sum this gives
\[
 \|\vartheta_i u_i\|_{L^2_t L^\infty}
       \lesssim h^{1/2}\lambda_i^{-1/2}\zeta_i\alpha_i,\qquad
 \|\nabla \mathsf w_{<i}\|_{L^\infty_t L^2}
       \lesssim h^{1/2}\lambda_i^{1/2-e}.
\]
For comparable inputs, $\divg u_i=0$ allows us to write
$u_i\cdot\nabla\widetilde{\mathsf w}_i$ in divergence form,
placing $\lambda_j$ on the output. Combining
$\|u_i\|_{L^2_t L^\infty}\lesssim h\lambda_i^{-1}$ with the weight on
$\widetilde{\mathsf w}_i$ yields the summable kernel
$2^{-(k+e-\delta)(i-j)}$, while the subtracted term sums
$\lambda_j/\lambda_i$ over $i\ge j-C$ ($i\ge0$). This establishes
\eqref{dir:comm}.
\end{proof}

\subsection{Identities with the projections retained}
Let $\mathcal T=\partial_t+\mathbb P(u\cdot\nabla)$ and define the
operator on solenoidal pairs by
\[
 \mathcal L(v,g)=(\mathcal T v-\Delta v-Lg,\ \mathcal T g-Lv),
\]
so that $\mathcal L f=0$. For divergence-free $v,g$ we have
\[
 \divg(v\cdot\nabla g)
 =\sum_{i,r=1}^3(\partial_i(v)_r)(\partial_r(g)_i)
 =\divg(g\cdot\nabla v).
\]
We denote their common gradient part by
\[
 \mathscr H_v(g)=\mathbb Q(v\cdot\nabla g)=\mathbb Q(g\cdot\nabla v),
\]
acting componentwise on pairs. Commuting the unprojected derivatives
via \eqref{setup:frozen} before applying $\mathbb P$ gives
\begin{equation}\label{dir:ident}
\begin{aligned}
 \big[\mathcal T,L\big]g
 &=\mathbb P\{D_B\mathscr H_u(g)-D_t\mathscr H_b(g)\}\\
 &=\mathbb P\{(\nabla u)^{\mathsf T}\mathscr H_b(g)
           -(\nabla b)^{\mathsf T}\mathscr H_u(g)\}=:\mathcal Cg,\\
 \big[L,\Delta\big]v&=\mathbb P\divg\mathsf S(b,v),\\
 \mathsf S(b,v)_{l i}&=
 -\sum_{r=1}^3\big(\partial_i(b)_r+\partial_r(b)_i\big)
                         \partial_r(v)_l .
\end{aligned}
\end{equation}
Here the second equality uses
$v\cdot\nabla\nabla q=\nabla(v\cdot\nabla q)-(\nabla v)^{\mathsf T}\nabla q$
and the fact that time derivatives of gradients are annihilated by
$\mathbb P$, while $\divg b=0$ yields
\[
 (\divg\mathsf S(b,v))_l
 =-\sum_{r=1}^3\left(\Delta(b)_r\,\partial_r(v)_l
         +2\sum_{i=1}^3\partial_i(b)_r\,\partial_i\partial_r(v)_l\right).
\]
The symmetrized stress in \eqref{dir:ident} moves the outer derivative
onto the velocity test function, so the stress estimate requires only
$\nabla b$ and avoids estimating $\nabla^2 b$.
Applying $L$ once and twice to $\mathcal L f=0$ therefore gives
\begin{equation}\label{dir:eq}
\begin{aligned}
 \mathcal L F&=\mathcal Cf+(\mathbb P\divg \mathsf S(b,u),0),\\
 \mathcal L W&=\mathcal CF+L\mathcal Cf+(\mathbb P\divg \mathsf S_2,0),\\
 \mathsf S_2&=\mathsf S(b,Lu)+\partial_3 \mathsf S(b,u)
      +(\mathbb P\divg \mathsf S(b,u))\otimes b ,
\end{aligned}
\end{equation}
where the last tensor retains the inner Leray projection by the
product rule and $\divg b=0$.

\subsection{Damping on each block}\label{sec:damping}
Let $\mathbf y=(v,g)$ denote either $F$ or $W$, solving
$\mathcal L\mathbf y=\mathcal S_{\rm rem}+(\mathbb P\divg\mathsf S_*,0)$.
By \eqref{dir:eq},
\[
 (\mathcal S_{\rm rem},\mathsf S_*)=
 \begin{cases}
    (\mathcal Cf,\mathsf S(b,u)), &\mathbf y=F,\\
    (\mathcal CF+L\mathcal Cf,\mathsf S_2), &\mathbf y=W .
 \end{cases}
\]
For each weight $\vartheta_j$ in \eqref{setup:choices}, we use
the skew-adjoint operator $\mathcal J=(1-\Delta)^{-1}\partial_3$
and the same small constant $\varkappa>0$ as in
Section~\ref{tail:section} to define
\[
\begin{aligned}
 E_j^{\mathbf y}&=\vartheta_j^2\big(\|(v_j,g_j)\|_2^2
                   -2\varkappa\langle v_j,\mathcal J g_j\rangle\big),\\
 (D_j^{\mathbf y})^2&=\vartheta_j^2\big(\|\nabla v_j\|_2^2+
                            \|\partial_3g_j\|_{H^{-1}}^2\big).
\end{aligned}
\]
The linear spatial terms in $\frac{\dif}{\dif t}E_j^{\mathbf y}$ equal
\[
 \begin{aligned}
 \vartheta_j^2\Big(&-2\|\nabla v_j\|_2^2
       +2\varkappa\langle\nabla v_j,\nabla\mathcal J g_j\rangle\\
       &-2\varkappa\|\partial_3g_j\|_{H^{-1}}^2
       +2\varkappa\|\partial_3 v_j\|_{H^{-1}}^2\Big),
 \end{aligned}
\]
which is bounded above by $-c(D_j^{\mathbf y})^2$ since
$\|\nabla\mathcal J g_j\|_2\le\|\partial_3g_j\|_{H^{-1}}$.
Since $\divg v_j=\divg g_j=\divg(\mathcal J v_j)=\divg(\mathcal J g_j)=0$,
the outer Leray projections drop out of the pairings.
Writing the
nonlinearities in divergence form for the velocity and cross tests,
and canceling the advection of $g_j$ by $u$ in the magnetic test, we
obtain
\begin{equation}\label{dir:block}
 \frac{\dif}{\dif t}E_j^{\mathbf y}+c(D_j^{\mathbf y})^2
       \lesssim \mathfrak r_{2,j} D_j^{\mathbf y}
               +\mathfrak r_{1,j}\sqrt{E_j^{\mathbf y}},
\end{equation}
where $f\otimes\mathbf y$ denotes the four tensors
$u\otimes v,u\otimes g,b\otimes v,b\otimes g$, $\mathbf y\otimes f$
their transposes, and
\[
\begin{aligned}
 \mathfrak r_{2,j}
 &=\vartheta_j\|\Delta_j(\mathsf S_*,f\otimes\mathbf y,
                          \mathbf y\otimes f)\|_2,\\
 \mathfrak r_{1,j}
 &=\vartheta_j\|\Delta_j(\mathcal S_{\rm rem},b\cdot\nabla v)\|_2
   +\vartheta_j\|[\Delta_j,u\cdot\nabla]g\|_2
   +|\vartheta'_j|\|\mathbf y_j\|_2 .
\end{aligned}
\]

We use $\tau^3$ as the energy weight since $3/2$ exceeds the largest
decay exponent $5/4$ needed for the square root of the energy.
To supply the term $3\tau^{-1}E_j^{\mathbf y}$, introduce the
time-dependent Fourier projections
\[
 \Pi_u=\mathbf1_{\{|\xi|^2\le\Lambda/\tau\}}(D),\qquad
 \Pi_b=\mathbf1_{\{z^2/\langle\xi\rangle^2\le\Lambda/\tau\}}(D).
\]
At each fixed time, Plancherel gives orthogonal decompositions for
$\Pi_u$ and $\Pi_b$ on their respective components. On each
complement the corresponding squared dissipation multiplier is at
least $\Lambda/\tau$. Thus $E_j^{\mathbf y}\simeq
\vartheta_j^2\|(v_j,g_j)\|_2^2$ gives, for sufficiently large $\Lambda$,
\[
 \tfrac c2(D_j^{\mathbf y})^2\ge
 \frac{3}{\tau} E_j^{\mathbf y}
 -\frac{C_\Lambda}{\tau}\|\vartheta_j(\Pi_uv_j,\Pi_bg_j)\|_2^2 .
\]

\begin{lemma}\label{dir:damping-lemma}
Fix an active pair $(\vartheta,\mathfrak s)$ in \eqref{setup:choices},
an order $\alpha\in\R$ and $K_{\rm in}\ge0$. For a pair $\mathbf y$
satisfying \eqref{dir:block}, suppose that the weighted
$\ell^{\mathfrak s}$ norms (with factors $\lambda_j^\alpha$) of
\[
 \|\vartheta_j(\Pi_uv_j,\Pi_bg_j)\|_{L^\infty_tL^2},
 \qquad \|\mathfrak r_{2,j}\|_{L^2_t}+\|\mathfrak r_{1,j}\|_{L^1_t}
\]
on each dyadic window $I_T$ with $T\ge1$ are bounded by $C_\Lambda K_{\rm in} T^{-\nu_{\rm dec}}$ for some
$0<\nu_{\rm dec}<3/2$, and that the corresponding norm of
$\big(\sqrt{E_j^{\mathbf y}(1)}\big)_j$ is at most $K_{\rm in}$. Then
the same weighted $\ell^{\mathfrak s}$ norm of
\begin{equation}\label{dir:gain}
 \|\sqrt{E_j^{\mathbf y}}\|_{L^\infty(I_T)}+\|D_j^{\mathbf y}\|_{L^2(I_T)}
\end{equation}
is bounded by $C_\Lambda K_{\rm in} T^{-\nu_{\rm dec}}$.
The output constant $C_\Lambda$ may be larger than the one in the
hypotheses. It may depend on that constant, $\nu_{\rm dec}$ and the
energy constants in \eqref{dir:block}, and is independent of $A_0,N,S$.
\end{lemma}

\begin{proof}
We use Young's inequality on the $\mathfrak r_{2,j}$ term at the cost of
$\tfrac c4(D_j^{\mathbf y})^2+C\mathfrak r_{2,j}^2$.
The splitting above supplies the term $3\tau^{-1}E_j^{\mathbf y}$
needed to differentiate the weight $\tau^3$. Thus
\[
 \begin{aligned}
 &\frac{\dif}{\dif t}\big(\tau^3 E_j^{\mathbf y}\big)
       +\tfrac c4\tau^3(D_j^{\mathbf y})^2\\
 &\quad\le C_\Lambda\tau^2\|\vartheta_j(\Pi_u v_j,\Pi_b g_j)\|_2^2
       +C\tau^3\big(\mathfrak r_{2,j}^2
                    +\mathfrak r_{1,j}\sqrt{E_j^{\mathbf y}}\big).
 \end{aligned}
\]
On $[1,S_T]$, where $S_T=\min\{S,2T\}$, the last term contributes at most
\[
 C\sup_{1\le t\le S_T}\tau^{3/2}\sqrt{E_j^{\mathbf y}(t)}
       \int_1^{S_T}\tau^{3/2}\mathfrak r_{1,j}\dd t .
\]
After absorbing half the squared supremum, we use
$\int_{I_D}\tau^2\dd t\lesssim D^3$ on each window, take square
roots and apply $(\sum_D a_D^2)^{1/2}\le\sum_D a_D$ to the
nonnegative contributions from dyadic windows. The bound for the sum of the
weighted energy and dissipation norms is $C\sqrt{E_j^{\mathbf y}(1)}$ plus
\[
 \begin{aligned}
 C_\Lambda\sum_{1\le D\le T}D^{3/2}\Big(&
       \|\vartheta_j(\Pi_uv_j,\Pi_bg_j)\|_{L^\infty(I_D;L^2)}\\
       &+\|\mathfrak r_{2,j}\|_{L^2(I_D)}
       +\|\mathfrak r_{1,j}\|_{L^1(I_D)}\Big).
 \end{aligned}
\]
Applying the block norm, dividing by $T^{3/2}$, and summing the
geometric series $(D/T)^{3/2-\nu_{\rm dec}}$ (first for finite sums and then by
monotone convergence) prove the claim for both values of $\mathfrak s$.
\end{proof}

\subsection{The first direction at the decay order}\label{sec:first}
Taking $\mathfrak I=\{k-1\}$, the bootstrap assumptions and
\eqref{setup:tame} give
\[
 X_1^\infty(f)+X_1^2(\nabla u)+X_0^\infty(\nabla b)\lesssim\mathcal M,
 \qquad Z_0^\infty(F)+Z_0^2(\nabla(Lu))\lesssim\mathcal M h,
\]
whence \eqref{dir:product} of Lemma~\ref{dir:product-lemma} yields
\begin{equation}\label{dir:firstsource}
 Z_0^2(\mathsf S(b,u))+Z_0^\infty(F-\partial_3 f)
       +Z_0^\infty(\mathscr H_b(f))\lesssim\mathcal M^2 h .
\end{equation}
We also establish
\begin{equation}\label{dir:Gu}
 X_1^2(\mathscr H_u(f))\lesssim\mathcal M^2 h .
\end{equation}
For $g=u,b$, the representation $\mathscr H_u(g)=\mathbb Q(g\cdot\nabla u)$
and \eqref{setup:tame} give $Z_1^2(\mathscr H_u(f))\lesssim\mathcal M^2 h$.
Differentiating in $x$ and applying \eqref{dir:product} with
$\nabla u$ as the $X_1$ multiplier when $\partial_3$ hits $g$, and
with $g$ as the $X_1$ multiplier when $\partial_3$ hits $\nabla u$,
we obtain $Z_0^2(\partial_3\mathscr H_u(f))\lesssim\mathcal M^2 h^2$.
For the spatial supremum, horizontal Bernstein and one-dimensional
interpolation on each block yield
\begin{equation}\label{dir:interp}
 \|g_j\|_\infty\lesssim\lambda_j\|g_j\|_2^{1/2}
                                     \|\partial_3g_j\|_2^{1/2}.
\end{equation}
When $k>3/2$, the factor $\lambda_j^{3/2-k}$ is summable. At the
endpoint $k=3/2$, the weighted $\ell^1$ row controls blocks with
$j\le J(t)$ (where $\omega_j=1$). For each integer $T\le s<2T$ with $s\le S$ we work on
$I_T\cap[s,s+1]$. The product estimate in $C^\gamma$ and the two
bounds in \eqref{tail:unit} give
\[
 \|g\cdot\nabla u\|_{L^2_t C^\gamma}\lesssim K_*^2 e^{2C_{\rm H}s}.
\]
The kernel of $\Delta_j\mathbb Q$ has zero mean for $j\ge0$.
Since $J(t)\ge J(s)$ on this interval, \eqref{tail:holder-product}
gives
\[
 \begin{aligned}
 &\sum_{j\ge0}\|\mathbf1_{\{j>J(t)\}}\Delta_j\mathbb Q(g\cdot\nabla u)
                         \|_{L^2_tL^\infty}\\
 &\qquad\lesssim K_*^2 e^{2C_{\rm H}s}
       \sum_{j>J(s)}2^{-j\gamma}\lesssim K_*^2e^{-s}.
 \end{aligned}
\]
Since $K_*=\eps+\mathcal M^2\lesssim\mathcal M$, summing over $s$
costs at most $CK_*^2e^{-T}\lesssim\mathcal M^2h^2$, proving
\eqref{dir:Gu}.

In the formula for $\mathcal C$ in \eqref{dir:ident}, combining
\eqref{dir:product} with \eqref{dir:firstsource} and \eqref{dir:Gu} yields
$Z_0^2(\mathcal Cf)\lesssim\mathcal M^3 h^2$. Moreover, the tensors
$f\otimes F$ cost $C\mathcal M^2 h^2$ in $Z_0^\infty$, while
$b\cdot\nabla(Lu)$ and the transport commutator cost $C\mathcal M^2 h^2$
in $Z_0^2$ by \eqref{dir:product} and \eqref{dir:comm}. Converting
from $L^\infty_t$ to $L^2_t$ or from $L^2_t$ to $L^1_t$ costs $h^{-1}$,
so all sources in \eqref{dir:block} (including \eqref{field:weight})
contribute at most $C(A_0,\delta)K_* h\mathfrak e(k-1)$ at order $k-1$.
On the support of $\Pi_u$ we have $|z|\le|\xi|\le\sqrt{\Lambda/\tau}$,
and on that of $\Pi_b$ we have $|z|\le\sqrt{\Lambda/\tau}\langle\xi\rangle$.
Hence $\lambda_j^{k-1}|z|\lesssim_\Lambda h\lambda_j^k$ in either
part of block $j$, including the bottom ball. By \eqref{field:done}
and \eqref{dir:firstsource} the projected blocks of $F$ at order
$k-1$ cost at most $C(\Lambda,A_0,\delta,N)K_*h^{3/2}$.
The initial norm at $t=1$ is $O_{A_0,\delta}(\eps)$ by
Section~\ref{sec:start} and \eqref{setup:Y}.
We can therefore apply Lemma~\ref{dir:damping-lemma} with
$\nu_{\rm dec}=3/4$ and $K_{\rm in}=C(A_0,\delta,N)K_*$
for a sufficiently large constant.
This gives \eqref{dir:gain} at this rate for $F$ and $\nabla(Lu)$.
Finally, recovering the physical vertical derivatives via
\[
 \partial_3 f=F-\mathbb P(b\cdot\nabla f),\qquad
 \partial_3\nabla u=\nabla(Lu)-\nabla\mathbb P(b\cdot\nabla u),
\]
where \eqref{setup:tame} of Lemma~\ref{setup:blocklemma} gives
$\|b\cdot\nabla u\|_{\Yn{k}{2}}\lesssim\mathcal M^2 h^{3/2}$,
completes the proof of $\mathcal D\lesssim K_*$.

\section{Bootstrap closure, top-order regularity, and sharpened velocity decay}\label{sec:close}

\subsection{Supremum bounds for the fields and the transported matrix}

\begin{proof}[Completion of the proof of Proposition~\ref{setup:prop}]
Applying \eqref{dir:interp} to $f$ and $\nabla u$ with the improved
bounds at orders $k$ and $k-1$ from \eqref{field:done} and
Section~\ref{sec:first} yields the frequency factor
$\lambda_j^{3/2-k}$ and time factor $T^{-1/2}$. The frequency factor is summable for $k>3/2$.
At $k=3/2$, for
$\nabla u$ we use $\mathbf1_{\{j\le J(t)\}}\le\omega_j(t)$ and
Cauchy--Schwarz in time after squaring \eqref{dir:interp}, obtaining
\[
 \|\mathbf1_{\{j\le J(t)\}}\nabla u_j\|_{L^2_tL^\infty}
 \lesssim \lambda_j
 \|\omega_j\nabla u_j\|_{L^2_tL^2}^{1/2}
 \|\omega_j\partial_3\nabla u_j\|_{L^2_tL^2}^{1/2}.
\]
For $f$ we take time suprema instead. In both cases Cauchy--Schwarz
in $j$ combines the two weighted $\ell^1$ bounds.
For $j>J(t)$, on each truncated unit
interval starting at $s\ge1$, \eqref{tail:unit} and
\eqref{tail:holder-product} bound the sum by
$CK_* e^{C_{\rm H}s}2^{-\gamma J(s)}\le CK_*e^{-s}$.
Thus, for every $T\ge1$,
\[
 \|f\|_{L^\infty(I_T;L^\infty)}
 +\|\nabla u\|_{L^2(I_T;L^\infty)}
 \lesssim K_* T^{-1/2}.
\]
As $k>1$ and $k-1>0$, the improved bounds for $\mathcal B$ and
$\mathcal D$ control $\nabla b$ and $\partial_3\nabla u$ in the two
spatial $L^2$ terms of \eqref{low:inputs}. On $[0,1]$ we use
Section~\ref{sec:start} and, for $k=3/2$, \eqref{tail:initial}.
Thus $\mathcal E_{\rm low}\lesssim K_*$, and \eqref{low:out} and
\eqref{field:chain} give, with the notation of
Section~\ref{setup:lowquant},
\[
 B_*+Z_b+Z_u+U_{\rm all}+U_{\rm vert}+U_\infty\lesssim K_*,
 \qquad X_R\lesssim K_* .
\]

From the magnetic derivative identity in \eqref{frame:laws} we have
\begin{equation}\label{close:vertical}
 \partial_3\mathsf R=\mathsf P\nabla b-\nabla\mathsf V
                             -b\cdot\nabla\mathsf R.
\end{equation}
We have \eqref{frame:initial} on $[0,1]$. On $I_T$ for $T\ge1$,
combining \eqref{frame:sources} and \eqref{setup:gradprod} with
$\mathsf P=I-\mathsf R$ gives
\[
 \|\mathsf R\|_{\Yn{k}{\infty}}\lesssim K_*T^{1/4},\qquad
 \|\partial_3\mathsf R\|_{\Yn{k-1}{\infty}}\lesssim K_*T^{-1/4},
\]
because the nonlinear products in \eqref{close:vertical} are bounded by
\[
 C\left(\|\mathsf R\|_{L^\infty_{t,X}}\|b\|_{\Yn{k}{\infty}}
 +\|b\|_{L^\infty_{t,X}}\|\mathsf R\|_{\Yn{k}{\infty}}\right).
\]
The two powers of $T$ cancel in \eqref{dir:interp}. At $k=3/2$,
the contribution from $j>J(t)$ is bounded by
$C2^{-\gamma J(t)}[\mathsf R(t)]_{C^\gamma}\lesssim K_*e^{-t}$
by \eqref{tail:rough} and \eqref{tail:holder-product}. This gives
the required supremum bound for $\mathsf R$ in \eqref{setup:size}.
The comparison for $A$ in \eqref{frame:angular} then yields
\begin{equation}\label{close:geom}
 \sup_{t\le S}\big(\|\mathsf R(t)\|_\infty+\|A(t)-I\|_\infty\big)
 \lesssim K_* .
\end{equation}
Following the parameter order of Proposition~\ref{setup:prop},
we have fixed the geometric smallness bound and $N$, with the
aperture, tail constants and $A_0$ chosen as specified there in
the endpoint case. The estimates give
$\mathcal M+X_R\le C(\eps+\mathcal M^2)$ with $C$ independent of
$S$ and of the smooth approximation. We choose $c_0$ small enough
that $Cc_0\le1/2$. On the bootstrap interval the quadratic term is
then absorbed. Taking $\eps$ sufficiently small gives
$\mathcal M+X_R\le 2C\eps$ and $\mathcal M\le c_0/2$.
Continuity from the initial window extends the bound throughout
the interval of smooth existence.
\end{proof}

\subsection{The uniform estimate above the decay order}\label{sec:top}

When $M=k$, \eqref{main:top} follows from \eqref{field:done} by
summing $\sum_T T^{-1/2}$. Suppose now that $M>k$. Then $k>3/2$,
so only the pair $(1,2)$ in \eqref{setup:choices} is active. Set
\[
 E_M=\|f\|_{L^\infty(0,S;H^M)}+\|\nabla u\|_{L^2(0,S;H^M)}.
\]
Fixing $0<\beta<\min\{k-3/2,M-k,1\}$ and summing \eqref{dir:interp}
with the extra factor $\lambda_j^\beta$ on $I_T$ yield
\begin{equation}\label{top:holder}
 \|b\|_{L^\infty C^\beta}+\|\nabla u\|_{L^2 C^\beta}\lesssim \eps h ,
\end{equation}
which also holds on $[0,1]$ ($h=1$) by Sobolev embedding.

Cauchy--Schwarz on each window yields only
$\int_0^t\|\nabla u(s)\|_\infty\dd s\lesssim\eps\log(2+t)$,
which would permit polynomial growth of the highest energy.
A symmetric matrix weight cancels both gradient terms paired with
the undamped magnetic block and leaves the corresponding terms
paired with the viscously controlled velocity block.
Taking $\chi\equiv1$ in \eqref{tail:frozen}, we set
\[
 b_j^A=\mathcal Q_j b,\qquad u_j^A=\mathcal Q_j u,\qquad
 \mathsf M=A^{\mathsf T}A,
\]
where $u_j^A$ retains the free heat evolution. By \eqref{close:geom},
$\|\mathsf M-I\|_\infty\lesssim\eps$, and \eqref{frame:angular}
implies
\[
 \begin{aligned}
 D_t\mathsf M&=-(\nabla u)^{\mathsf T}\mathsf M-\mathsf M\nabla u,\\
 D_B\mathsf M&=-(\nabla b)^{\mathsf T}\mathsf M-\mathsf M\nabla b .
 \end{aligned}
\]
With the real $L^2$ pairing, we define
\[
 \mathcal E_j^{\rm met}=\tfrac12\big(
       \langle\mathsf M b_j^A,b_j^A\rangle
      +\langle\mathsf M u_j^A,u_j^A\rangle\big).
\]
Testing \eqref{tail:system} against $(\mathsf M b_j^A,\mathsf M u_j^A)$
leaves $T_{b,j}$ unchanged and modifies the velocity remainder. We obtain
\begin{equation}\label{top:metric}
 \begin{aligned}
 \frac{\dif}{\dif t}\mathcal E_j^{\rm met}
   &=\langle\mathsf M u_j^A,\mathcal Q_j\Delta u\rangle\\
   &\quad+\langle\mathsf M b_j^A,T_{b,j}\rangle
        +\langle\mathsf M u_j^A,T_{u,j}^{\rm met}\rangle,\\
 T_{u,j}^{\rm met}&=T_{u,j}+2\big((\nabla b)b_j^A-(\nabla u)u_j^A\big).
 \end{aligned}
\end{equation}
Specifically, $\tfrac12 D_t\mathsf M$ cancels the pairing with
$(\nabla u)b_j^A$ and doubles the negative pairing with
$(\nabla u)u_j^A$, while integration by parts combines the two
magnetic derivatives into $-\langle u_j^A,(D_B\mathsf M)b_j^A\rangle$,
which cancels the pairing of $\mathsf M b_j^A$ with $-(\nabla b)u_j^A$
and doubles that of $\mathsf M u_j^A$ with $(\nabla b)b_j^A$. Because
only directional derivatives of $\mathsf M$ appear, the
regularization in Section~\ref{tail:kernel-section} justifies
\eqref{top:metric} for each fixed $j$.

Writing $\ell^2_a$ for the weighted square sum over $j\ge0$ with
factor $\lambda_j^a$, we have
\[
 \|B_\lambda^*\|_{\ell^2_a}\lesssim\|b\|_{H^a}\quad(a>1),\qquad
 \|U_\lambda^*\|_{\ell^2_a}\lesssim\|u_{\ge c'}\|_{H^a}\quad(a>0)
\]
with $u_{\ge c'}=\mathbf1_{\{|\xi|\ge c'\}}(D)u$ for a fixed
$c'>0$ below both $c_{\rm ann}$ and half the low-pass radius at
unit scale in Section~\ref{tail:comm-section}. Since $c'<c_{\rm ann}$
and $\lambda_j\ge1$ for $j\ge0$, the annular inputs satisfy
$u_{\sim j}=(u_{\ge c'})_{\sim j}$. The first bound uses
geometric kernels of exponents $a$ and $a-1$ to cover the high
magnetic gradient. Applying
\eqref{tail:mixed}, \eqref{tail:pure}, and \eqref{tail:pressure} (with
$M-\beta>k$) together with \eqref{top:holder} and $\sqrt T\,h=1$, we
deduce that
\begin{align*}
 \|(T_{b,j})_j\|_{L^1(I_T;\ell^2_M L^2)}
 &\lesssim \eps\big(\|b\|_{L^\infty H^{M-\beta}}
              +\|u_{\ge c'}\|_{L^2H^{M+1-\beta}}\big),\\
 \|(T_{u,j}^{\rm met})_j\|_{L^2(I_T;\ell^2_{M-1+\beta}L^2)}&\lesssim \eps E_M .
\end{align*}
The same estimates hold on $I_{\rm init}=[0,1]$ with $T=h=1$.
In the first line, Cauchy--Schwarz in time costs $\sqrt T$ for
each mixed product, offset by $h$ in \eqref{top:holder}.
The pure magnetic term in the second line uses
$\sqrt T\|b\|_{L^\infty C^\beta}\lesssim\eps$, and the velocity
term uses $\|\nabla u\|_{L^2_t L^\infty}
\|u_{\ge c'}\|_{L^\infty_t H^{M-1+\beta}}$.
With $\rho_1=\beta/(M-k)\in(0,1)$, interpolation between the decay
bounds at order $k$ and the energy $E_M$ yields
\[
 \|b\|_{L^\infty H^{M-\beta}}+
 \|u_{\ge c'}\|_{L^2 H^{M+1-\beta}}
 \lesssim \eps^{\rho_1}E_M^{1-\rho_1}T^{-\rho_1/4},
\]
where the velocity interpolation is performed between orders $k+1$ and
$M+1$ on frequencies bounded away from zero. We pair $(T_{b,j})_j$
with the order-$M$ magnetic field and $(T_{u,j}^{\rm met})_j$ with
the interpolated velocity, using the complementary orders
$(M+1-\beta)+(M-1+\beta)=2M$. Both pairings produce the convergent
dyadic sum $\sum_T T^{-\rho_1/4}<\infty$.

For the viscous term we use
\[
 \begin{aligned}
 &\langle\mathsf M u_j^A,\mathcal Q_j\Delta u\rangle+\|\nabla u_j\|_2^2\\
 &\quad=\langle(\mathsf M-I)u_j^A,\mathcal Q_j\Delta u\rangle
       +\langle u_j^A-u_j,\mathcal Q_j\Delta u\rangle\\
 &\qquad+\langle u_j,\mathcal Q_j\Delta u-\Delta u_j\rangle .
 \end{aligned}
\]
By \eqref{close:geom} and \eqref{tail:compare}, each term on the
right is bounded in absolute value by $C\eps\lambda_j^2\|u_{\sim j}\|_2^2$.
Finite overlap bounds the $\lambda_j^{2M}$-weighted sum of the
absolute time integrals by $C\eps E_M^2$, and the same bound controls
the field-energy comparison at the observation time.
Handling the bottom ball by
\eqref{main:energy} and integrating \eqref{top:metric} yield
\[
 E_M^2\lesssim\eps^2+\eps E_M^2+\eps^{1+\rho_1} E_M^{2-\rho_1},
\]
whence Young's inequality and smallness of $\eps$ give
$E_M\lesssim\eps$. The sum of the absolute time integrals of the
paired remainders and diffusion errors is therefore at most $C\eps^2$.
We may take the running supremum separately on each block before
summing. By \eqref{tail:compare} and finite overlap, the error in
recovering the ordinary blocks is at most
$C\eps\|f\|_{\Yn{M}{\infty}([0,S])}$. This norm is finite for smooth
solutions, so we can absorb the error and obtain
\begin{equation}\label{top:blocks}
 \|f\|_{\Yn{M}{\infty}([0,S])}+
 \|\nabla u\|_{\Yn{M}{2}([0,S])}\lesssim \eps \qquad(M>k).
\end{equation}

\subsection{Adding the highest directional order}
When $M>k$, we enlarge the index set to $\mathfrak I=\{k-1,M-1\}$ and
define
\[
 \begin{aligned}
 \mathfrak Y_1(S)=\sup_T\Big(&
       \|\tau^{1/2}(F,\partial_3 f)\|_{\Yn{M-1}{\infty}(I_T)}\\
       &+\|\tau^{1/2}(\nabla(Lu),\partial_3\nabla u)\|_{\Yn{M-1}{2}(I_T)}
 \Big),
 \end{aligned}
\]
where placing $\tau^{1/2}\simeq h^{-1}$ inside the norms ensures
continuity in $S$. On $[0,1]$ we use $\divg b=0$ to write
$b\cdot\nabla f=\divg(f\otimes b)$ componentwise. Since $M>3/2$,
\eqref{top:blocks} and \eqref{setup:tame} of Lemma~\ref{setup:blocklemma}
at order $M$ give
\[
 \|f\otimes b\|_{\Yn{M}{\infty}}
       +\|b\cdot\nabla u\|_{\Yn{M}{2}}\lesssim\eps^2 .
\]
Using $F=\partial_3 f+\mathbb P\divg(f\otimes b)$ and
$\nabla(Lu)=\partial_3\nabla u+\nabla\mathbb P(b\cdot\nabla u)$
therefore gives $\mathfrak Y_1(1)\lesssim\eps$.

We repeat the argument of Section~\ref{sec:first} with both orders.
For $(\mathsf g,p)=(f,\infty),(\nabla u,2)$, the $k-1$ and $M-1$
parts of $X_1^p(\mathsf g)$ on $I_T$, $T\ge1$, satisfy
\[
 \begin{aligned}
 h^{-1/2}\big(\|\mathsf g\|_{\Yn{k}{p}}
   +h^{-1}\|\partial_3\mathsf g\|_{\Yn{k-1}{p}}\big)
     &\lesssim\eps,\\
 \|\mathsf g\|_{\Yn{M}{p}}
   +h^{-1}\|\partial_3\mathsf g\|_{\Yn{M-1}{p}}
     &\lesssim\eps+\mathfrak Y_1(S).
 \end{aligned}
\]
Also $h^{-1}\|\mathsf g\|_{L^p_t L^\infty}\lesssim\eps$ by
Proposition~\ref{setup:prop}. Thus $X_1^\infty(f)$, $X_1^2(\nabla u)$
and $X_0^\infty(\nabla b)$ cost $C(\eps+\mathfrak Y_1(S))$.
The bounds for $Z_0^\infty(F)$ and $Z_0^2(\nabla(Lu))$ have the
additional factor $h$. The spatial supremum in \eqref{dir:Gu} is
already controlled at the lower order. On the weakly damped sets
\eqref{top:blocks}
bounds the projected $\partial_3 f$ at order $M-1$ by $C_\Lambda\eps h$.
For the conversion to $\partial_3\nabla u$, \eqref{setup:tame}
together with \eqref{top:holder} and \eqref{top:blocks} gives
\[
 \|b\cdot\nabla u\|_{\Yn{M}{2}}
 \lesssim \|b\|_{L^\infty_{t,X}}\|\nabla u\|_{\Yn{M}{2}}
       +\|\nabla u\|_{L^2_tL^\infty}\|b\|_{\Yn{M}{\infty}}
 \lesssim\eps^2 h .
\]
Thus Lemma~\ref{dir:damping-lemma} with $\nu_{\rm dec}=1/2$ at
order $M-1$ and the conversion identities of Section~\ref{sec:first} yield
\[
 \mathfrak Y_1(S)\le C\big(\eps+(\eps+\mathfrak Y_1(S))^2
                                    +(\eps+\mathfrak Y_1(S))^3\big).
\]
Continuity from $S=1$ gives $\mathfrak Y_1(S)\lesssim\eps$ for
small $\eps$.
When $M=k$, Section~\ref{sec:first} already supplies the
stronger decay rate and we retain $\mathfrak I=\{k-1\}$.

\subsection{The second direction}
Using the full available index set $\mathfrak I$, the first
directional bounds on $I_T$ ($T\ge1$) read
\begin{equation}\label{second:inputs}
\begin{aligned}
 X_1^\infty(f)+X_1^2(\nabla u)+X_0^\infty(\nabla f)&\lesssim \eps,\\
 Z_0^\infty(F,\partial_3 f)+Z_0^2(\nabla(Lu),\partial_3\nabla u)&\lesssim \eps h ,
\end{aligned}
\end{equation}
where the vertical part of $X_0^\infty(\nabla f)$ is controlled by
$Ch^{-1}Z_0^\infty(\partial_3 f)$. We claim that the sources in the
equation for $W=L^2 f$ satisfy
\begin{equation}\label{second:sources}
 Z_{-1}^2(\mathsf S_2)\lesssim \eps^2 h^2,\qquad
 Z_{-1}^2(\mathcal CF,L\mathcal Cf)\lesssim \eps^3 h^3.
\end{equation}
Using the commutator formulas \eqref{dir:ident} and the expression
for $\mathsf S_2$ in \eqref{dir:eq}, we apply \eqref{dir:product}
of Lemma~\ref{dir:product-lemma} with $(d,e)=(0,0)$ to $\mathsf S(b,Lu)$ and
$\nabla b\,\partial_3\nabla u$, and with $(1,-1)$ to
$(\partial_3\nabla b)\nabla u$. Each costs $C\eps^2h^2$. For the
last tensor, the projected divergence satisfies
\[
 Z_{-1}^2(\mathbb P\divg\mathsf S(b,u))
 \lesssim Z_0^2(\mathsf S(b,u))\lesssim\eps^2 h .
\]
Multiplying by $b$ with $(1,-1)$ gives $C\eps^3h^2$.
For $\mathcal CF$ we use
$\mathscr H_v(g)=\mathbb Q(g\cdot\nabla v)$ for each component
of $F$. This gives
\[
 Z_{-1}^\infty(\mathscr H_b(F))+Z_0^2(\mathscr H_u(F))\lesssim \eps^2 h^2 ,
\]
and applying \eqref{dir:product} with $(1,-1)$ for $\nabla u$ and
$(0,0)$ for $\nabla b$ controls $\mathcal CF$. For $L\mathcal Cf$, we
first note that
\[
 X_0^\infty(\mathscr H_b(f))+X_1^2(\mathscr H_u(f))\lesssim \eps^2 h ,
\]
where the second estimate follows from the proof of \eqref{dir:Gu}
with all orders in $\mathfrak I$. For the first estimate we bound
$\partial_3\mathscr H_b(f)$ by $C\eps^2 h^2$ in $Z_{-1}^\infty$ using $\nabla b$ as the $X_0$ multiplier of
$\partial_3 f$ and $f$ as the $X_1$ multiplier of
$\partial_3\nabla b$. The four terms of $\partial_3(\mathcal Cf)$ are
estimated by \eqref{dir:product} with the multipliers listed below.
In each row one factor is in $L^2$ in time and the other in $L^\infty$.
\[
\begin{array}{lcc}
 \toprule
 \text{product}& X_d\text{ multiplier}&(d,e)\\
 \midrule
 (\partial_3\nabla u)^{\mathsf T}\mathscr H_b(f)&\mathscr H_b(f)&(0,0)\\
 (\nabla u)^{\mathsf T}\partial_3\mathscr H_b(f)&\nabla u&(1,-1)\\
 (\partial_3\nabla b)^{\mathsf T}\mathscr H_u(f)&\mathscr H_u(f)&(1,-1)\\
 (\nabla b)^{\mathsf T}\partial_3\mathscr H_u(f)&\nabla b&(0,0)\\
 \bottomrule
\end{array}
\]
Combining this with $Z_0^2(\mathcal Cf)\lesssim\eps^3 h^2$ and $(1,-1)$
for $b\cdot\nabla\mathcal Cf$ proves \eqref{second:sources}.

We measure the second direction by
\[
 \mathfrak Y_2=\sup_T h^{-2}\left(Z_{-1}^\infty(W)+Z_{-1}^2(\nabla(L^2u))\right),
\]
which is finite on compact intervals for each smooth approximation.
On $[0,1]$ (taking $h=1$ and the square sums alone), the initial
estimates of Section~\ref{sec:start} together with \eqref{top:blocks}
and the bound on $\mathfrak Y_1$ (when $M>k$) give
$X_1^\infty(b)+Z_0^\infty(F)+Z_0^2(\nabla(Lu))\lesssim\eps$. Applying
the product estimate \eqref{dir:product} at $h=1$ with $(1,-1)$
to $b\cdot\nabla F$ in $W=\partial_3 F+\mathbb P(b\cdot\nabla F)$ and
with $(1,0)$ to $b\cdot\nabla(Lu)$ in
$\nabla(L^2 u)=\partial_3\nabla(Lu)+\nabla\mathbb P(b\cdot\nabla(Lu))$
bounds both initial norms of $W$ and $\nabla(L^2 u)$ by $C\eps$.
On $[0,1]$, in particular at $t=1$, the weighted $\ell^1$ bounds
at $k=3/2$ follow from the square sums as in \eqref{setup:Y}.

On $I_T$ ($T\ge1$), the tensors $f\otimes W$ in \eqref{dir:block} cost
$C\eps\mathfrak Y_2 h^3$ in $Z_{-1}^\infty$, while
$b\cdot\nabla(L^2 u)$ and the commutator cost $C\eps\mathfrak Y_2 h^3$
in $Z_{-1}^2$. The conversions from $L^\infty_t$ to $L^2_t$ and
from $L^2_t$ to $L^1_t$ each cost at most $\sqrt T=h^{-1}$.
In the weak projection of $W=\partial_3 F+\mathbb P(b\cdot\nabla F)$, the
first term costs $C_\Lambda\eps h^2$ in the projected $Z_{-1}^\infty$
norm by \eqref{second:inputs}, and the nonlinear correction costs
$C\eps^2 h^2$ by $(1,-1)$. Together with \eqref{field:weight} and
\eqref{second:sources}, these bounds give the hypotheses of
Lemma~\ref{dir:damping-lemma} at order $q-1$ with rate
$h^2\mathfrak e(q)$, namely $\nu_{\rm dec}=5/4$ for $q=k-1$ and
$\nu_{\rm dec}=1$ for $q=M-1$ when $M>k$. We obtain
$\mathfrak Y_2\lesssim\eps+\eps\mathfrak Y_2$ and hence
$\mathfrak Y_2\lesssim\eps$. Since $[\partial_3,\mathbb P]=0$,
the definitions of $F$ and $W$ give
\begin{equation}\label{second:convert}
 \partial_3^2 f=W-\mathbb P\left\{ b\cdot\nabla F+
       (\partial_3b)\cdot\nabla f+b\cdot\nabla\partial_3 f\right\}.
\end{equation}
Using $\nabla f$ as the $X_0$ multiplier of $\partial_3 b$ in the
middle term and $b$ as the $X_1$ multiplier in the other two, we
bound all three corrections by $C\eps^2 h^2$ in $Z_{-1}^\infty$.
This proves the $n=2$ estimates in \eqref{main:field}
and \eqref{main:vert} on smooth solutions.

\subsection{Faster decay of the velocity}\label{sec:speed}

We now prove \eqref{main:speed}. The second directional dissipation
controls high frequencies of $\partial_3^2 u$, whereas near the origin
we return to the low-frequency velocity formula of
Section~\ref{low:section}, where the only term involving the unknown
bound is the time derivative of the magnetic stress.

The quantity
$\mathfrak D_2=\sup_T T^{5/4}\|\partial_3^2 u\|_{L^2(I_T;L^2)}$ is
finite on compact intervals by local velocity dissipation, and on
$[0,2]\cap[0,S]$ the bounds in \eqref{main:speed} follow from
\eqref{main:top}. On any $I_T$, the bound on $\mathfrak Y_2$ gives
$\|\nabla(L^2 u)\|_{L^2_t H^{k-2}}\lesssim\eps T^{-5/4}$, which
controls $P_{\ge N} L^2 u$ in $L^2_t L^2$ since
$\rho\langle\xi\rangle^{k-2}\gtrsim_N 1$ for $\rho\ge N$. Because the
three corrections in the velocity component of \eqref{second:convert}
have total $L^2_t L^2$ norm at most
\[
 C\|b\|_{L^\infty_tL^\infty}
   \|(\nabla(Lu),\nabla\partial_3u)\|_{L^2_tL^2}
 +C\|\partial_3b\|_{L^\infty_tL^2}\|\nabla u\|_{L^2_tL^\infty}
 \lesssim \eps^2T^{-5/4},
\]
we obtain $\|P_{\ge N}\partial_3^2u\|_{L^2_tL^2}\lesssim_N \eps T^{-5/4}$.

Returning to $\mathfrak I=\{k-1\}$ on $I_T$ ($T\ge1$), we have
\[
 X_1^2(u)+X_1^\infty(b)\lesssim \eps,\qquad
 Z_0^2(\partial_3u)+Z_0^\infty(\partial_3 f)\lesssim \eps h ,
\]
where $U_{\rm all}$, $U_{\rm vert}$, and $U_\infty$ supply the bottom
velocity norms and the supremum term of $X_1^2(u)$, while the positive
annuli follow from $\nabla u$, $\partial_3\nabla u$, and
\eqref{second:inputs}. For $(d,e)=(1,0)$ the undifferentiated field is the multiplier in
\eqref{dir:product}. The product rule gives
\[
 \begin{aligned}
 Z_0^2\big(\partial_3(u\otimes u,\mathcal F)\big)
 &\lesssim h X_1^2(u)Z_0^\infty(\partial_3 f)
           +h X_1^\infty(b)Z_0^2(\partial_3 u)\\
 &\lesssim\eps^2 h^2 .
 \end{aligned}
\]
Since $h^2\mathfrak e(k-1)=T^{-5/4}$, we obtain
\begin{equation}\label{speed:tensors}
 \|\partial_3(u\otimes u,\mathcal F)\|_{L^2(I_T;H^{k-1})}
       \lesssim \eps^2T^{-5/4}.
\end{equation}
Set $\alpha_-=(2-k)_+\le1/2$. Since $-\alpha_-=\min\{k-2,0\}$,
\eqref{speed:tensors} and the equation
$\partial_3 b_t=\partial_3^2 u+\divg\partial_3\mathcal F$ give
\begin{equation}\label{speed:bt}
 \|\partial_3b_t\|_{L^2(I_T;H^{-\alpha_-})}
       \lesssim (\mathfrak D_2+\eps^2)T^{-5/4}.
\end{equation}

For the magnetic stress $Q_b=b\otimes b$ in \eqref{low:stress},
we expand $\partial_3\partial_t((b)_r(b)_l)$, $r,l\in\{1,2,3\}$.
In the bilinear distributional pairing, the terms containing
$\partial_3 b_t$ are tested against $(b)_l e^{-iX\cdot\xi}$ or
its counterpart with $r,l$ interchanged.
For $|\xi|\le2N$ the inequality
$\langle\xi'+\xi\rangle^{\alpha_-}\lesssim_N\langle\xi'\rangle^{\alpha_-}$
for $\xi'\in\R^3$ gives
$\|(b)_l e^{-iX\cdot\xi}\|_{H^{\alpha_-}}\lesssim_N\|b\|_{H^1}$.
The other terms are products of two $L^2$ functions. Hence
\[
 \sup_{\rho\le2N}|z\partial_t\widehat Q_b(t,\xi)|
 \lesssim_N
   \|\partial_3b_t\|_{H^{-\alpha_-}}\|b\|_{H^1}
     +\|b_t\|_2\|\partial_3b\|_2 .
\]
For $T\ge2$, $s_0=T/2$, and $I^*=[s_0,2T]\cap[0,S]$, combining
\eqref{speed:bt} on the two adjacent windows with the bound on $b_t$
following \eqref{low:sources} gives
\begin{equation}\label{speed:dual}
 \left\|\sup_{\rho\le2N}|z\partial_t\widehat Q_b|\right\|_{L^2(I^*)}
 \lesssim_N (\eps\mathfrak D_2+\eps^2)T^{-3/2},
\end{equation}
where the frequency supremum is measurable by continuity of the
Fourier transform of $\partial_t Q_b\in L^1_X$ for almost every $t$.

For $\partial_3^2 u$ ($n=2$), the terms in \eqref{low:remainder} contribute at most
$C_N\eps T^{-7/4}$ pointwise and hence $C_N\eps T^{-5/4}$ in
$L^2(I_T;L^2)$. In the recent terms involving $u\otimes u$ and
$\mathcal F$, placing one factor of $z$ on the input in
\eqref{speed:tensors} and applying the second bound of
\eqref{low:time} with Young's inequality at each frequency followed by
Plancherel yield $C_N\eps^2 T^{-5/4}$ in $L^2(I_T;L^2)$. In the
integral of \eqref{low:stress}, we place one factor of $z$ in
\eqref{speed:dual}. By the last row of \eqref{low:symbols} with
$n=1$, the remaining multiplier at time lag $\theta$ satisfies
\[
 \|\chi_{\rm lo}(\xi/N)z\mathscr K(\theta,\xi)\mathfrak d(\xi)\|_{L^2_\xi}
 \lesssim_N(1+\theta)^{-3/4}.
\]
We take the $L^2_\xi$ norm inside the integral and apply Young's
inequality in time with \eqref{low:lags} to bound this contribution by
\[
 C_N T^{1/4}(\eps\mathfrak D_2+\eps^2)T^{-3/2}
 =C_N(\eps\mathfrak D_2+\eps^2)T^{-5/4}.
\]
Combining this with the high-frequency estimate gives
$\mathfrak D_2\le C_N\eps+C_N\eps\mathfrak D_2$.
Since $N$ was fixed before the data size in
Proposition~\ref{setup:prop}, we may take $C_N\eps\le1/2$ and absorb
the last term to obtain $\mathfrak D_2\lesssim_N\eps$.

For $\partial_3 u$ ($n=1$), \eqref{low:point} applies directly to the differentiated
tensors in \eqref{speed:tensors}, while using \eqref{speed:dual} once
more in \eqref{low:stress} leaves the undifferentiated kernel of
$L^2_\xi$ norm $O_N((1+\theta)^{-1/4})$ by the same row of
\eqref{low:symbols} with $n=0$. By Cauchy--Schwarz and
\eqref{low:lags}, its contribution is at most $C_N\eps^2 T^{-5/4}$
pointwise. Together with \eqref{low:remainder} and \eqref{low:fixed},
this establishes
\[
 \|P_{\rm lo}\partial_3^n u(t)\|_2\lesssim_N \eps\tau^{-3/4-n/2},
       \qquad n=0,1 .
\]
Finally, for $t\ge2$ and $n=0,1$, restarting the high-frequency heat
equation for $\partial_3^n u$ at $t/2$ uses
\[
 \|\partial_3^{n+1} b\|_{H^{k-1-n}}\lesssim \eps\tau^{-3/4-n/2},\qquad
 \|\partial_3^n Q\|_2\lesssim\|f\|_\infty\|\partial_3^n f\|_2
        \lesssim \eps^2\tau^{-3/4-n/2}
\]
on $[t/2,t]$. For $n=0,1$ the loss $(1+n-k)_+$ is at most
$1/2$, attained for $k=3/2$ and $n=1$. The heat multiplier thus
costs at most $\theta^{-1/4}$ near $\theta=0$. The operator norms of
$P_{\ge N} e^{\theta\Delta}:H^{k-1-n}\to L^2$ and
$P_{\ge N} e^{\theta\Delta}\mathbb P\divg:L^2\to L^2$ are bounded by
$C_N e^{-c_N\theta}(1+\theta^{-1/4})$ and
$C_N e^{-c_N\theta}(1+\theta^{-1/2})$, respectively. Both kernels are
integrable in $\theta$, and the initial term at $t/2$ is exponentially
small by \eqref{main:top}. This completes the proof of
\eqref{main:speed}.

\section{Passage to rough data and slice estimates}\label{sec:limit}

\begin{proof}[Completion of the proof of Theorem~\ref{main:thm}]
\emph{Smooth solutions.}
We use the local existence and continuation result of Xu and Zhang
\cite[Proposition~6.1, (6.12), pp.~57--58]{XuZhang}, recalled by
Abidi and Zhang \cite[Proposition~7.1, (7.1)]{AbidiZhangCPAM}.
In our notation the total magnetic field is $B=e_3+b$.
For solenoidal perturbations in
$H^{n_{\rm loc}}$ ($n_{\rm loc}>3/2$), system \eqref{main:pde} admits
a unique local solution $f\in C_t H^{n_{\rm loc}}$ with
$\nabla u\in L^2_t H^{n_{\rm loc}}$, which continues past any finite
time $S$ satisfying
\[
 \int_0^S\big(\|\nabla u\|_\infty+\|e_3+b\|_\infty^2\big)\dd t<\infty .
\]
We apply this result only at integer orders
$n_{\rm loc}>\max\{M+2,4\}$.
We combine the homogeneous energy estimate in the Eulerian proof of
Xu and Zhang with \eqref{main:energy} to retain the $L^2$ part of
the initial energy in the $H^{n_{\rm loc}}$ bound.
The Fourier truncation argument in \cite{FMRR} extends to smooth
perturbations of $e_3$ because the extra linear coupling commutes with
the cutoff and cancels in the diagonal energy. We use the exact
identity \eqref{setup:frozen} only after removing the equation cutoff.

We approximate the initial data by $f_0^{(n)}=\chi_{\rm app}(D/n)f_0$,
where $\chi_{\rm app}\in C_c^\infty$ is real, even, satisfies
$0\le\chi_{\rm app}\le1$, and equals $1$ on the unit ball. These
cutoffs preserve reality and solenoidality. For $n\ge1$,
\[
 \widehat{f_0^{(n)}}=\widehat f_0\quad\text{a.e. on }\{\rho\le1\},
 \qquad \mathcal B_0^{\rm iso}(f_0^{(n)}-f_0)=0 .
\]
The commutator with $x$ has symbol
$i n^{-1}(\partial_3\chi_{\rm app})(\xi/n)$. Its contributions in
$L_x^2 H_h^m$ (even when $m>M$) and in $L^2$ are bounded by
$C n^{-1}\|b_0\|_{L_x^2 H_h^m}$ and $C n^{-1}\|u_0\|_2$, respectively.
Dominated convergence therefore gives convergence in the full data
norm \eqref{main:data} with a uniform bound $C_{\rm app}\eps$.
We choose $c$ in Theorem~\ref{main:thm} so that $C_{\rm app}c$ lies
below the smallness threshold for smooth data. We construct the
auxiliary matrix fields separately for each smooth solution.

On the initial interval up to time $1$, the estimates of
Sections~\ref{sec:start} and~\ref{tail:section} bound the continuation
integral. On subsequent compact intervals the norms in
\eqref{setup:size} depend continuously on the terminal time.
For the fields this follows from smoothness and summable block
tails. For the moments, the cutoff differences in
Section~\ref{low:moments} give $xf\in C([0,S];L^2)$.
Only finitely many fixed initial matrices
enter \eqref{frame:interpolation}--\eqref{frame:def} on a compact
interval. For each such parameter $v$, the two-point estimate in
the proof of Proposition~\ref{frame:angleprop} bounds
$\mathsf P^{[v]}$ in $C^\gamma$ uniformly on this interval.
For $g=\mathsf P^{[v]}(t)-\mathsf P^{[v]}(s)$, averaging over a ball
of radius $r$ and optimizing give
\[
 \|g\|_\infty\lesssim
 \inf_{r>0}\big(r^{-3/2}\|g\|_2+r^\gamma[g]_{C^\gamma}\big)
 \lesssim\|g\|_2^{2\gamma/(3+2\gamma)}
                 [g]_{C^\gamma}^{3/(3+2\gamma)} .
\]
Since $\mathsf P^{[v]}-I\in C_tH^1$, the right side tends to zero
as $s\to t$. The interpolation coefficients in
\eqref{frame:interpolation} are continuous across dyadic nodes, so
the same holds for $\mathsf R$. The improvement in
Proposition~\ref{setup:prop} thus applies throughout the lifespan.
By \eqref{main:sup} and \eqref{main:win}, the continuation integral
stays finite on each finite interval. This gives global smooth
approximations with uniform bounds.

\emph{Stability and high frequencies.}
Given two smooth solutions $f^{(i)}=(u^{(i)},b^{(i)})$ ($i=1,2$), we
set $f^{\rm diff}=(u^{\rm diff},b^{\rm diff})=f^{(1)}-f^{(2)}$.
We use the coefficients of $f^{(1)}$ in the principal transport
and magnetic derivatives of the difference equations. These terms
cancel in the $L^2$ test. The terms with $\nabla u^{(2)}$ cost at
most $C\|\nabla u^{(2)}\|_\infty\|f^{\rm diff}\|_2^2$. Sobolev
embedding and Young's inequality bound the remaining terms by
\[
 \begin{aligned}
 C\|\nabla b^{(2)}\|_3\|b^{\rm diff}\|_2\|u^{\rm diff}\|_6
 &\le\tfrac12\|\nabla u^{\rm diff}\|_2^2
    +C\|\nabla b^{(2)}\|_3^2\|b^{\rm diff}\|_2^2 .
 \end{aligned}
\]
Absorbing half the dissipation and multiplying by two yields
\begin{equation}\label{limit:difference}
 \frac{\dif}{\dif t}\|f^{\rm diff}\|_2^2+\|\nabla u^{\rm diff}\|_2^2
 \lesssim\left(\|\nabla u^{(2)}\|_\infty+\|\nabla b^{(2)}\|_3^2\right)
                 \|f^{\rm diff}\|_2^2 .
\end{equation}
By \eqref{main:win}, \eqref{main:top} and $H^{1/2}\subset L^3$,
the time integral of the coefficient of $\|f^{\rm diff}\|_2^2$ on the
right is bounded uniformly over the smooth approximations on $[0,S]$.

We consider a family $\mathfrak K$ of data in the small ball of
\eqref{main:data} that is compact in $H^M$. A sequence converging
in the data norm together with its limit is one such family.
For the approximations $\chi_{\rm app}(D/n)g$, $g\in\mathfrak K$,
$n\ge1$, each cutoff is a contraction on each block. With
$a=M$ and $0<\theta_0<1$ fixed in \eqref{tail:weights},
the initial weighted energies are bounded by a constant times
\[
 \mathfrak t_J^2=\sup_{g\in\mathfrak K}\sum_j\lambda_j^{2M}
     \min\{1,(\lambda_j/2^J)^{2\theta_0}\}\|\Delta_jg\|_2^2
       \longrightarrow0\qquad(J\to\infty),
\]
where convergence is uniform by a finite net argument in $H^M$.
Equations \eqref{main:win} and \eqref{main:sup}, including the
initial window estimate, give
\[
 \int_0^S\big(\|\nabla u\|_\infty+\|u\|_\infty^2
               +\|b\|_\infty^2\big)\dd t\lesssim_S 1
\]
uniformly for these approximations. Since $m_j=\lambda_j^M$ for
$j\ge J$, estimate \eqref{tail:cl} gives
\begin{equation}\label{limit:tails}
 \sum_{j\ge J}\lambda_j^{2M}
 \left(\sup_{0\le t\le S}\|f_j(t)\|_2^2+
                \int_0^S\|\nabla u_j\|_2^2\dd t\right)
       \lesssim_S \mathfrak t_J^2 .
\end{equation}
For a single datum, Gronwall's inequality in \eqref{limit:difference}
first gives the Cauchy property in $C([0,S];L^2)$ for $f$ and
in $L^2(0,S;L^2)$ for $\nabla u$. For fixed $J$, Bernstein's
inequality gives convergence at the desired orders on all blocks
$j<J$, including the bottom velocity block by the time supremum.
Letting $J\to\infty$ in the common tail bound \eqref{limit:tails}
then shows that the approximations are Cauchy in $C([0,S];H^M)$
for $f$ and in $L^2(0,S;H^{M+1})$ for $u$.

\emph{Limit and uniqueness.}
The nonlinear products converge in distributions. The bounds
\eqref{main:top}--\eqref{main:speed} and \eqref{limit:tails} pass
by lower semicontinuity. We first use finite block sums and for
\eqref{main:mom} restrict to $|x|\le R_{\rm x}$, then use monotone convergence.
At each admissible time the $L^\infty$ bounds pass by $L^2$
convergence and testing against $C_c^\infty(\R^3)$ functions, which are dense
in $L^1$. For the
$L^2_tL^\infty$ bounds on $u,\nabla u$ take a subsequence realizing
the lower limit with $L^2$ convergence in space for almost every
time and apply Fatou's lemma.

For any competing solution in the stated class,
$\Delta u\in L^2_{\rm loc}H^{M-1}$ and $\partial_3 f\in C_t L^2$.
For $v,g$ equal to either $u$ or $b$ we have $v\in C_tL^6$ and
$\nabla g\in C_tL^3$ since $H^{1/2}\subset L^3$. Thus
$v\cdot\nabla g\in C_tL^2$, and the projected equations imply
$f_t\in L^2_{\rm loc}L^2$. The difference can therefore be tested
in $L^2$. Approximate the difference fields in $H^1$ by smooth
compactly supported fields in the transport and coupling terms.
Their cancellations pass to the limit by
$L^3\cdot L^2\cdot L^6\subset L^1$ for the coefficients
$u^{(1)},b^{(1)}$, and by $L^2\cdot L^2\subset L^1$ for the
constant field. This proves \eqref{limit:difference} with the
competing solution as $f^{(1)}$ and the constructed solution as
$f^{(2)}$, proving uniqueness. For a sequence converging in the data norm,
the same global difference inequality gives convergence on every
fixed finite collection of blocks. The uniform estimate
\eqref{limit:tails} for the family including its limit then gives
continuous dependence in $C([0,S];H^M)$ for $f$ and
$L^2(0,S;H^{M+1})$ for $u$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{main:grad}]
For $a>1/2$ and any scale $d_{\rm tr}\ge1$, we first note the
anisotropic trace inequality
\begin{equation}\label{slice:trace}
 \sup_x\|g(x)\|_{H_h^{a-1/2}}^2
 \lesssim_a d_{\rm tr}^{-1}\|g\|_{H^a}^2+d_{\rm tr}\|\partial_3g\|_{H^{a-1}}^2 ,
\end{equation}
which follows from Cauchy--Schwarz in $z$ and integration in $\xi_h$,
since the reciprocal of
$\langle\xi\rangle^{2a}+d_{\rm tr}^2 z^2\langle\xi\rangle^{2a-2}$
integrates, after $z=\langle\xi_h\rangle\zeta$, to
\[
 \langle\xi_h\rangle^{1-2a}
 \int_\R\frac{(1+\zeta^2)^{1-a}}{1+(1+d_{\rm tr}^2)\zeta^2}\dd \zeta
 \lesssim_a d_{\rm tr}^{-1}\langle\xi_h\rangle^{1-2a}
\]
for $a>1/2$. On $|\zeta|\le1$ the integral is at most $C_a/d_{\rm tr}$
by comparison with $(1+d_{\rm tr}^2 \zeta^2)^{-1}$. On $|\zeta|>1$ it is
comparable to $d_{\rm tr}^{-2}\int_1^\infty \zeta^{-2a}\dd \zeta$.
Choosing $d_{\rm tr}=\sqrt\tau$ and
$(g,a)=(b,k),(\partial_3 b,k-1)$ yields horizontal orders $k-1/2$ and
$k-3/2$ with decay rates $\tau^{-1/2}$ and $\tau^{-1}$ whenever
$k>3/2$. In the range $3/2<k<5/2$, two-dimensional Sobolev
embedding gives the mixed norms in \eqref{main:mixed} with
$\gamma_0=k-3/2$ and $p_0=2/(1-\gamma_0)$. Since $0<\gamma_0<1$, \eqref{dir:interp} gives $\sup_j\lambda_j^{\gamma_0}\|b_j\|_\infty\lesssim\eps\tau^{-1/2}$,
and summing differences above and below the inverse separation yields
the isotropic $C^{\gamma_0}$ bound.

At the endpoint $M=k=3/2$, \eqref{slice:trace} applies to $b$ at
$a=3/2$, giving the bound on $\nabla_h b$. For $t\ge1$ we
apply the one-dimensional interpolation from \eqref{dir:interp}
to $\partial_3 b$ in $L_x^\infty L_h^2$. Since $\omega_j=1$
for $j\le J(t)$, Cauchy--Schwarz and the weighted bounds at orders
$1/2$ and $-1/2$ give
\[
 \begin{aligned}
 \sum_{j\le J(t)}\|\partial_3 b_j\|_{L_x^\infty L_h^2}
 &\lesssim\Big(\sum_j\omega_j\lambda_j^{1/2}\|\partial_3 b_j\|_2\Big)^{1/2}\\
 &\qquad\times\Big(\sum_j\omega_j\lambda_j^{-1/2}
                     \|\partial_3^2 b_j\|_2\Big)^{1/2}
 \lesssim\eps\tau^{-1}.
 \end{aligned}
\]
The sum therefore satisfies the required mean oscillation bound
by $\|g\|_{\mathrm{BMO}_x(L_h^2)}\le2\|g\|_{L_x^\infty L_h^2}$.
For the remaining blocks, finite overlap and \eqref{tail:moving} give
\[
 \left\|\sum_{j>J(t)}\partial_3 b_j(t)\right\|_{H_x^{1/2}(L_h^2)}
 \lesssim \mathcal T_{\lceil J(t)-j_{\rm ov}\rceil}^{3/2}(b(t))
 \lesssim \eps e^{-c_2t}.
\]
For the scalar mean oscillation framework see
\cite[Chapter~IV, Section~1]{Stein}. Here the Hilbert-valued estimate
follows directly. Jensen's inequality, Cauchy--Schwarz and
$|x-y|\le |I|$ on $I\times I$ give, with norms in $L_h^2$,
\[
 \frac1{|I|}\int_I\|g-g_I\|\dd x
 \le\left(\int_I\int_I\frac{\|g(x)-g(y)\|^2}{|x-y|^2}\dd x\dd y\right)^{1/2}
 \lesssim\|g\|_{H_x^{1/2}(L_h^2)} .
\]
Indeed, Plancherel applied to differences in $x$ gives
\[
 \int_{\R^2}\frac{\|g(x)-g(y)\|_{L_h^2}^2}{|x-y|^2}\dd x\dd y
 = C\int_\R |z|\,\|(\mathscr F_x g)(z)\|_{L_h^2}^2\dd z ,
\]
where $\mathscr F_x$ is the vertical Fourier transform and
$C=\int_\R|e^{is}-1|^2s^{-2}\dd s<\infty$.
On $[0,1]$ we apply the same embedding
to the entire derivative. Because
this bound is uniform for the smooth approximations and their vertical
magnetic derivatives converge in $C([0,S];H^{1/2})\subset
C([0,S];H_x^{1/2}(L_h^2))$, it passes to the limit and proves
\eqref{main:bmo}.

Finally, suppose $M>5/2$. When $k>5/2$, the two horizontal trace
orders directly yield the supremum bounds in \eqref{main:lip}. When
$3/2<k\le5/2$, keep $d_{\rm tr}=\sqrt\tau$, put
$R_{\rm h}=\tau^{1/(4(M-k))}$, and set
\[
 D_{\lambda_{\rm h}}=
 \|\nabla_h\Delta_{\lambda_{\rm h}}^h b\|_\infty
 +d_{\rm tr}\|\partial_3\Delta_{\lambda_{\rm h}}^h b\|_\infty .
\]
Apply \eqref{slice:trace} separately on each horizontal block of
$b$ and $\partial_3 b$ at orders $a$ and $a-1$, respectively.
Horizontal Bernstein, finite overlap and
\eqref{main:top}--\eqref{main:vert} give, for $a=k,M$,
\[
 \begin{aligned}
 \sum_{\lambda_{\rm h}}\lambda_{\rm h}^{2a-5}D_{\lambda_{\rm h}}^2
 &\lesssim d_{\rm tr}^{-1}\|b\|_{H^a}^2
  +d_{\rm tr}\|\partial_3 b\|_{H^{a-1}}^2
  +d_{\rm tr}^3\|\partial_3^2 b\|_{H^{a-2}}^2\\
 &\lesssim\eps^2
 \begin{cases}\tau^{-1},&a=k,\\ \tau^{-1/2},&a=M.\end{cases}
 \end{aligned}
\]
Cauchy--Schwarz below and above $R_{\rm h}$ yields
\[
 \sum_{\lambda_{\rm h}}D_{\lambda_{\rm h}}
 \lesssim\eps\tau^{-1/2}
 \left[\Big(\sum_{\lambda_{\rm h}\le R_{\rm h}}
        \lambda_{\rm h}^{5-2k}\Big)^{1/2}
          +\tau^{1/4}R_{\rm h}^{5/2-M}\right] .
\]
Here $\tau^{1/4}R_{\rm h}^{5/2-M}=\tau^{(5/2-k)/(4(M-k))}$.
The first term is of this order for $k<5/2$ and is bounded by
$C\sqrt{\log(2+\tau)}$ at $k=5/2$, proving \eqref{main:lip}.
\end{proof}

\section{Sharpness via linearized wave packets and endpoint obstruction}\label{sec:sharp}

\begin{proposition}\label{sharp:prop}
Let $M\ge3/2$ and $0\le m<\infty$. Consider bounds for all smooth
real solenoidal data in a fixed small ball of \eqref{main:data}, at
every time of smooth existence, with constants independent of the
data and time unless otherwise specified. Optimality here means
that the time factor in an estimate proportional to $\eps$ cannot
be replaced by one of strictly smaller asymptotic order.
\begin{enumerate}
\item[(i)] A bound $\|f(t)\|_{H^k}\le C\eps\tau^{-1/4}$ requires
$k\le k_*=\min\{M,\sigma-1/2\}$. The bound
$\|b(t)\|_\infty\le C\eps\tau^{-1/2}$ requires $\sigma>2$.
The bound $\|\nabla_h b(t)\|_\infty\le C\eps\tau^{-1/2}$ requires
$\sigma>3$, equivalent to $M+m>6$ when $0\le m\le3$.
\item[(ii)] Suppose $M>5/2$ and $m\le M$. If $4<M+m<6$, both
decay powers in \eqref{main:lip} at $k=k_*$ are optimal.
If $M+m=6$, the horizontal bound in \eqref{main:lip} at $k=k_*$
cannot hold with any $o(\sqrt{\log(2+\tau)})$ factor in place of
$\mathfrak l_{k_*}(\tau)$. If $M+m>6$, the rates $\tau^{-1/2}$ and
$\tau^{-1}$ for the horizontal and vertical gradients, respectively,
are optimal.
\item[(iii)] If $M=3/2$, then at any fixed $t>0$ there is no finite
$C_t$ such that $\|\partial_3b(t)\|_{L_x^\infty L_h^2}\le C_t\eps$,
even for arbitrarily large finite $m$.
\end{enumerate}
\end{proposition}

The tests allow the data to vary with the observation time. Outside
the range of Theorem~\ref{main:thm} they concern only estimates up
to that time. They impose no conclusion about global existence there.

\subsection{Testing the linearization}
\begin{proof}[Proof of Proposition~\ref{sharp:prop}, parts (i) and (ii)]
We use the contraction $\mathsf G(t,\xi)$ from \eqref{low:G}. For a
fixed solenoidal Schwartz datum $f_*$ and time $t>0$, let $f^{(\alpha_{\rm lin})}$
denote the solution with initial data $\alpha_{\rm lin} f_*$. For
sufficiently small $\alpha_{\rm lin}>0$, this solution exists up to
time $t$ even outside the index range of Theorem~\ref{main:thm}, since
the two principal magnetic terms cancel in the symmetric energy
estimate $\frac{\dif}{\dif t}\|f\|_{H^{n_{\rm loc}}}\lesssim\|f\|_{H^{n_{\rm loc}}}^2$ for
integers $n_{\rm loc}\ge4$. By \eqref{main:energy}, the quadratic tensors have
$L^1$ norm at most $C\alpha_{\rm lin}^2\|f_*\|_2^2$, whence the
Duhamel formula gives
\[
 \left|\alpha_{\rm lin}^{-1}\widehat f^{(\alpha_{\rm lin})}(t,\xi)
       -\mathsf G(t,\xi)\widehat f_*(\xi)\right|
 \lesssim\alpha_{\rm lin}t|\xi|\|f_*\|_2^2 .
\]
We define $(u^{\rm lin},b^{\rm lin})=f^{\rm lin}$ by
$\widehat f^{\rm lin}(t,\xi)=\mathsf G(t,\xi)\widehat f_*(\xi)$.
For a fixed packet family and fixed $t$, the preceding bound gives
$\alpha_{\rm lin}^{-1}f^{(\alpha_{\rm lin})}\to f^{\rm lin}$
in tempered distributions as $\alpha_{\rm lin}\searrow 0$, also
after spatial differentiation. We first test the proposed bounds
against Schwartz functions. By density and duality the bounds pass
to the linear solution, using $L^1$ for spatial suprema,
$L_x^1L_h^2$ for the mixed slice norm and $H^{-k}$ for the $H^k$ norm.
Only after this limit do we vary the packet scale or the observation
time.

On the separated real-root region write $\mu>\nu\ge0$ for the
roots of $\mu_{\rm ch}^2-\rho^2\mu_{\rm ch}+z^2=0$. Then
\begin{equation}\label{sharp:kernel}
 \mathsf G_{bb}=e^{-t\nu}+
   \frac{\nu}{\mu-\nu}(e^{-t\nu}-e^{-t\mu})\ge e^{-t\nu}.
\end{equation}
Let $L_{\rm h}\gg1$ denote a variable horizontal scale. Set
\[
 r_{L_{\rm h}}=L_{\rm h}^{-(M-m)_+},\qquad
 T_{L_{\rm h}}=L_{\rm h}^2/r_{L_{\rm h}}^2.
\]
Take $u_0=0$ and
\[
 \widehat b_0^{{\rm pkt},L_{\rm h}}(\xi)=
 L_{\rm h}^{-\max\{M,m\}-1}r_{L_{\rm h}}^{-1/2}
 \psi_h(\xi_h/L_{\rm h})\psi_v(z/r_{L_{\rm h}})\,\mathbf p(\xi_h,z),
\]
where $\psi_h,\psi_v$ are nonnegative, even, smooth cutoffs supported
in $\{1<|\zeta|<2,\ |\zeta_1|>|\zeta|/2\}$ and $(-1,1)$, respectively,
with $\psi_h\not\equiv0$ and $\psi_v=1$ near zero. Using separately
the three polarizations
\[
 \mathbf p_{\rm f}=\frac{\xi_1(\xi_2,-\xi_1,0)}{|\xi_h|^2},
 \quad \mathbf p_{\rm h}=\frac{i(\xi_2,-\xi_1,0)}{|\xi_h|},
 \quad \mathbf p_{\rm v}=i(z/r_{L_{\rm h}})\mathbf p_{\rm f}
\]
produces real solenoidal data by conjugate symmetry and
$\xi\cdot\mathbf p=0$. The small-ball norm vanishes. We use
\[
 \max\{M,m\}-\tfrac12(M-m)_+=\sigma,\qquad
 m-\max\{M,m\}+(M-m)_+=0 .
\]
The $H^M$ norm is $O(L_{\rm h}^{M-\max\{M,m\}})$ and the weighted
magnetic norm is
$O(L_{\rm h}^{m-\max\{M,m\}}(1+r_{L_{\rm h}}^{-1}))=O(1)$,
including the derivative in $z$ on $\mathbf p_{\rm v}$.

Since $\mu\simeq L_{\rm h}^2$ and $\nu=z^2/\mu$,
\eqref{sharp:kernel} is bounded below by a positive constant on the
support for $t\simeq T_{L_{\rm h}}$. At $X=0$ the relevant second
components in Fourier inversion have fixed signs on the entire
support, since
\[
 (-\mathbf p_{\rm f})_2=\frac{\xi_1^2}{|\xi_h|^2},\qquad
 (i\xi_1\mathbf p_{\rm h})_2=\frac{\xi_1^2}{|\xi_h|},\qquad
 (iz\mathbf p_{\rm v})_2=\frac{z^2}{r_{L_{\rm h}}}(-\mathbf p_{\rm f})_2 .
\]
Restrict to a subband $|z|\simeq r_{L_{\rm h}}$ where $\psi_v=1$.
The integration volume contributes a factor
$L_{\rm h}^2 r_{L_{\rm h}}$. The three polarizations, in order, give
\begin{equation}\label{sharp:shell}
 \begin{aligned}
 \sqrt{T_{L_{\rm h}}}\,|(b^{\rm lin})_2(t,0)|&\gtrsim L_{\rm h}^{2-\sigma},\\
 \sqrt{T_{L_{\rm h}}}\,|\partial_1(b^{\rm lin})_2(t,0)|&\gtrsim L_{\rm h}^{3-\sigma},\\
 T_{L_{\rm h}}\,|\partial_3(b^{\rm lin})_2(t,0)|&\gtrsim L_{\rm h}^{3-\sigma}.
 \end{aligned}
\end{equation}
For $\mathbf p_{\rm f}$ the $H^k$ norm on the shell is at least
$cL_{\rm h}^{k-\max\{M,m\}}$. Multiplication by
$T_{L_{\rm h}}^{1/4}$ gives $cL_{\rm h}^{k+1/2-\sigma}$, forcing
$k\le\sigma-1/2$. At $t=0$ use $b_0=0$ and
\[
 \widehat u_0=L_{\rm h}^{-M-1}\psi_h(\xi_h/L_{\rm h})\psi_v(z)\mathbf p_{\rm f}.
\]
The data norm is bounded, $\|xu_0\|_2=O(L_{\rm h}^{-M})$, and
$\|u_0\|_{H^k}\simeq L_{\rm h}^{k-M}$, forcing $k\le M$.
For $m\le M$ we have
\[
 4(M-k_*)=2(1+(M-m)_+),\qquad 5/2-k_*=3-\sigma.
\]
Taking $T_{L_{\rm h}}=L_{\rm h}^{4(M-k_*)}\simeq t$ in
\eqref{sharp:shell} proves both subcritical assertions.

For $\sigma>3$, fix a large horizontal annulus. The polarization
$\mathbf p_{\rm h}$ gives a horizontal lower bound $ct^{-1/2}$ by
integration over $|z|\le cL_{\rm h}/\sqrt t$ for large $t$.
For the vertical derivative use $\mathbf p_{\rm f}$ at $x_h=0$,
$x=y_*\sqrt t$ with $y_*>0$. With $z=s/\sqrt t$, the derivative
and the measure together give $t^{-1}$. For fixed $s$,
$t\nu\to s^2/|\xi_h|^2$ and $\nu/(\mu-\nu)\to0$. On the support,
\eqref{sharp:kernel} is bounded by $C e^{-cs^2}$ with constants
depending on the fixed annulus. Dominated convergence in the
vertical integral gives
\[
 \int_\R is\,e^{iy_*s-s^2/|\xi_h|^2}\dd s
 =\frac{\partial}{\partial y_*}
    \left(\sqrt\pi|\xi_h|e^{-y_*^2|\xi_h|^2/4}\right)
 =-\tfrac{\sqrt\pi}{2}y_*|\xi_h|^3 e^{-y_*^2|\xi_h|^2/4}<0 .
\]
The second component of $\mathbf p_{\rm f}$ also has fixed
nonzero sign there. The resulting lower bound is $ct^{-1}$.

For the critical tests use $\mathbf p_{\rm f}$ at $\sigma=2$ and
$\mathbf p_{\rm h}$ at $\sigma=3$. For large $t$ superpose the
packets at horizontal scales $L_{\rm h}=L_q=4^{q+1}$, $q\ge1$,
with $T_{L_q}\le t$. Their number is $K_{\rm pkt}\simeq\log t$.
Give each packet coefficient
$K_{\rm pkt}^{-1/2}$. The horizontal supports remain disjoint
under differentiation in $z$, so the data norm is bounded uniformly.
Since $L_q/\sqrt t\le r_{L_q}$, the band $|z|\le cL_q/\sqrt t$
lies where $\psi_v(z/r_{L_q})=1$ for a fixed small $c$.
Here $\mu\ge\rho^2/2>1$ and hence
$\mu=|\xi_h|^2+z^2(1-1/\mu)\ge L_q^2$, giving $t\nu\le c^2$.
The contributions at the origin have a common sign and magnitudes
at least
\[
 c K_{\rm pkt}^{-1/2}t^{-1/2}
 \begin{cases}
 L_q^{2-\sigma},&\text{for the field},\\
 L_q^{3-\sigma},&\text{for the horizontal derivative}.
 \end{cases}
\]
Thus at either critical index the sum gains a factor
$\sqrt{K_{\rm pkt}}\simeq\sqrt{\log t}$, proving the strict
inequalities in (i) and the critical horizontal assertion in (ii).
The horizontal lower bound also applies when $m=3$ and
$5/2<M<3$, since then $r_{L_q}=1$, $T_{L_q}=L_q^2$,
$\sigma=3$ and $k_*=5/2$.

The same superposition with $\mathbf p_{\rm v}$ gives no such
lower bound at $\sigma=3$. Indeed, write $b^{{\rm lin},[q]}$ for
the contribution of the $q$th normalized packet. Using
$\mathsf G_{bb}\le C e^{-ctz^2/L_q^2}$ throughout its support,
we obtain
\[
 \begin{aligned}
 t\|\partial_3 b^{{\rm lin},[q]}\|_\infty
 &\lesssim K_{\rm pkt}^{-1/2}
 t L_q^{1-\max\{M,m\}}r_{L_q}^{-3/2}(L_q/\sqrt t)^3\\
 &=K_{\rm pkt}^{-1/2}L_q^{3-\sigma}\sqrt{T_{L_q}/t}.
 \end{aligned}
\]
The sum of $\sqrt{T_{L_q}/t}$ is bounded by a geometric series.
For $M>5/2$ and $\sigma=3$ this calculation leaves open whether
the nonlinear estimate for $\partial_3 b$ requires a logarithmic loss.
\end{proof}

\subsection{The vertical slice at the endpoint}
\begin{proof}[Proof of Proposition~\ref{sharp:prop}, part (iii)]
Let $\mathbf w_h$ be a nonzero real planar solenoidal Schwartz field with
Fourier support in $2<|\xi_h|<4$, and let $\psi$ be a real odd
Schwartz function with Fourier support in $1<|z|<2$,
$iz\widehat\psi\ge0$, and $\psi'(0)=1$. For a positive integer $K_{\rm v}$
we use vertical scales $\Lambda_q^{\rm v}=4^q$ and set
\[
 b_{0,h}=\frac{\mathbf w_h(x_h)}{\sqrt{K_{\rm v}}}
           \sum_{q=1}^{K_{\rm v}}\frac{\psi(\Lambda_q^{\rm v}x)}{\Lambda_q^{\rm v}},
 \qquad b_{0,3}=0,\quad u_0=0 .
\]
Before normalization, each summand has $H^{3/2}$ norm $O(1)$ and
weighted horizontal norm $O_m((\Lambda_q^{\rm v})^{-3/2})$, with disjoint vertical
Fourier supports. Also $\mathcal B_0^{\rm iso}=0$. At $x=0$ the
initial vertical derivative of the horizontal field equals
$\sqrt{K_{\rm v}}\,\mathbf w_h$. Uniformly for $2<|\xi_h|<4$,
$|z|\simeq4^q\to\infty$, we have
\[
 \nu=\frac{2z^2}{\rho^2+\sqrt{\rho^4-4z^2}}
      =1+O(z^{-2}),\qquad
 \frac{\nu}{\mu-\nu}=O(z^{-2}).
\]
For any fixed $t>0$, \eqref{sharp:kernel} thus gives
$\mathsf G_{bb}(t,\xi)\to e^{-t}$ uniformly on these annuli.
Pairing horizontally with $\mathbf w_h$ introduces the factor
$|\widehat{\mathbf w_h}|^2$. Since $iz\widehat\psi\ge0$ and
$\psi'(0)=1$, all sufficiently high annuli contribute at least
$c_t K_{\rm v}^{-1/2}$ to this pairing at $x=0$. The finitely
many remaining annuli contribute $O_t(K_{\rm v}^{-1/2})$ in all.

For each fixed $K_{\rm v}$ take the limit
$\alpha_{\rm lin}\searrow0$ against $\mathbf w_h$ times a smooth
vertical approximate identity of $L^1$ norm one. Then shrink its
support to zero, using the smoothness of the linear solution.
An assumed slice estimate would bound the pairing independently
of $K_{\rm v}$. Letting $K_{\rm v}\to\infty$ contradicts
this bound and proves (iii).
\end{proof}

\end{document}